\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,booktabs,array,capt-of,microtype}
\usepackage[bottom]{footmisc}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
    giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=blue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Functional Analysis without the Power Set Axiom: Set Existence, Duality, and Model Separation},pdfauthor={Zhenyu Sun},pdfkeywords={Banach completion, continuous dual, power set, dependent choice, Banach limit, Schatten class}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,topsep=4pt,itemsep=2pt}
\setlist[itemize]{leftmargin=*,topsep=4pt,itemsep=2pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\B}{\mathsf{B}}

\newcommand{\Pow}{\operatorname{Pow}}
\newcommand{\AxPow}{\mathsf{Pow}}
\newcommand{\Dual}{\operatorname{Dual}}
\newcommand{\Iter}{\operatorname{Iter}}
\newcommand{\DSeq}{\mathsf{DSeq}}
\newcommand{\HB}{\mathsf{HB}}
\newcommand{\BL}{\mathsf{BL}}
\newcommand{\CE}{\mathsf{CE}_{\omega}}
\newcommand{\BC}{\mathsf{BC}}
\newcommand{\ND}{\mathsf{ND}}
\newcommand{\BD}{\mathsf{BD}}
\newcommand{\BCE}{\mathsf{BCE}}
\newcommand{\BPow}{\mathsf{BPow}}
\newcommand{\BO}{\mathsf{BO}}
\newcommand{\BK}{\mathsf{BK}}
\newcommand{\BN}{\mathsf{BN}}
\newcommand{\SVC}{\mathsf{SVC}}
\newcommand{\WO}{\mathsf{WO}}
\newcommand{\DC}{\mathsf{DC}}
\newcommand{\BPI}{\mathsf{BPI}_{\leq\R}}
\newcommand{\BAX}{\mathsf{BA}_X}
\newcommand{\Fr}{\mathsf{F}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\tc}{\operatorname{tc}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spanr}{\operatorname{span}_{\R}}
\newcommand{\spanq}{\operatorname{span}_{\Q}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Comp}{\operatorname{Comp}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\HOD}{\operatorname{HOD}}
\newcommand{\OD}{\operatorname{OD}}
\newcommand{\Ord}{\operatorname{Ord}}
\newcommand{\Coll}{\operatorname{Coll}}
\newcommand{\Add}{\operatorname{Add}}
\newcommand{\Con}{\operatorname{Con}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\sgn}{\operatorname{sgn}}

\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}

\title{Functional Analysis without the Power Set Axiom:\\[3pt]
  Set Existence, Duality, and Model Separation}
\author{Zhenyu Sun}
\date{December 8, 2026}

\begin{document}
\maketitle
\begin{abstract}
We study Banach spaces in set theory with Collection, Dependent Choice, and the power set of the natural numbers. For every set $I$ and every $1\le p<\infty$, the spaces $c_0(I)$ and $\ell^p(I)$ each exist exactly when all sequences in $I$ form a set. The same condition characterizes the existence of a Banach completion of $c_{00}(I)$ in either norm. Universal Banach completion is therefore equivalent to countable exponentiation. The assertion that every Banach space has a full continuous dual implies the existence of every finite iterated power set of $\R$. Together with universal completion it implies the full Power Set Axiom. Relative to the consistency of $\mathsf{ZFC}$, we construct models with Banach limits and no free ultrafilter on $\N$ in which completion alone holds, duality alone holds, or both fail.

Individual spaces distinguish these principles. The bidual of $C([0,1])$ exists exactly when the power set of $\R$ exists. If that power set fails to exist, the fourth dual of $c_0(\N)$ exists exactly when there is no Banach limit. For $H=\ell^2(\R)$, compact operators form a Banach space whose dual is the trace class, while the full dual of the trace class exists exactly when the power set of $\R$ does.
\end{abstract}


\tableofcontents

\section{Introduction}\label{sec:intro}

Consider the space $c_{00}(I)$ of finitely supported real families on a set $I$. Each such family has a finite description, so these families can be collected without the Power Set Axiom. Whether they have a Banach completion in the supremum norm is a different question. A sequence $s\colon\omega\to I$ gives the series
\[
  \sum_{n=0}^{\infty} 2\,3^{-n-1}e_{s(n)}.
\]
Its partial sums are Cauchy in the supremum norm. In any completion the coordinate maps extend continuously, and the ternary digits of coordinate $i$ of the limit record precisely the indices $n$ at which $s(n)=i$. Thus any completion contains enough points to recover every sequence in $I$. Conversely, once the sequences in $I$ form a set, they suffice to construct all of $c_0(I)$. The same argument works in the $\ell^p$ norm for $1\le p<\infty$ (Theorem~\ref{coord:formation}).

We work in the classical theory
\[
  \B=\mathsf{ZF}^{-\mathcal P}_{\mathrm{Coll}}+\DC+\Pow(\omega).
\]
Here $\Pow(A)$ means that the subsets of $A$ form a set. We retain full Separation and Collection, Dependent Choice, and the power set of $\omega$. In particular, the real numbers and the sequences of real numbers form sets. The distinction between Collection and Replacement in the absence of Power Set is discussed by Gitman, Hamkins, and Johnstone~\cite{GHJ}. Mumford and Friedman~\cite{MF} study a related foundation for mathematics built from the reals. Crosilla, Ishihara, and Schuster~\cite{CIS} studied the relation between completions and exponentiation in constructive set theory. Here the logic is classical throughout, and all vector spaces are real.

\subsection{Completion and duality}

Write $\BC$ for the assertion that every normed space has a Banach completion and $\BD$ for the assertion that the bounded linear functionals on every Banach space form a set. The coordinate example gives one direction of the first equivalence below. The other follows by taking equivalence classes of Cauchy sequences. The second equivalence follows by applying duality to the completions of $c_{00}(I)$ in the $\ell^1$ norm:
\[
  \BC\ \longleftrightarrow\ (\forall I)\; I^\omega\text{ exists},
  \qquad \BC\wedge\BD\ \longleftrightarrow\ (\forall I)\;\Pow(I).
\]
See Theorem~\ref{fnd:completion} and Corollary~\ref{fnd:universal-duals}. On its own, $\BD$ implies $\Pow(\R)$ and, by iteration, the existence of every finite iterated power set of $\R$ (Theorem~\ref{coord:BD-powers}). It need not imply $\BC$. Relative to $\Con(\mathsf{ZFC})$, each of the profiles $(\BC,\BD)=(1,0),(0,1),(0,0)$ is realized in a model of $\B$. All three models satisfy the countable null-section principle of Definition~\ref{mdl:freiling-definition} and admit Banach limits, although none contains a free ultrafilter on $\N$ (Theorem~\ref{mdl2:three-profiles}).

The distinction also arises for a single space. The separable space $C([0,1])$ has a full dual in $\B$. The point masses embed $\ell^1([0,1])$ isometrically into that dual, and a contraction recovers their coefficients. Consequently, forming the bidual of $C([0,1])$ is equivalent to $\Pow(\R)$, without any form of the Hahn--Banach extension theorem (Theorem~\ref{cont:bidual}). Under Hahn--Banach, the higher duals of $c_0(\R)$ and $c_0(\N)$ distinguish successive power-set axioms (Theorem~\ref{fnd:finite-hierarchy}).

\subsection{Sequence spaces and Banach limits}

The first two duals of $c_0(\N)$ exist in $\B$ and are $\ell^1(\N)$ and $X=\ell^\infty(\N)$. The next dual depends on the functionals on $X$ that vanish on $c_0(\N)$. If there is no Banach limit, every such functional is zero, $X^*=\ell^1(\N)$, and the dual sequence alternates. If a Banach limit exists, the branches of the binary tree give an isometric copy of $\ell^1(2^\N)$ in the singular functionals. A contractive retraction is defined on each singular functional. When $X^*$ is a set, the copy is $1$-complemented in $X^*$. It follows that, under $\neg\Pow(\R)$, the fourth dual of $c_0(\N)$ exists exactly when there is no Banach limit (Theorem~\ref{an:fourth}). The corresponding question for the third dual remains open (Question~\ref{open:third}). Related results on the dual of $\ell^\infty$ and on extension principles appear in~\cite{Vaeth,LV}.

A free state $\lambda$ on $X$ generates a projection band $\Gamma_\lambda$ whose elements are values of countable well-founded trees. The tree codes form a set even when the full dual does not. The remaining collection problem is whether the Banach limits disjoint from $\Gamma_\lambda$ form a set (Theorem~\ref{band:collection}). Appendix~\ref{an:projection-appendix} explains why an independent sign family in $X$ can give an isometric copy of $\ell^1(\R)$ without yielding a bounded projection onto it.

\subsection{Operators and models}

A Hilbert space has a full dual in $\B$ by the uniqueness in the Riesz representation theorem. Its unit ball is weakly compact in the sense of set-indexed covers. We obtain this from the geometric argument of Delhomm\'e and Morillon~\cite{DM1999} for uniformly convex spaces (Theorem~\ref{uc:given-family}). For $H=\ell^2(\R)$, the compact operators and all Schatten classes $\mathcal S_p(H)$, $0<p<\infty$, can be coded by reals. Trace duality holds in $\B$, as does $\mathcal S_p(H)^*\cong\mathcal S_q(H)$ for conjugate $p,q\in(1,\infty)$. The existence of $\mathcal L(H)$ and the existence of the full dual of $\mathcal S_1(H)$ are each equivalent to $\Pow(\R)$ (Section~\ref{bro:compact-hilbert-section}).

For arbitrary Banach spaces, universal collection of bounded operators, of compact operators, and of nuclear operators each amounts to $\BD$ together with the existence of $E^\omega$ for every Banach space $E$ (Theorem~\ref{bop:global-equivalence}). A vector-valued power series gives a way to recover a sequence from an infinite subset of its graph. This proves that all such $E^\omega$ exist whenever every nonempty set is a surjective image of $\alpha\times\R$ for some ordinal $\alpha$ (Theorem~\ref{bop:SVC-real-closure}). Whether $\BD$ suffices in the base theory remains open (Question~\ref{bop:remaining-question}).

Part~\ref{part:models} constructs the models that separate the global principles and examines the local question for $X^*$. In parameterized random extensions of $L[A]$, Radon--Nikodym derivatives extend ground-model functionals, while permutation invariance bounds the number of definable sets of reals. The two arguments give the same external cardinality for the inner model's dual of $X$ and its power set of $\R$ (Theorem~\ref{gap:parameter-random-exact}). In the selective-ultrafilter extension $L(\R)[U]$, the corresponding question reduces to the number of residual Banach limits (Section~\ref{uf:section}). These constructions draw on work on definable measures and ultrafilters~\cite{PincusSolovay,BNSRandom} and on regularity in $L(\R)[U]$~\cite{DiPriscoTodorcevic1998}. Appendix~\ref{over:section} lists the set-existence results by space and by hypothesis.

\part{Completions and duality}
\label{part:foundations}

\section{Set theory and dependent choice}
\label{fnd:framework}

We work in classical first-order logic over the base theory
\[
  \B = \mathsf{ZF}^{-\mathcal P}_{\mathrm{Coll}} + \DC + \Pow(\omega).
\]
Here $\mathsf{ZF}^{-\mathcal P}_{\mathrm{Coll}}$ comprises Extensionality, Empty Set, Pairing, Union, Infinity, Foundation, and the full Separation and Collection schemes for arbitrary first-order formulas in the language of set theory. Over this base, Collection implies Replacement, whereas Replacement alone does not suffice to recover Collection in the absence of Power Set~\cite{GHJ}. Dependent Choice ($\DC$) asserts that every serial binary relation on a nonempty set admits an infinite sequence of successively related elements. We use the following consequence when the witnesses to be chosen are themselves functions. If $\forall n\in\omega\,\exists y\,\theta(n,y)$, Collection first gives a set $W$ containing a witness for each $n$. Separation on $W$ gives the nonempty sets of eligible witnesses, and countable choice, a consequence of $\DC$, selects one from each. When a witness is unique, Replacement alone collects its values over any given index set. We write $\N = \omega = \{0,1,2,\dots\}$, using $\omega$ primarily in ordinal and set-exponentiation notation (such as $I^\omega$ and $\Pow(\omega)$) and $\N$ for classical sequence spaces.

\subsection{Set-existence conventions and basic compactness}

For any set $A$, the predicate $\Pow(A)$ abbreviates the first-order formula
\[
  \exists P\,\forall z\,\bigl(z \in P \longleftrightarrow z \subseteq A\bigr),
\]
and we write $\AxPow$ for the universal Power Set Axiom $\forall A\,\Pow(A)$. The symbol $\mathcal P(A)$ is employed as a set term only when $\Pow(A)$ holds in the context under consideration. For any given set $A$, the set $A^{<\omega}$ of all finite sequences (words) from $A$, finite Cartesian products, and the set $[A]^{<\omega}$ of all finite subsets of $A$ exist in $\B$ by recursion on $\omega$ together with Replacement.

We take $\R$ to be the Dedekind reals. Since $\Pow(\omega)$ holds, a fixed enumeration of $\Q$ codes each real by a subset of $\omega$. A pairing function on $\omega$ codes a sequence of such cuts by one subset of $\omega$. Separation on $\mathcal P(\omega)$ and decoding by Replacement therefore give $\R^\omega$. Conversely, ternary expansions with digits $0$ and $2$ embed $2^\omega$ in $\R$. These injections and Cantor--Bernstein give fixed set-theoretic bijections among $\R$, $2^\omega$, $\R\times\R$, and $\R^\omega$.

All vector spaces in this paper are real and have set-sized carriers. Their operations and norms are set functions. A normed space is complete if every Cauchy sequence $\omega\to E$ converges. We use metric density and closedness for subsets of normed spaces unless another topology is specified.

\begin{definition}\label{fnd:dual-definition}
For a real normed space $E$, let $\Dual(E)$ assert that all bounded linear functionals $E \to \R$ form a set, and let $D_1(E)$ assert that all bounded linear functionals of operator norm at most $1$ form a set. Prior to establishing $\Dual(E)$, the symbols $E^*$ and $B_{E^*}$ denote the corresponding definable classes; each individual member of $E^*$ is a set function $E \to \R$.
\end{definition}

\begin{lemma}\label{fnd:unit-dual}
Over $\B$, $\Dual(E) \leftrightarrow D_1(E)$ for every normed space $E$. Whenever $\Dual(E)$ holds, $E^*$ equipped with the operator norm is a Banach space.
\end{lemma}
\begin{proof}
For any individual bounded linear functional $f : E \to \R$, Replacement on the closed unit ball $B_E = \{x \in E : \norm{x} \leq 1\}$ forms the bounded real set $\{\abs{f(x)} : x \in B_E\}$, whose supremum is $\norm{f}$. Separation extracts $B_{E^*}$ from $E^*$; conversely, $E^*$ is the Replacement image of $\N_{>0} \times B_{E^*}$ under $(n,f) \mapsto nf$.

Now suppose $E^*$ is a set, and let $(f_n)_{n\in\N}$ be a Cauchy sequence in $E^*$. The sequence $(\norm{f_n})$ is bounded, and for each $x \in E$ the scalar sequence $(f_n(x))$ is Cauchy in $\R$. Replacement over $E$ forms the pointwise limit $f(x) = \lim_{n\to\infty} f_n(x)$, which is linear and bounded. If $\norm{f_n - f_m} \leq \varepsilon$ for all $m,n \geq N$, passing to the limit as $m \to \infty$ yields $\abs{f_n(x) - f(x)} \leq \varepsilon\norm{x}$ for every $x \in E$, so $\norm{f_n - f} \leq \varepsilon$ for $n \geq N$.
\end{proof}

Write $\HB$ for the assertion that each bounded linear functional on a linear subspace of a real normed space has a norm-preserving extension to the whole space. The following principles concern the existence of sets:
\begin{itemize}
\item $\CE$: for every set $I$, all functions $\omega \to I$ form a set $I^\omega$;
\item $\BC$: every real normed space admits a Banach completion (a Banach space equipped with a linear isometric embedding having dense range);
\item $\ND$: $\Dual(E)$ holds for every real normed space $E$;
\item $\BD$: $\Dual(E)$ holds for every real Banach space $E$.
\end{itemize}

To treat non-metrizable topologies without presupposing $\Pow(K)$, we work with specified set-sized bases. Let $K$ be a set equipped with a set $\mathcal B$ of subsets of $K$ that covers $K$ and is closed under finite intersections. When a set-sized subbasis is specified, take $\mathcal B$ to consist of its finite intersections, including $K$ as the empty intersection. An individual subset $U \subseteq K$ is \emph{open} if every $x \in U$ belongs to some $V \in \mathcal B$ with $V \subseteq U$, and $F \subseteq K$ is \emph{closed} if $K \setminus F$ is open. We call $(K,\mathcal B)$ \emph{basically compact} if every set-sized subfamily $\mathcal U \subseteq \mathcal B$ covering $K$ admits a finite subcover.

Basic compactness is equivalent in $\B$ to the property that every set-indexed family $(F_i)_{i\in I}$ of closed subsets of $K$ with the finite intersection property satisfies $\bigcap_{i\in I} F_i \neq \varnothing$. Indeed, if $\bigcap_{i\in I} F_i = \varnothing$, Separation on $\mathcal B$ forms the basic cover $\{V \in \mathcal B : \exists i \in I\ (V \cap F_i = \varnothing)\}$; a finite subcover $V_1,\dots,V_m$ involves only finitely many indices $i_1,\dots,i_m$ (selected by finite logic without infinite choice), violating the finite intersection property of $F_{i_1},\dots,F_{i_m}$. Conversely, if a basic cover $\mathcal U$ had no finite subcover, the closed sets $K\setminus U$ for $U\in\mathcal U$ would have the finite intersection property and empty intersection. For a set-indexed cover by arbitrary open sets, Separation on $\mathcal B$ gives the basic refinement consisting of all basis elements contained in some member of the cover. A finite subcover of this refinement uses only finitely many original members. It follows that closed subsets and continuous images of basically compact spaces are basically compact for their specified bases.

In particular, whenever $Z$ is a set and $\Phi$ is a set of functions $Z \to \R$, the \emph{topology on $Z$ generated by $\Phi$} is equipped with the canonical set base of finite rational evaluation neighborhoods
\begin{equation}\label{fnd:evaluation-base}
  \bigl\{z \in Z : a_j < \varphi_j(z) < b_j \ (j < k)\bigr\},
  \qquad k \in \N,\ \varphi_j \in \Phi,\ a_j,b_j \in \Q.
\end{equation}
Finite-list coding over $\Phi \times \Q^2$ and Replacement form this base in $\B$. This convention applies uniformly to the weak topology on $B_E$ when $\Dual(E)$ holds (taking $\Phi = E^*$) and to the weak$^*$ topology on $B_{E^*}$ when $\Dual(E)$ holds (taking $\Phi = \{\widehat x : x \in E\}$).

\subsection{Baire category and fundamental Banach-space principles}
\label{bro:category-section}

The proofs by category use a sequence of closed subsets of the domain. This sequence exists even when the family of all closed subsets does not. For the corresponding arguments with Power Set, see Karagila~\cite[\S2.4]{Karagila}.

\begin{theorem}[Baire Category Theorem]\label{bro:baire}
In $\B$, every nonempty complete metric space $(M,d)$ is a Baire space: for every given sequence $(U_n)_{n\in\N}$ of dense open subsets of $M$, the intersection $\bigcap_{n\in\N} U_n$ meets every nonempty open subset of $M$.
\end{theorem}
\begin{proof}
Fix a nonempty open subset $W \subseteq M$. Consider the set $(M \times \Q_{>0})^{<\omega}$ of finite lists of pairs $(x,r)$ with $r < 2^{-k}$ at index $k$. Define a successor relation extending a valid list $(x_0,r_0),\dots,(x_n,r_n)$ by a pair $(x_{n+1},r_{n+1}) \in M \times \Q_{>0}$ satisfying
\[
  \overline{B}(x_{n+1},r_{n+1}) \subseteq B(x_n,r_n) \cap U_{n+1}, \qquad r_{n+1} < 2^{-(n+1)},
\]
initializing with $\overline{B}(x_0,r_0) \subseteq W \cap U_0$ and $r_0 < 1$. Openness and density of each $U_n$ guarantee that this relation is serial on the nonempty Separation subset of valid finite lists. Applying $\DC$ yields a single sequence $((x_n,r_n))_{n\in\N}$ whose centers $(x_n)$ form a Cauchy sequence in $M$. Its limit lies in $\bigcap_{n\in\N} \overline{B}(x_n,r_n) \subseteq W \cap \bigcap_{n\in\N} U_n$.
\end{proof}

\begin{theorem}[Banach--Steinhaus, Open Mapping, and Closed Graph]\label{bro:big-three}
The following hold in $\B$:
\begin{enumerate}
\item \emph{(Uniform Boundedness)} Let $E$ be a Banach space and $(T_i : E \to F_i)_{i\in I}$ a given set-indexed family of bounded linear operators into normed spaces. If $\{\norm{T_i x}:i\in I\}$ is bounded for each $x\in E$, then $\{\norm{T_i}:i\in I\}$ is bounded.
\item \emph{(Open Mapping and Bounded Inverse)} Every surjective bounded linear operator $T : E \to F$ between Banach spaces is open; in particular, every bounded linear bijection between Banach spaces has a bounded inverse.
\item \emph{(Closed Graph)} Every everywhere-defined linear operator $T : E \to F$ between Banach spaces whose graph is closed in $E \times F$ is bounded.
\end{enumerate}
\end{theorem}
\begin{proof}
For (i), Separation on $E$ and Replacement over $\N_{>0}$ form the sequence of closed sets
\[
  C_m = \bigl\{x \in E : \forall i \in I,\ \norm{T_i x} \leq m\bigr\},
  \qquad E = \bigcup_{m \geq 1} C_m.
\]
By Theorem~\ref{bro:baire} applied to the dense open complements of nowhere-dense sets, some $C_m$ contains an open ball $B(x_0,r)$. For $\norm{h} < r$, both $x_0$ and $x_0 + h$ lie in $C_m$, whence $\norm{T_i h} \leq 2m$ for all $i \in I$, so $\norm{T_i}\leq 2m/r$ for every $i\in I$.

For (ii), since $F = \bigcup_{n\geq 1} \overline{T(nB_E)}$, Theorem~\ref{bro:baire} yields some $\overline{T(nB_E)}$ with nonempty interior; taking differences and rescaling produces $\varepsilon > 0$ such that $B_F(0,\varepsilon) \subseteq \overline{T(B_E)}$. Fix $y\in B_F(0,\varepsilon/2)$. In $E^{<\omega}$ take the set of lists $(x_j)_{j<n}$ such that, for each $j<n$,
\[
  \norm{x_j}\leq 2^{-j-1},\qquad
  \norm[\bigg]{y-T\sum_{k\leq j}x_k}<\varepsilon 2^{-j-2}.
\]
The empty list belongs to this set. At length $n$ the residual has norm less than $\varepsilon 2^{-n-1}$. The rescaled closure inclusion therefore supplies $x_n\in 2^{-n-1}B_E$ extending the list. Dependent choice gives a sequence on which both bounds hold. Its sum $x\in B_E$ satisfies $Tx=y$. Thus $B_F(0,\varepsilon/2) \subseteq T(B_E)$, proving openness.

For (iii), the closed graph $G(T) \subseteq E \times F$ is a Banach space under the product norm $\norm{(x,y)} = \norm{x} + \norm{y}$, and the first coordinate projection $G(T) \to E$ is a bounded linear bijection. Its inverse $x \mapsto (x,Tx)$ is bounded by (ii), so $T$ is bounded.
\end{proof}

\subsection{Separable duals and separable-projection factorization}

On a separable normed space, the values of a bounded functional on a dense sequence determine the functional and give a real code for it.

\begin{lemma}\label{fnd:separable-dual}
In $\B$, every separable real normed space $E$ satisfies $\Dual(E)$, and $E^*$ admits an explicit injection into $\R$.
\end{lemma}
\begin{proof}
Fix a dense sequence $(x_n)_{n\in\N}$ in $E$. Using Separation on $\N_{>0} \times \R^\omega$, form the code set of pairs $(m,(a_n)_{n\in\N})$ satisfying
\[
  \abs[\bigg]{\sum_{j=1}^k q_j a_{n_j}} \leq m \norm[\bigg]{\sum_{j=1}^k q_j x_{n_j}}
\]
for every finite list of rational scalars $q_1,\dots,q_k \in \Q$ and indices $n_1,\dots,n_k \in \N$. Each such code defines a well-defined bounded $\Q$-linear functional on $\spanq\{x_n : n \in \N\}$, which extends uniquely by uniform continuity to a bounded $\R$-linear functional $f : E \to \R$ with $\norm{f} \leq m$ and $f(x_n) = a_n$. Every $f \in E^*$ arises from its canonical code $(\lfloor \norm{f}\rfloor + 1, (f(x_n))_{n\in\N})$. Replacement over the code set collects $E^*$, and sending $f \in E^*$ to $(f(x_n))_{n\in\N} \in \R^\omega \cong \R$ injects $E^*$ into $\R$.
\end{proof}

\begin{proposition}\label{fnd:projection-criterion}
Let $E$ be a normed space and $(P_s)_{s\in S}$ a set-indexed family of bounded linear projections on $E$ such that each range $P_s E$ is separable. If every individual bounded linear functional $f$ on $E$ satisfies $f = f \circ P_s$ for some $s \in S$, then $\Dual(E)$ holds in $\B$.
\end{proposition}
\begin{proof}
For each $s\in S$, Lemma~\ref{fnd:separable-dual} gives the set $D_s=(P_sE)^*$. Its uniqueness allows Replacement to collect the family $(D_s)_{s\in S}$. Every $g\in D_s$ gives a bounded functional $g\circ P_s$ on $E$. By hypothesis, every bounded functional on $E$ occurs in this way, so the Replacement image of $\{(s,g):s\in S,\ g\in D_s\}$ is $E^*$.
\end{proof}

\section{Banach completions, coordinate spaces, and power-set iteration}
\label{coord:section}

A vector with countable support can encode a sequence of indices. A bounded functional on finitely supported vectors can encode a subset of the index set. These two observations distinguish the existence of completions from the existence of duals. We use $c_0(I)$ and $\ell^p(I)$ for the full classes of functions $I\to\R$ satisfying the corresponding summability conditions.

\subsection{Universal completion and duals of finitely supported spaces}
\label{fnd:completions-section}

\begin{theorem}[Banach completions and countable powers]\label{fnd:completion}
Over $\B$, the following principles are equivalent:
\begin{enumerate}
\item $\BC$: every real normed space admits a Banach completion;
\item $\CE$: for every set $I$, the countable power $I^\omega$ exists as a set.
\end{enumerate}
\end{theorem}
\begin{proof}
Assume $\CE$ and let $E$ be a normed space. Separation in $E^\omega$ forms the set $C(E)$ of Cauchy sequences in $E$. Under the equivalence relation $a \sim b \Leftrightarrow \lim_{n\to\infty} \norm{a_n - b_n} = 0$, each equivalence class $[a]$ is obtained by Separation on $C(E)$, and Replacement forms the quotient carrier $\widehat E = \{[a] : a \in C(E)\}$. Termwise linear operations and $\norm{[a]} = \lim_{n\to\infty}\norm{a_n}$ make $\widehat E$ a normed space into which $E$ embeds isometrically with dense range via constant sequences $j : E \to \widehat E$. Given a Cauchy sequence $(y_n)$ in $\widehat E$, countable choice (a consequence of $\DC$) selects $x_n \in E$ with $\norm{j(x_n) - y_n} < 2^{-n}$; then $(x_n) \in C(E)$ and $[x] = \lim_{n\to\infty} y_n$ in $\widehat E$.

Conversely, assume $\BC$ and fix a nonempty set $I$ (for $I = \varnothing$, $I^\omega = \varnothing$). Put $J = I \times \omega$ and equip the space $E = c_{00}(J)$ of finitely supported functions $J \to \R$---constructed in $\B$ via finite lists of coordinate--value pairs---with its $\ell^1$ norm. Let $T : E \to F$ be a Banach completion. For each $j \in J$, define $\widetilde\delta_j : F \to \R$ without Hahn--Banach by the infimal convolution
\[
  \widetilde\delta_j(y) = \inf_{x \in E} \bigl(\delta_j(x) + \norm{y - Tx}\bigr).
\]
Since $\delta_j(x) + \norm{y - Tx} \geq -\norm{Tx} + \norm{y - Tx} \geq -\norm{y}$ and the value at $x = 0$ is $\norm{y}$, the infimum is finite; $\widetilde\delta_j$ is $1$-Lipschitz and agrees with $\delta_j \circ T^{-1}$ on $T[E]$, hence is the unique continuous linear extension of $\delta_j$. Replacement forms the family $(\widetilde\delta_j)_{j\in J}$.

For any individual set function $f : \omega \to I$, the partial sums $s_m(f) = \sum_{n<m} 3^{-(n+1)} e_{(f(n),n)}$ form a Cauchy sequence in $E$, converging in $F$ to a limit $y_f = \lim_{m\to\infty} T s_m(f)$ satisfying $\widetilde\delta_{(i,n)}(y_f) = 3^{-(n+1)}\ind_{\{f(n)\}}(i)$. By full Separation on $F$, form
\[
  A = \bigl\{y \in F : \forall n \in \omega\ \exists! i \in I\ \bigl(\widetilde\delta_{(i,n)}(y) = 3^{-(n+1)}\bigr)\bigr\}.
\]
Each $y \in A$ uniquely determines a function $f_y : \omega \to I$, and Replacement on $A$ forms $\{f_y : y \in A\}$. Because $y_f \in A$ and $f_{y_f} = f$ for every individual $f : \omega \to I$, this set is $I^\omega$.
\end{proof}

For the dual of $c_{00}(I)$, we will encode a sequence of binary digits at each coordinate. Write
\begin{equation}\label{fnd:cantor-codes}
  C = \left\{\sum_{n=0}^\infty 2\,3^{-(n+1)} b_n : b \in \{0,1\}^\omega\right\} \subseteq [0,1]
\end{equation}
for the middle-thirds Cantor set. Each $t\in C$ has a unique such expansion, whose binary digits we denote by $b_n(t)$.

\begin{theorem}\label{fnd:c00-power}
For every set $I$, equipping $c_{00}(I)$ with the $\ell^1$ norm,
\[
  \B \vdash \Dual(c_{00}(I)) \longleftrightarrow \Pow(I \times \omega).
\]
When an injection $I \times \omega \hookrightarrow I$ is given, this simplifies to $\Dual(c_{00}(I)) \leftrightarrow \Pow(I)$.
\end{theorem}
\begin{proof}
Assume $\Dual(c_{00}(I))$, so $D = B_{c_{00}(I)^*}$ is a set by Lemma~\ref{fnd:unit-dual}. Each individual subset $A \subseteq I \times \omega$ defines a function $g_A(i) = \sum_{n=0}^\infty 2\,3^{-(n+1)} \ind_A(i,n) \in C$ and a norm-at-most-one functional $f_A(x) = \sum_{i\in I} x_i g_A(i)$ in $D$. Separate from $D$ those $f$ satisfying $f(e_i) \in C$ for every $i \in I$, and decode $A_f = \{(i,n) \in I \times \omega : b_n(f(e_i)) = 1\}$. Replacement over the separated subset collects $\{A_f\}$, which contains every $A = A_{f_A}$ and hence equals $\mathcal P(I \times \omega)$.

Conversely, if $\Pow(I \times \omega)$ holds, coding a Dedekind cut on the $\omega$-fiber over each $i \in I$ produces the set $\R^I$ of all functions $I \to \R$. Separating $[-1,1]^I$ and applying Replacement via $g \mapsto \bigl(x \mapsto \sum_{i\in I} x_i g(i)\bigr)$ constructs $B_{c_{00}(I)^*}$, since every $f \in B_{c_{00}(I)^*}$ arises uniquely from $g(i) = f(e_i)$.
\end{proof}

\begin{corollary}[Universal duality principles]\label{fnd:universal-duals}
Over $\B$,
\[
  \ND \longleftrightarrow \AxPow,
  \qquad
  (\BC \wedge \BD) \longleftrightarrow \AxPow.
\]
\end{corollary}
\begin{proof}
Under $\AxPow$, function-graph power sets and Cauchy-sequence power sets yield both $\ND$ and $\BC \wedge \BD$. Conversely, applying $\ND$ to $c_{00}(I)$ gives $\Pow(I \times \omega)$ by Theorem~\ref{fnd:c00-power}, and restricting to $I \times \{0\}$ gives $\Pow(I)$. Under $\BC \wedge \BD$, complete $c_{00}(I)$ (in the $\ell^1$ norm) to a Banach space $F$; every individual bounded functional on $c_{00}(I)$ extends uniquely by uniform continuity (or via the scaled infimal formula in Theorem~\ref{fnd:completion}) to $F$, so restriction maps $F^*$ onto the full dual of $c_{00}(I)$. Theorem~\ref{fnd:c00-power} again gives $\Pow(I\times\omega)$ and hence $\Pow(I)$.
\end{proof}

\subsection{Formation and duality of general coordinate spaces}

For $1 \leq p < \infty$, an individual function $x : I \to \R$ belongs to $\ell^p(I)$ when the set of finite partial sums $\bigl\{\sum_{i\in A} \abs{x_i}^p : A \in [I]^{<\omega}\bigr\}$ is bounded in $\R$, with $\norm{x}_p$ defined as the $p$th root of its supremum; $x$ belongs to $c_0(I)$ when $\{i \in I : \abs{x_i} \geq \varepsilon\}$ is finite for every $\varepsilon > 0$, with $\norm{x}_\infty = \sup(\{0\}\cup\{\abs{x_i}:i\in I\})$.

\begin{theorem}[Coordinate-space formation]\label{coord:formation}
Fix any set $I$ and any real number $1 \leq p < \infty$. Over $\B$, the following assertions are equivalent:
\begin{enumerate}
\item the countable power $I^\omega$ exists as a set;
\item the full space $c_0(I)$ exists as a set;
\item the full space $\ell^p(I)$ exists as a set;
\item $c_{00}(I)$ with the supremum norm admits a Banach completion (or a linear isometric embedding into some Banach space);
\item $c_{00}(I)$ with the $\ell^p$ norm admits a Banach completion (or a linear isometric embedding into some Banach space).
\end{enumerate}
Whenever these equivalent conditions hold, $c_0(I)$ and $\ell^p(I)$ are Banach spaces in which $c_{00}(I)$ is norm dense.
\end{theorem}
\begin{proof}
For $I = \varnothing$, $I^\omega = \varnothing$ and all spaces are $\{0\}$; assume $I \neq \varnothing$.

Assume (i). Pairs $((i_n)_{n\in\omega},(a_n)_{n\in\omega})\in I^\omega\times\R^\omega$ parameterize all countably supported functions $I \to \R$ by assigning $a_n$ to $i_n$ at its first occurrence and $0$ outside $\{i_n : n \in \omega\}$; Replacement collects this set of functions. For any individual member $x$ of $c_0(I)$ or $\ell^p(I)$, each threshold set $F_m(x) = \{i \in I : \abs{x_i} \geq (m+1)^{-1}\}$ is finite, so $\supp(x) = \bigcup_{m\in\omega} F_m(x)$ is a countable union of finite sets. By countable choice (from $\DC$), $\supp(x)$ can be enumerated in $I^\omega$ (padding with a fixed element of $I$ if finite), so $x$ appears in the countably supported function set. Separation therefore forms the full spaces $c_0(I)$ and $\ell^p(I)$.

Finite threshold truncations prove density of $c_{00}(I)$ in $c_0(I)$, while choosing a finite subset $A \subseteq I$ within $\varepsilon^p$ of $\norm{x}_p^p$ leaves a complement of $\ell^p$ norm at most $\varepsilon$. For completeness, given a Cauchy sequence $(x^{(k)})_{k\in\N}$, Replacement over $I$ forms the coordinatewise limit $x_i = \lim_{k\to\infty} x_i^{(k)}$. Passing to the limit in every finite partial sum $\sum_{i\in A} \abs{x_i^{(k)} - x_i^{(m)}}^p \leq \varepsilon^p$ shows $x \in \ell^p(I)$ and $\norm{x^{(k)} - x}_p \to 0$; for $c_0(I)$, uniform coordinate convergence $\norm{x^{(k)} - x}_\infty < \varepsilon/2$ yields $\{i : \abs{x_i} \geq \varepsilon\} \subseteq \{i : \abs{x_i^{(k)}} \geq \varepsilon/2\}$, placing $x \in c_0(I)$ with $\norm{x^{(k)} - x}_\infty \to 0$. Thus (i) implies (ii)--(v), including the isometric embedding variants.

To prove (ii)$\Rightarrow$(i) and (iii)$\Rightarrow$(i), recall the Cantor set $C$ of~\eqref{fnd:cantor-codes}. Each individual $f : \omega \to I$ defines
\[
  x_f(i) = \sum_{n=0}^\infty 2\,3^{-(n+1)} \ind_{\{f(n)\}}(i) \in C \qquad (i \in I).
\]
For every finite $A \subseteq I$, $\sum_{i\in A} x_f(i) = \sum_{n=0}^\infty 2\,3^{-(n+1)} \ind_A(f(n)) \leq 1$, so $x_f \in \ell^1(I) \subseteq \ell^p(I) \cap c_0(I)$, and for each $n \in \omega$ one has $b_n(x_f(i)) = 1$ if and only if $i = f(n)$. If either $c_0(I)$ or $\ell^p(I)$ is a set, separate those vectors $x$ satisfying $x_i \in C$ for all $i \in I$ and $\forall n \in \omega\ \exists! i \in I\ (b_n(x_i) = 1)$. Replacement decodes the unique function $f_x : \omega \to I$ from each such $x$; since $f_{x_f} = f$, this forms $I^\omega$.

Finally, suppose $j : c_{00}(I) \to Y$ is a linear isometric embedding into a Banach space $Y$, where $c_{00}(I)$ carries either the $c_0$ or $\ell^p$ norm. For each $i \in I$, the infimal formula
\[
  \widetilde\delta_i(y) = \inf_{z \in c_{00}(I)} \bigl(z_i + \norm{y - jz}_Y\bigr)
\]
defines a $1$-Lipschitz function on $Y$ extending the $i$th coordinate functional on $j[c_{00}(I)]$ (linearity on $Y$ is not needed). Replacement over $I$ forms $(\widetilde\delta_i)_{i\in I}$. For any individual $f : \omega \to I$, the partial sums $s_m(f) = \sum_{n<m} 2\,3^{-(n+1)} e_{f(n)}$ are Cauchy in both norms (the tail norm is at most $\sum_{n\geq m} 2\,3^{-(n+1)} = 3^{-m}$), converging in $Y$ to a limit $y_f$ with $\widetilde\delta_i(y_f) = x_f(i)$. Separating from $Y$ those $y$ with $\widetilde\delta_i(y) \in C$ for all $i \in I$ and $\forall n \in \omega\ \exists! i \in I\ (b_n(\widetilde\delta_i(y)) = 1)$ and decoding by Replacement yields $I^\omega$.
\end{proof}

\begin{corollary}\label{coord:hilbert-formation}
Over $\B$, the assertion that $\ell^2(I)$ exists for every set $I$ is equivalent to $\CE$ and to $\BC$.
\end{corollary}
\begin{proof}
Combine Theorem~\ref{coord:formation} for $p = 2$ with Theorem~\ref{fnd:completion}.
\end{proof}

\begin{proposition}[Coordinate-space dualities]\label{coord:dualities}
Let $I$ be a set.
\begin{enumerate}
\item If $I^\omega$ exists, then the canonical full-dual isometric identifications
\[
  c_0(I)^* = \ell^1(I), \qquad
  \ell^p(I)^* = \ell^q(I) \quad \Bigl(1 < p < \infty,\ \frac{1}{p} + \frac{1}{q} = 1\Bigr)
\]
hold in $\B$, and $\Dual(\ell^1(I)) \leftrightarrow \Pow(I \times \omega)$.
\item Without assuming $I^\omega$, the full space $\ell^\infty(I)$ exists as a set if and only if $\Pow(I \times \omega)$ holds. In particular, $\ell^\infty(\N)$ exists in $\B$ and $\ell^1(\N)^* = \ell^\infty(\N)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Under $I^\omega$, Theorem~\ref{coord:formation} furnishes all spaces $c_0(I)$ and $\ell^r(I)$ ($1 \leq r < \infty$). For any individual $f \in c_0(I)^*$, setting $b_i = f(e_i)$ and testing on $\sum_{i\in A} \sgn(b_i)e_i$ for finite $A \subseteq I$ gives $\sum_{i\in A} \abs{b_i} \leq \norm{f}$, so $b \in \ell^1(I)$ and density of $c_{00}(I)$ forces $f(x) = \sum_{i\in I} x_i b_i$ with $\norm{f} = \norm{b}_1$. Finite-dimensional H\"older duality and density similarly identify each individual functional on $\ell^p(I)$ ($1 < p < \infty$) with a unique $b \in \ell^q(I)$ of equal norm; Replacement over $\ell^1(I)$ and $\ell^q(I)$ forms the full duals. Since $c_{00}(I)$ is dense in $\ell^1(I)$, restriction and unique continuous extension establish $\Dual(\ell^1(I)) \leftrightarrow \Dual(c_{00}(I)) \leftrightarrow \Pow(I \times \omega)$ via Theorem~\ref{fnd:c00-power}.

For (ii), $\Pow(I \times \omega)$ forms $\R^I$ by Dedekind-cut coding, from which Separation extracts $\ell^\infty(I)$; conversely, separating $C$-valued functions from $\ell^\infty(I)$ and decoding ternary digits recovers $\mathcal P(I \times \omega)$ as in Theorem~\ref{fnd:c00-power}. Taking $I = \N$ and using $\Pow(\omega)$ yields $\ell^\infty(\N)$ and $\ell^1(\N)^* = \ell^\infty(\N)$ in $\B$.
\end{proof}

\subsection{Power-set propagation under \texorpdfstring{$\BD$}{BD} and real-surjective universes}

\begin{theorem}[Power-set propagation under $\BD$]\label{coord:BD-powers}
Over $\B$, the universal Banach-duality principle $\BD$ implies
\[
  I^\omega \text{ exists} \quad\Longrightarrow\quad \Pow(I \times \omega)
\]
for every set $I$. Whenever $I^\omega$ exists, $\BD$ supplies every finite power-set iterate $\mathcal P^n(I)$ together with its countable power $(\mathcal P^n(I))^\omega$. In particular, for every finite $n < \omega$,
\[
  \B + \BD \vdash \Pow^n(\R),
\]
without any Hahn--Banach assumption.
\end{theorem}
\begin{proof}
If $I^\omega$ exists, Theorem~\ref{coord:formation} forms the Banach space $\ell^1(I)$; applying $\BD$ and Proposition~\ref{coord:dualities}(i) yields $\Pow(I \times \omega)$. Writing $J = \mathcal P(I)$, restriction to $I \times \{0\}$ forms $J$, while decomposing each $S \subseteq I \times \omega$ into its sequence of vertical sections $(\{i \in I : (i,n) \in S\})_{n\in\omega}$ via Replacement over $\mathcal P(I \times \omega)$ collects the full countable power $J^\omega$. Thus $\BD$ propagates the conjunction ``$I$ exists and $I^\omega$ exists'' to $(\mathcal P(I), \mathcal P(I)^\omega)$. Since $\R$ and $\R^\omega$ exist in $\B$, finite induction yields $\Pow^n(\R)$ for each fixed $n < \omega$.
\end{proof}

Thus $\BD$ gives all finite iterates of the power set of $\R$. The strong-limit model in Theorem~\ref{glob:strong-limit-cut} separates $\BD$ from the full Power Set Axiom.

\begin{corollary}[Real-surjective universes]\label{coord:real-surjective}
If, in addition to $\B$, every nonempty set is a surjective image of $\R$, then
\[
  \CE + \BC + \neg\Pow(\R) + \neg\BD
\]
holds.
\end{corollary}
\begin{proof}
Given a nonempty set $I$ and a surjection $p : \R \twoheadrightarrow I$, Replacement on $\R^\omega$ forms $\{(p(r_n))_{n\in\omega} : (r_n) \in \R^\omega\}$; countable choice lifts every individual sequence $\omega \to I$ through the nonempty fibers of $p$, proving $\CE$ and hence $\BC$ (Theorem~\ref{fnd:completion}). If $\Pow(\R)$ held, a surjection $\R \twoheadrightarrow \mathcal P(\R)$ would violate Cantor's diagonal theorem; hence $\neg\Pow(\R)$, and Theorem~\ref{coord:BD-powers} forces $\neg\BD$.
\end{proof}

Mumford and Friedman~\cite[Appendix]{MF} discuss real-generated levels with this surjectivity property.

\subsection{Real-indexed coordinate spaces}
\label{fnd:real-spaces-section}

For index sets $I \subseteq \R$, coordinate spaces require nothing beyond $\B$ and carry canonical real encodings.

\begin{proposition}\label{fnd:real-spaces}
For every subset $I \subseteq \R$ and every $1 \leq p < \infty$, the full spaces $c_0(I)$ and $\ell^p(I)$ exist in $\B$, are Banach spaces with $c_{00}(I)$ norm dense, and admit explicit injections into $\R$.
\end{proposition}
\begin{proof}
Since $I \subseteq \R$, Separation on $\R^\omega$ immediately forms $I^\omega$, so Theorem~\ref{coord:formation} establishes the existence, completeness, and finite-support density of $c_0(I)$ and $\ell^p(I)$. To construct a canonical injection into $\R$, list the pairs $(i,a_i)$ for $i\in F_n(a)=\{i\in I:\abs{a_i}\geq(n+1)^{-1}\}$ in increasing order of $i$. Code each finite list by a real, recording its length as well as its entries, and code the sequence of these reals in $\R^\omega\cong\R$. This includes the empty list at any threshold. Because $a$ vanishes outside $\bigcup_{n\in\N} F_n(a)$, this real code uniquely determines $a$ without invoking any arbitrary enumeration choice.
\end{proof}

\begin{proposition}\label{fnd:coordinate-duality}
For every $I \subseteq \R$, the canonical full-dual identifications
\[
  c_0(I)^* = \ell^1(I), \qquad
  \ell^p(I)^* = \ell^q(I) \quad \Bigl(1 < p < \infty,\ \frac{1}{p} + \frac{1}{q} = 1\Bigr)
\]
hold in $\B$.
\end{proposition}
\begin{proof}
Immediate from Proposition~\ref{coord:dualities}(i), since $I^\omega$ exists in $\B$ for $I \subseteq \R$.
\end{proof}

\begin{theorem}\label{fnd:l1-real-power}
Over $\B$,
\[
  \Dual(\ell^1(\R)) \longleftrightarrow \Iter_2(c_0(\R)) \longleftrightarrow \Pow(\R).
\]
\end{theorem}
\begin{proof}
Since $c_0(\R)^* = \ell^1(\R)$ in $\B$ by Proposition~\ref{fnd:coordinate-duality}, the first two assertions coincide, and Proposition~\ref{coord:dualities}(i) gives $\Dual(\ell^1(\R)) \leftrightarrow \Pow(\R \times \omega) \leftrightarrow \Pow(\R)$ via the canonical bijection $\R \times \omega \cong \R$. Explicitly, each $A \subseteq \R$ induces $f_A(a) = \sum_{r\in A} a_r \in B_{\ell^1(\R)^*}$ satisfying $f_A(e_r) = \ind_A(r)$, while conversely the real injection $\ell^1(\R) \hookrightarrow \R$ of Proposition~\ref{fnd:real-spaces} codes functional graphs on $\ell^1(\R)$ as subsets of $\R$.
\end{proof}

\section{Hilbert spaces, uniform convexity, and weak compactness}
\label{bro:hilbert-section}

Nearest-point minimization produces the full dual of an individual Hilbert space. For uniformly convex Banach spaces, a related small-diameter argument gives compactness for any prescribed family of functionals.

\subsection{Individual Hilbert-space theory and Riesz duality}

For work on nearest points, Riesz representation, and adjoints under weak choice assumptions, see Blackadar, Farah, and Karagila~\cite[\S\S2,7]{BFK_Hilbert}. Here we use $\DC$ to obtain a minimizing sequence and Replacement to collect the representing functionals.

\begin{theorem}[Hilbert-space core in $\B$]\label{bro:hilbert-core}
For every given real Hilbert space $H$, the theory $\B$ proves:
\begin{enumerate}
\item every nonempty closed convex subset $C \subseteq H$ admits a unique point of least distance from each $x \in H$;
\item every closed linear subspace $M \subseteq H$ admits a unique orthogonal projection $P_M : H \to M$;
\item the full continuous dual $H^*$ exists as a set and is canonically isometric to $H$; consequently, all finite iterated full duals of $H$ exist and $H$ is canonically reflexive;
\item every individual bounded linear operator $T : H \to K$ into a Hilbert space $K$ possesses a unique bounded adjoint $T^* : K \to H$ with $\norm{T^*} = \norm{T}$.
\end{enumerate}
\end{theorem}
\begin{proof}
For (i), let $d = \inf_{z\in C} \norm{x - z}$. Countable choice selects $z_n \in C$ with $\norm{x - z_n}^2 < d^2 + 2^{-n}$. Convexity places $(z_n + z_m)/2 \in C$, and the parallelogram law gives
\[
  \norm{z_n - z_m}^2 = 2\norm{x - z_n}^2 + 2\norm{x - z_m}^2 - 4\norm[\Big]{x - \frac{z_n + z_m}{2}}^2 \leq 2(2^{-n} + 2^{-m}).
\]
Thus $(z_n)$ converges to a minimizer in $C$. The same parallelogram identity applied to two minimizers gives their squared distance at most $4d^2-4d^2=0$.

For (ii), assigning to each $x \in H$ its unique nearest point $P_M x \in M$ via Replacement over $H$ produces $P_M : H \to M$; varying along $P_M x + t m$ ($t \in \R$, $m \in M$) yields $x - P_M x \perp M$, whence linearity and $\norm{P_M} \leq 1$ follow from uniqueness and Pythagoras' identity.

For (iii), any nonzero individual bounded linear functional $f : H \to \R$ has closed affine hyperplane $C = \{x \in H : f(x) = 1\}$, whose nearest point $z \in C$ to $0$ is nonzero and orthogonal to $\ker f$, yielding $f(x) = \langle x, z/\norm{z}^2\rangle$ uniquely with $\norm{f} = \norm{z/\norm{z}^2}$. Conversely, for each $y \in H$, Replacement on $H$ forms the functional graph $\ell_y(x) = \langle x,y\rangle$, and a second Replacement over $H$ forms $H^* = \{\ell_y : y \in H\} \cong H$. Iterating this isometric Hilbert structure gives $\Iter_n(H)$ for every $n$, and representing $\Phi \in H^{**}$ via $y \mapsto \Phi(\ell_y)$ shows surjectivity of the canonical evaluation map $H \to H^{**}$.

For (iv), for each $y \in K$ the functional $x \mapsto \langle Tx, y\rangle$ has a unique Riesz representative $T^* y \in H$; Replacement over $K$ forms $T^* : K \to H$, which is linear with $\norm{T^*} = \norm{T}$.
\end{proof}

\begin{remark}\label{bro:hilbert-collection-distinction}
Each given closed subspace has a projection, and each given bounded operator has an adjoint. For $H=\ell^2(\R)$, either of the families of all closed subspaces or all bounded operators exists exactly when $\Pow(\R)$ holds (Corollary~\ref{bro:hilbert-operator-dichotomy}).
\end{remark}

\subsection{Uniform convexity and Delhomm\'e--Morillon weak compactness}
\label{uc:section}

Delhomm\'e and Morillon~\cite{DM1999} proved in $\mathsf{ZF} + \DC$ that the closed unit ball of every uniformly convex Banach space is weakly compact. Replacing the power-set lattice of closed convex subsets by a set lattice constructed from finite lists of rational halfspaces and concentric balls adapts their geometric argument to $\B$.

\begin{theorem}[Weak-$\Phi$ compactness under uniform convexity]\label{uc:given-family}
Let $E$ be a uniformly convex Banach space and $\Phi$ any given set of bounded linear functionals on $E$. In $\B$, the closed unit ball $B_E$ is basically compact for the topology generated by $\Phi$. In particular, if $\Dual(E)$ holds, $B_E$ is weakly compact.
\end{theorem}
\begin{proof}
Write $B = B_E$, equipped with the rational-interval evaluation base~\eqref{fnd:evaluation-base} determined by $\Phi$. Let $\mathcal C$ be the set of all subsets of $B$ obtained by intersecting a concentric closed ball $B_r = \{x \in B : \norm{x} \leq r\}$ ($r \in [0,1]$) with finitely many closed rational halfspaces $\{x \in B : \varphi(x) \leq q\}$ or $\{x \in B : \varphi(x) \geq q\}$ ($\varphi \in \Phi$, $q \in \Q$). Finite-list coding over $[0,1] \times (\Phi \times \Q \times \{0,1\})^{<\omega}$ and Replacement form $\mathcal C$; every member of $\mathcal C$ is norm-closed and convex. Forming finite unions of members of $\mathcal C$ via $[\mathcal C]^{<\omega}$ yields a set lattice $\mathcal T$ closed under finite unions and finite intersections and containing $\varnothing$, $B$, and every $B_r$ ($r \in [0,1]$). Because the complement in $B$ of each basic open set~\eqref{fnd:evaluation-base} is a finite union of closed rational halfspaces and hence lies in $\mathcal T$, every subset of $B$ closed in the $\Phi$-topology is an intersection of members of $\mathcal T$.

Let $(K_i)_{i\in I}$ be a set-indexed family of $\Phi$-closed subsets of $B$ with the finite intersection property. Separation on $\mathcal T$ forms the proper lattice filter
\[
  \mathcal F = \bigl\{A \in \mathcal T : \exists F \in [I]^{<\omega}\ \bigl(\bigcap_{i\in F} K_i \subseteq A\bigr)\bigr\}.
\]
Since each $K_i$ is an intersection of members of $\mathcal T$, each of which belongs to $\mathcal F$, we have $\bigcap \mathcal F = \bigcap_{i\in I} K_i$. Define
\[
  R = \inf\bigl\{r \in [0,1] : B_r \cap A \neq \varnothing \text{ for every } A \in \mathcal F\bigr\}.
\]
If $R = 0$, every $A \in \mathcal F$ contains vectors of arbitrarily small norm and, being norm-closed, contains $0$; thus $0 \in \bigcap_{i\in I} K_i$.

Suppose $R>0$. Adjoin to $\mathcal F$ all $B_s$ with $R<s\leq 1$ and let $\mathcal F_c$ be the filter they generate in $\mathcal T$. Finite intersections with these balls are nonempty by the definition of $R$, so $\mathcal F_c$ is proper. Every proper filter $\mathcal G$ containing $\mathcal F_c$ has radial infimum $R$. Indeed, $\mathcal F\subseteq\mathcal G$ gives the lower bound, and each $B_s$ with $R<s\leq1$ meets every member of $\mathcal G$. When $R=1$ the upper bound follows from $B_1=B$. The generated filter $\mathcal F_c$ exists by Separation on $\mathcal T$.

Fix $n$ and choose $0<\delta<1$ such that two points of $B$ at distance at least $2^{-n-1}$ have midpoint of norm at most $1-\delta$. For $R<1$, choose $R<r'_n\leq1$ close enough to $R$ that $r'_n(1-\delta)<R$. For $R=1$, take $r'_n=1$. In both cases choose $r_n$ with $r'_n(1-\delta)<r_n<R$. Two points in $B_{r'_n}$ at distance at least $2^{-n-1}$ have midpoint of norm at most $r'_n(1-\delta)$, by applying uniform convexity after division by $r'_n\leq1$. Hence every convex subset of $B_{r'_n}\setminus B_{r_n}$ has diameter at most $2^{-n-1}<2^{-n}$.

For any proper filter $\mathcal G \supseteq \mathcal F_c$ in $\mathcal T$ and any $n \in \N$, the radial equality forces some $A \in \mathcal G$ to be disjoint from $B_{r_n}$. Since $B_{r'_n} \in \mathcal G$, we may write $A \cap B_{r'_n} = C_1 \cup \dots \cup C_m \in \mathcal G$ with $C_j \in \mathcal C$. Each $C_j$ is convex and lies in $\{x : r_n < \norm{x} \leq r'_n\}$, so $\diam(C_j) < 2^{-n}$. Moreover, at least one $C_j$ meets every member of $\mathcal G$ (otherwise intersecting one $\mathcal G$-witness disjoint from each $C_j$ would contradict $A \cap B_{r'_n} \in \mathcal G$).

By Separation on $\mathcal C^{<\omega}$, form the set of lists $(C_j)_{j<n}$ such that $\diam(C_j)<2^{-j}$ for each $j<n$ and $\mathcal F_c\cup\{C_j:j<n\}$ has the finite intersection property. The empty list is valid. A valid list generates a proper filter in $\mathcal T$ by Separation, and the preceding argument for that filter supplies a valid successor. Dependent choice gives a sequence $(C_n)$ with all its initial segments valid. Thus $\mathcal F_c\cup\{C_n:n\in\N\}$ has the finite intersection property. Put $D_n = \bigcap_{j\leq n} C_j \neq \varnothing$ and select $x_n \in D_n$ by countable choice. Then $(x_n)$ is Cauchy in $E$, and its limit $x \in B$ belongs to every norm-closed $D_n$. For every $A \in \mathcal F_c$, $A \cap D_n \neq \varnothing$ implies $\operatorname{dist}(x,A) \leq \diam(D_n) < 2^{-n}$ for all $n$, so norm-closedness of $A$ yields $x \in A$. Thus $x \in \bigcap \mathcal F = \bigcap_{i\in I} K_i$.
\end{proof}

\begin{corollary}\label{uc:hilbert}
In $\B$, the closed unit ball of every given Hilbert space $H$ is weakly compact. In particular, $B_{\ell^2(\R)}$ is weakly compact even when $\Pow(\R)$ fails and $\mathcal L(\ell^2(\R))$ is not a set.
\end{corollary}
\begin{proof}
The parallelogram law implies uniform convexity of $H$, and Theorem~\ref{bro:hilbert-core}(iii) provides $H^*$ as a set; apply Theorem~\ref{uc:given-family} with $\Phi = H^*$.
\end{proof}

\section{Finite dual hierarchies and the bidual of \texorpdfstring{$C([0,1])$}{C([0,1])}}
\label{fnd:hierarchy-section}

For $c_0(\R)$ and $c_0(\N)$, the Hahn--Banach theorem allows each successive dual to encode one further power set. For $C([0,1])$, an explicit projection onto the atomic functionals already determines when the bidual exists.

\subsection{Independent sign families and dual hierarchies under Hahn--Banach}

With the $\ell^1$ norm on an algebraic direct sum, one Hahn--Banach extension gives simultaneous extensions for a set-indexed family.

\begin{lemma}[Simultaneous Hahn--Banach extension]\label{fnd:simultaneous-extension}
Assume $\HB$. Let $Y \subseteq E$ be a linear subspace of a normed space $E$ and $(f_a)_{a\in A}$ a set-indexed family of linear functionals on $Y$ with $\norm{f_a} \leq 1$ for all $a \in A$. Then there exists a set-indexed family $(\widetilde f_a)_{a\in A}$ of linear extensions to $E$ with $\norm{\widetilde f_a} \leq 1$ for all $a \in A$.
\end{lemma}
\begin{proof}
Construct the algebraic direct sums $V = c_{00}(A,E)$ and $W = c_{00}(A,Y)$ via finite lists, equipped with $\norm{(x_a)_{a\in A}} = \sum_{a\in A} \norm{x_a}_E$. The functional $F((y_a)) = \sum_{a\in A} f_a(y_a)$ on $W$ has norm at most $1$ and extends by $\HB$ to $G : V \to \R$ with $\norm{G} \leq 1$. Setting $\widetilde f_a = G \circ \iota_a$ along the coordinate embeddings $\iota_a : E \to V$ and applying Replacement over $A$ forms $(\widetilde f_a)_{a\in A}$.
\end{proof}

To propagate $\ell^1$-bases to the next dual level, we use the classical finite-pattern independent-family construction of Fichtenholz, Kantorovitch, and Hausdorff~\cite{Hausdorff}.

\begin{lemma}\label{fnd:independent-family}
Let $I$ be an infinite set equipped with an injection $\omega \times I^{<\omega} \hookrightarrow I$. If $\Pow(I)$ holds, there exists a set-indexed family $(u_A)_{A\subseteq I}$ in $\ell^\infty(I)$ such that for all distinct $A_1,\dots,A_m \subseteq I$ and all $c_1,\dots,c_m \in \R$,
\[
  \norm[\bigg]{\sum_{j=1}^m c_j u_{A_j}}_\infty = \sum_{j=1}^m \abs{c_j}.
\]
\end{lemma}
\begin{proof}
Form the set $D(I) = \bigcup_{n<\omega} \bigl(I^n \times \mathcal P(2^n)\bigr)$ by finite-list recursion. For $t = (i_0,\dots,i_{n-1}) \in I^n$ and $A \subseteq I$, set $v_A(t) = (\ind_A(i_0),\dots,\ind_A(i_{n-1})) \in 2^n$ and define $u_A^0(t,K) = 1$ if $v_A(t) \in K$ and $-1$ otherwise. Given distinct $A_1,\dots,A_m \subseteq I$, selecting one element from each nonempty symmetric difference $A_j \triangle A_k$ ($j \neq k$) produces a tuple $t$ on which $v_{A_1}(t),\dots,v_{A_m}(t)$ are pairwise distinct, so suitable $K \subseteq 2^n$ realize every sign pattern $(\pm 1)^m$ on $(u_{A_j}^0(t,K))_{j=1}^m$. Transferring $u_A^0$ along the induced injection $D(I) \hookrightarrow \omega \times I^{<\omega} \hookrightarrow I$ (extending by $0$ outside its range) gives $(u_A)_{A\subseteq I}$ inside $\ell^\infty(I)$, which exists as a set by Proposition~\ref{coord:dualities}(ii) because $I \times \omega \hookrightarrow I$ and $\Pow(I)$ holds.
\end{proof}

\begin{corollary}\label{fnd:real-independent-family}
In $\B$, there exists a set-indexed family $(u_r)_{r\in\R}$ in $\{-1,1\}^\N$ such that every finite sign pattern on distinct indices $r_1,\dots,r_m \in \R$ is realized at infinitely many coordinates $n \in \N$. In particular,
\[
  \norm[\bigg]{\sum_{j=1}^m c_j u_{r_j}}_\infty = \sum_{j=1}^m \abs{c_j}
\]
for all distinct $r_1,\dots,r_m \in \R$ and $c_1,\dots,c_m \in \R$.
\end{corollary}
\begin{proof}
Associate to each $r \in \R$ a canonical subset $A_r \subseteq \N$ with $r \mapsto A_r$ injective, apply the construction of Lemma~\ref{fnd:independent-family} on the countable set $D(\N)$, and pull back along an explicit surjection $\N \twoheadrightarrow D(\N)$ taking every value infinitely often.
\end{proof}

By Corollary~\ref{an:independent-uncomplemented} in Appendix~\ref{an:projection-appendix}, the resulting closed linear span $\overline{\spanr}\{u_r : r \in \R\} \subseteq \ell^\infty(\N)$ is isometric to $\ell^1(\R)$ and admits no bounded linear projection from $\ell^\infty(\N)$.

Define inductively $I_0 = \R$ and $I_{k+1} = \mathcal P(I_k)$ whenever this power set exists. Each $I_k$ carries explicit injections
\[
  \R \hookrightarrow I_k, \qquad \omega \times I_k^{<\omega} \hookrightarrow I_k, \qquad I_k \times \R \hookrightarrow I_k.
\]
For $I_0=\R$ these injections follow from the fixed real codings. For the induction, suppose $J=I_k$ and fix an injection $e:\omega\times J\to J$ and $j_0\in J$. Encode $(n,(S_0,\ldots,S_{m-1}))\in\omega\times\mathcal P(J)^{<\omega}$ by the subset
\[
  \{e(2\langle m,n\rangle+1,j_0)\}\cup\bigcup_{i<m}e[\{2i\}\times S_i]
\]
of $J$, where $\langle\cdot,\cdot\rangle$ is a fixed pairing of natural numbers. The unique odd block records $m$ and $n$, and the even blocks recover all $S_i$, including empty entries. Singletons embed $\R$ in $\mathcal P(J)$ through its given embedding into $J$. Applying the finite-list code to pairs gives $\mathcal P(J)\times\R\hookrightarrow\mathcal P(J)$.

\begin{theorem}[Inductive dual step]\label{fnd:dual-step}
Assume $\HB$, let $I = I_k$ be one of the index sets above, and let $E$ be a normed space admitting an injection $E \hookrightarrow I$ and a set-indexed family $(x_i)_{i\in I}$ in $E$ satisfying $\norm{\sum_{i\in F} a_i x_i} = \sum_{i\in F} \abs{a_i}$ for every finite $F \subseteq I$ and $a_i \in \R$. Then
\[
  \Dual(E) \longleftrightarrow \Pow(I).
\]
When these hold, $E^*$ injects into $\mathcal P(I)$ and contains an isometric $\ell^1$-family indexed by $\mathcal P(I)$.
\end{theorem}
\begin{proof}
On $Y = \spanr\{x_i : i \in I\}$, each individual $A \subseteq I$ defines $f_A\bigl(\sum_{i\in F} a_i x_i\bigr) = \sum_{i\in A \cap F} a_i$ of norm at most $1$, which extends by $\HB$ to $\widetilde f_A \in B_{E^*}$ satisfying $\widetilde f_A(x_i) = \ind_A(i)$. If $B_{E^*}$ is a set, separating $\{g \in B_{E^*} : \forall i \in I\ (g(x_i) \in \{0,1\})\}$ and taking the Replacement image under $g \mapsto \{i \in I : g(x_i) = 1\}$ recovers $\mathcal P(I)$.

Conversely, under $\Pow(I)$, the injections $E \times \R \hookrightarrow I \times \R \hookrightarrow I$ encode functional graphs $E \to \R$ as subsets of $I$, so Separation and Replacement on $\mathcal P(I)$ construct $E^*$ together with an injection $E^* \hookrightarrow \mathcal P(I)$. Finally, using $(u_A)_{A\subseteq I}$ from Lemma~\ref{fnd:independent-family}, the functionals $h_A\bigl(\sum_{i\in F} a_i x_i\bigr) = \sum_{i\in F} a_i u_A(i)$ on $Y$ have norm at most $1$, and their simultaneous extensions $(\widetilde h_A)_{A\subseteq I}$ supplied by Lemma~\ref{fnd:simultaneous-extension} satisfy $\norm{\sum_{j=1}^m c_j \widetilde h_{A_j}}_{E^*} = \sum_{j=1}^m \abs{c_j}$ by restriction to $Y$ and the triangle inequality.
\end{proof}

\begin{definition}\label{fnd:iteration}
For $n \in \N$, let $\Iter_n(E)$ assert the existence of a chain of full continuous dual sets $E_0 = E$ and $E_{j+1} = E_j^*$ for $0 \leq j < n$ (with $\Iter_0(E)$ vacuously true). Let $\Pow^k(\R)$ assert the existence of the first $k$ successive power sets $I_1 = \mathcal P(\R),\dots,I_k = \mathcal P(I_{k-1})$, with $\Pow^0(\R)$ vacuously true.
\end{definition}

\begin{theorem}[Finite dual hierarchies under $\HB$]\label{fnd:finite-hierarchy}
For each fixed $n$, the theory $\B + \HB$ proves
\[
  \Iter_n(c_0(\R)) \longleftrightarrow \Pow^{n-1}(\R) \quad (n \geq 1),
  \qquad
  \Iter_n(c_0(\N)) \longleftrightarrow \Pow^{n-2}(\R) \quad (n \geq 2).
\]
\end{theorem}
\begin{proof}
In $\B$, $c_0(\R)^* = \ell^1(\R)$ embeds into $I_0 = \R$ (Propositions~\ref{fnd:real-spaces} and~\ref{fnd:coordinate-duality}) and carries its standard unit-vector $\ell^1(\R)$-basis $(e_r)_{r\in\R}$; finite induction via Theorem~\ref{fnd:dual-step} yields the first equivalence. Similarly, $c_0(\N)^* = \ell^1(\N)$ and $\ell^1(\N)^* = \ell^\infty(\N)$ exist in $\B$, and $\ell^\infty(\N)$ injects into $I_0 = \R$ while containing the $\ell^1(\R)$-family $(u_r)_{r\in\R}$ of Corollary~\ref{fnd:real-independent-family}; applying Theorem~\ref{fnd:dual-step} inductively from the second dual onward proves the second equivalence.
\end{proof}

\subsection{The bidual of \texorpdfstring{$C([0,1])$}{C([0,1])}}
\label{cont:section}

Write $K=[0,1]$ and $E=C(K)$ with the supremum norm. A continuous function is determined by its restriction to $K\cap\Q$. The bounded, uniformly continuous functions on $K\cap\Q$ form a set of real codes, and each code extends uniquely to $K$. This constructs $E$ in $\B$. Rational piecewise-linear functions are dense in $E$, so Lemma~\ref{fnd:separable-dual} gives $D=E^*$ together with an injection $D\hookrightarrow\R$. We shall use a complemented copy of $\ell^1(K)$ in $D$ to recover $\mathcal P(K)$ from the next dual.

\begin{lemma}[{Atomic retraction on $C([0,1])^*$}]\label{cont:atomic-retraction}
In $\B$, there exist contractive linear maps
\[
  A : \ell^1(K) \longrightarrow C(K)^*, \qquad
  P : C(K)^* \longrightarrow \ell^1(K), \qquad P \circ A = \id_{\ell^1(K)}.
\]
In particular, $A$ is a linear isometry onto a $1$-complemented closed subspace of $C(K)^*$.
\end{lemma}
\begin{proof}
Every individual $\varphi \in D = C(K)^*$ admits a Riesz--Kantorovich Jordan decomposition $\varphi = \varphi^+ - \varphi^-$ into positive bounded linear functionals in $\B$: for $f \geq 0$ in $C(K)$, define $\varphi^+(f) = \sup\{\varphi(g) : g \in C(K),\ 0 \leq g \leq f\}$; for $0 \leq g \leq f_1 + f_2$, the pointwise lattice decomposition $g = (g \wedge f_1) + (g - g \wedge f_1)$ in $C(K)$ proves additivity $\varphi^+(f_1 + f_2) = \varphi^+(f_1) + \varphi^+(f_2)$, and setting $\varphi^+(f) = \varphi^+(f^+) - \varphi^+(f^-)$ and $\varphi^- = \varphi^+ - \varphi$ forms $\varphi^\pm \in D$ by Replacement on $C(K)$.

For each $t \in K$ and $n \geq 1$, consider the tent function $h_{t,n}(s) = \max(1 - n\abs{s - t}, 0) \in C(K)$. Because $(h_{t,n})_{n\geq 1}$ is pointwise nonincreasing, both $(\varphi^+(h_{t,n}))_n$ and $(\varphi^-(h_{t,n}))_n$ are bounded monotone sequences, so
\[
  a_t(\varphi) = \lim_{n\to\infty} \varphi(h_{t,n})
\]
exists for every $t \in K$, and Replacement over $K$ forms $P\varphi = (a_t(\varphi))_{t\in K}$. Given any finite subset $F \subseteq K$, the supports of $\{h_{t,n} : t \in F\}$ are pairwise disjoint for all sufficiently large $n$, whence $\norm{\sum_{t\in F} \sgn(a_t(\varphi)) h_{t,n}}_\infty \leq 1$; applying $\varphi$ and letting $n \to \infty$ yields $\sum_{t\in F} \abs{a_t(\varphi)} \leq \norm{\varphi}$, so $P\varphi \in \ell^1(K)$ and $\norm{P\varphi}_1 \leq \norm{\varphi}$.

Conversely, $\ell^1(K)$ exists in $\B$ by Proposition~\ref{fnd:real-spaces}, and $A(a)(f) = \sum_{t\in K} a_t f(t)$ defines a contractive linear map $A : \ell^1(K) \to D$. Since $h_{t,n}(s) \to \ind_{\{t\}}(s)$ pointwise as $n \to \infty$, finite-support approximation in $\ell^1(K)$ shows $(P(Aa))_t = a_t$ for every $t \in K$, proving $P \circ A = \id_{\ell^1(K)}$.
\end{proof}

\begin{theorem}[{Bidual and dual hierarchy of $C([0,1])$}]\label{cont:bidual}
Over $\B$, without any Hahn--Banach hypothesis,
\[
  \Iter_2\bigl(C([0,1])\bigr) \longleftrightarrow \Pow(\R).
\]
Moreover, for every fixed $n \geq 1$, $\B + \HB \vdash \Iter_n\bigl(C([0,1])\bigr) \leftrightarrow \Pow^{n-1}(\R)$.
\end{theorem}
\begin{proof}
Suppose $D^* = C(K)^{**}$ exists as a set. Using the contraction $P : D \to \ell^1(K)$ of Lemma~\ref{cont:atomic-retraction}, each individual subset $B \subseteq K$ defines $F_B(\varphi) = \sum_{t\in B} (P\varphi)_t \in B_{D^*}$, which satisfies $F_B(\delta_t) = \ind_B(t)$ on the point evaluations $\delta_t = A(e_t) \in D$. Separating $\{F \in B_{D^*} : \forall t \in K\ (F(\delta_t) \in \{0,1\})\}$ and taking the Replacement image under $F \mapsto \{t \in K : F(\delta_t) = 1\}$ constructs $\mathcal P(K)$, hence $\mathcal P(\R)$ via $K \cong \R$. Conversely, since $D$ injects into $\R$ (Lemma~\ref{fnd:separable-dual}), $\Pow(\R)$ supplies all functional graphs $D \to \R$ and hence $D^*$. Under $\HB$, applying Theorem~\ref{fnd:dual-step} inductively to $D \hookrightarrow \R$ and the isometric $\ell^1(K)$-family $(\delta_t)_{t\in K}$ gives $\Iter_n(C(K)) \leftrightarrow \Pow^{n-1}(\R)$.
\end{proof}

\part{Sequence spaces and Banach limits}
\label{part:sequence}

\section{Singular functionals, reflexivity, and the fourth dual of \texorpdfstring{$c_0(\N)$}{c0(N)}}
\label{an:singular-section}

Throughout Part~\ref{part:sequence}, we write
\[
  X = \ell^\infty(\N), \qquad X_0 = c_0(\N), \qquad Q = X / X_0,
\]
all of which exist as sets in $\B$. Unless additional hypotheses are explicitly stated, all results are proved in $\B$. Prior to establishing $\Dual(X)$, notations such as $X^*$ denote definable classes whose individual members are set functions $X \to \R$; any uniquely defined operation on such a class restricts by Replacement to a genuine set function on any set-sized subcollection.

Let $S : X \to X$, $(Sx)_n = x_{n+1}$, denote the left shift, and let $\ind = (1,1,\dots) \in X$. Recall that a \emph{free state} (or \emph{free finitely additive probability}) on $X$ is a positive linear functional $\mu : X \to \R$ satisfying $\mu(\ind) = 1$ and $\mu|_{X_0} = 0$. Free states correspond bijectively to finitely additive probability measures on $\mathcal P(\N)$ vanishing on finite sets: $A \mapsto \mu(\ind_A)$ restricts a free state to $\mathcal P(\N)$, while integrating rational step sequences and passing to uniform limits reconstructs $\mu$ on $X$. A \emph{Banach limit} is a positive linear functional $L:X\to\R$ with $L(\ind)=1$ and $L\circ S=L$. Shift invariance forces $L(e_n) = 0$ for all $n \in \N$, hence $L|_{X_0} = 0$ by continuity, so every Banach limit is a free state of norm $1$ extending the ordinary limit on convergent sequences. We write $\BL$ for the assertion that at least one Banach limit exists, and introduce the definable classes
\[
  \mathcal S = \{\psi \in X^* : \psi|_{X_0} = 0\}, \qquad
  \mathcal F = \{\mu \in \mathcal S : \mu \geq 0,\ \mu(\ind) = 1\}, \qquad
  \mathcal L = \{L \in \mathcal F : L \circ S = L\}.
\]

\subsection{Vector-lattice calculus, quotients, and atomic--singular decomposition}

\begin{lemma}\label{an:lattice-calculus}
Every individual bounded linear functional $\varphi : X \to \R$ possesses uniquely determined positive Jordan parts $\varphi^+, \varphi^-$ and a modulus $\abs{\varphi} = \varphi^+ + \varphi^-$, all of which are set functions $X \to \R$ satisfying the standard Riesz--Kantorovich lattice identities and
\[
  \norm{\varphi} = \abs{\varphi}(\ind), \qquad \norm{\mu} = \mu(\ind) \quad (\mu \geq 0).
\]
If $I \subseteq X$ is an order ideal and $\varphi|_I = 0$, then $\varphi^+$, $\varphi^-$, and $\abs{\varphi}$ also vanish on $I$.
\end{lemma}
\begin{proof}
For $x \geq 0$ in $X$, the order interval $\{y \in X : 0 \leq y \leq x\}$ is a subset of $X$ on which $\varphi$ is bounded by $\norm{\varphi}\norm{x}_\infty$, so $p(x) = \sup\{\varphi(y) : 0 \leq y \leq x\} \in \R$ is well defined. For $x,z \geq 0$ and $0 \leq y \leq x + z$, the Riesz decomposition $y_1 = y \wedge x$, $y_2 = y - y_1$ satisfies $0 \leq y_1 \leq x$ and $0 \leq y_2 \leq z$, yielding $p(x+z) = p(x) + p(z)$. Extending via $\varphi^+(x) = p(x^+) - p(x^-)$, $\varphi^- = \varphi^+ - \varphi$, and $\abs{\varphi} = \varphi^+ + \varphi^-$ forms bounded linear functionals by Replacement on $X$ satisfying the standard vector-lattice operations.

Equivalently, setting $\nu(A) = \varphi(\ind_A)$ on $\mathcal P(\N)$, all finite partitions of $A \subseteq \N$ form a set in $\B$, and total variation $\abs{\nu}(A) = \sup\bigl\{\sum_{j=1}^m \abs{\nu(A_j)} : A = \bigsqcup_{j=1}^m A_j\bigr\}$ is finitely additive and integrates via uniform rational step approximation to $\abs{\varphi}$. Choosing the signs of the finitely many values $\nu(A_j)$ gives $\abs{\nu}(\N) \leq \norm{\varphi}$, while uniform approximation gives $\norm{\varphi} \leq \abs{\varphi}(\ind) = \abs{\nu}(\N)$; for $\mu \geq 0$, $-\norm{x}_\infty \ind \leq x \leq \norm{x}_\infty \ind$ gives $\norm{\mu} = \mu(\ind)$. Finally, if $0 \leq x \in I$ for an order ideal $I$, every $0 \leq y \leq x$ lies in $I$, forcing $p(x) = 0$ and hence $\varphi^\pm|_I = \abs{\varphi}|_I = 0$.
\end{proof}

\begin{lemma}\label{an:quotients}
If $Y$ is a closed linear subspace of a Banach space $E$, the quotient $E/Y$ with its quotient norm is a Banach space in $\B$. In particular, $Q = X / X_0$ is a Banach space with $\norm{[x]}_Q = \limsup_{n\to\infty} \abs{x_n}$, and pullback along $X \twoheadrightarrow Q$ identifies individual members of $Q^*$ isometrically with individual members of $\mathcal S$.
\end{lemma}
\begin{proof}
Separation forms each coset $x + Y \subseteq E$ and Replacement collects $E/Y$; $\norm{[x]}_{E/Y} = \inf_{y\in Y} \norm{x - y}$ is the infimum of a real set. Given a Cauchy sequence in $E/Y$, take a subsequence $(z_n)$ with $\norm{z_{n+1}-z_n}<2^{-n-2}$. Choose $x_0\in z_0$ and, by countable choice on subsets of $E$, representatives $d_n\in z_{n+1}-z_n$ of norm less than $2^{-n-1}$. The coset of $x_0+\sum_n d_n$ is the limit of $(z_n)$ and hence of the original sequence. Truncating finitely many coordinates of $x \in X$ establishes $\norm{[x]}_Q = \limsup_{n\to\infty} \abs{x_n}$, and $\widetilde\psi([x]) = \psi(x)$ descends any $\psi \in \mathcal S$ without choosing coset representatives, preserving norms via $\abs{\psi(x - z)} \leq \norm{\psi}\norm{x - z}$ ($z \in X_0$).
\end{proof}

\begin{proposition}[Atomic--singular decomposition]\label{an:atomic}
Every individual bounded linear functional $\varphi : X \to \R$ decomposes uniquely as
\[
  \varphi = \varphi_a + \psi, \qquad
  a = (\varphi(e_n))_{n\in\N} \in \ell^1(\N),\quad \psi \in \mathcal S,\quad \varphi_a(x) = \sum_{n=0}^\infty a_n x_n,
\]
with $\norm{\varphi} = \norm{a}_1 + \norm{\psi}$. Consequently, whenever $\Dual(X)$ holds, $X^* \cong \ell^1(\N) \oplus_1 Q^*$.
\end{proposition}
\begin{proof}
Testing $\varphi$ on $\sum_{n\in F} \sgn(\varphi(e_n))e_n$ for finite $F \subseteq \N$ yields $\norm{a}_1 \leq \norm{\varphi}$, so $a \in \ell^1(\N)$ and $\psi = \varphi - \varphi_a$ vanishes on $c_{00}(\N)$, hence on $X_0$. Evaluation on $(e_n)$ ensures uniqueness. Given $\varepsilon > 0$, pick $x \in B_X$ with $\psi(x) > \norm{\psi} - \varepsilon$ and overwrite its first $N$ entries by $\sgn(a_n)$ to form $y^{(N)} \in B_X$; since $y^{(N)} - x \in c_{00}(\N)$, $\psi(y^{(N)}) = \psi(x)$ and
\[
  \norm{\varphi} \geq \varphi(y^{(N)}) \geq \sum_{n<N} \abs{a_n} - \sum_{n\geq N} \abs{a_n} + \norm{\psi} - \varepsilon.
\]
Let $N\to\infty$ and then $\varepsilon\downarrow0$. The reverse inequality follows from the triangle inequality.
\end{proof}

\begin{proposition}\label{an:charge}
In $\B$, the assertions $\BL$, $\mathcal F \neq \varnothing$, and $\mathcal S \neq \{0\}$ are mutually equivalent. Consequently,
\[
  \neg\BL \quad\Longleftrightarrow\quad
  \text{every bounded linear functional on } X \text{ is represented by an } \ell^1(\N) \text{ sequence}.
\]
Under $\neg\BL$, $\Dual(X)$ holds with $X^* \cong \ell^1(\N)$, and $\Iter_n(c_0(\N))$ holds for every $n \in \N$, alternating between $\ell^1(\N)$ and $\ell^\infty(\N)$ from $n = 1$ onward.
\end{proposition}
\begin{proof}
Clearly $\mathcal L \subseteq \mathcal F \subseteq \mathcal S \setminus \{0\}$. Conversely, if $0 \neq \psi \in \mathcal S$, Lemma~\ref{an:lattice-calculus} places $\mu = \abs{\psi}/\abs{\psi}(\ind) \in \mathcal F$, and composing any $\mu \in \mathcal F$ with the Ces\`aro operator $(Cx)_n = (n+1)^{-1}\sum_{k=0}^n x_k$ produces $L = \mu \circ C \in \mathcal L$, since $\abs{(CSx - Cx)_n} = \abs{x_{n+1} - x_0}/(n+1) \leq 2\norm{x}_\infty/(n+1) \to 0$.

Under $\neg\BL$, Proposition~\ref{an:atomic} reduces every functional on $X$ to $\varphi_a$ ($a \in \ell^1(\N)$), so Replacement over the existing set $\ell^1(\N)$ forms the full dual $X^* \cong \ell^1(\N)$; conversely, no $L \in \mathcal L$ can equal $\varphi_a$ since $L(e_n) = 0$ for all $n$ while $L(\ind) = 1$; cf.\ V\"ath~\cite{Vaeth} and Luxemburg--V\"ath~\cite{LV}. Iterating $c_0(\N)^* = \ell^1(\N)$, $\ell^1(\N)^* = X$, and $X^* = \ell^1(\N)$ yields $\Iter_n(c_0(\N))$ for all $n$.
\end{proof}

To recover each free state from a Banach limit, fix $m_{-1} = 0$ and $m_n = 2^{2^n}$ ($n \geq 0$), and define positive unital operators $T, J : X \to X$ by
\begin{equation}\label{an:TJ-def}
  (Ty)_n = \frac{1}{m_n} \sum_{k < m_n} y_k, \qquad
  (Jx)_k = x_n \quad (m_{n-1} \leq k < m_n).
\end{equation}
Both $T$ and $J$ map $X_0$ into $X_0$; $T$ is contractive and $J$ is isometric.

\begin{lemma}\label{an:TJ}
For all $x,y \in X$, $TJx - x \in X_0$ and $TSy - Ty \in X_0$. Consequently, $\psi \mapsto \psi \circ T$ embeds $\mathcal S$ isometrically into the shift-invariant subspace of $\mathcal S$ with contractive left inverse $L \mapsto L \circ J$, restricting to maps
\[
  \mathcal F \longrightarrow \mathcal L, \quad \mu \longmapsto \mu \circ T,
  \qquad
  \mathcal L \longrightarrow \mathcal F, \quad L \longmapsto L \circ J,
\]
satisfying $(\mu \circ T) \circ J = \mu$ for every $\mu \in \mathcal F$.
\end{lemma}
\begin{proof}
Because the final block $[m_{n-1}, m_n)$ occupies proportion $1 - m_{n-1}/m_n$ of $[0,m_n)$, $\abs{(TJx)_n - x_n} \leq 2\norm{x}_\infty (m_{n-1}/m_n) \to 0$; likewise $\abs{(TSy - Ty)_n} = \abs{y_{m_n} - y_0}/m_n \to 0$. Hence $(\psi \circ T) \circ J = \psi$ and $(\psi \circ T) \circ S = \psi \circ T$ for every $\psi \in \mathcal S$, while contractivity yields $\norm{\psi \circ T} \leq \norm{\psi} = \norm{\psi \circ T \circ J} \leq \norm{\psi \circ T}$. Both compositions preserve positivity and normalization. If $\mu,\nu\in\mathcal F$ are disjoint and $0\leq\rho\leq\mu\circ T,\nu\circ T$, then $0\leq\rho\circ J\leq\mu,\nu$. Hence $\rho\circ J=0$ and $\rho(\ind)=\rho(J\ind)=0$. Thus $\mu\circ T$ and $\nu\circ T$ are disjoint as well.
\end{proof}

\begin{theorem}[Complete collection criteria for $\ell^\infty(\N)^*$]\label{an:collection}
Over $\B$, the following assertions are equivalent:
\begin{enumerate}
\item $\Dual(X)$;
\item $\Dual(Q)$;
\item all free states form a set $\mathcal F$;
\item all Banach limits form a set $\mathcal L$.
\end{enumerate}
Here the sets in (iii) and (iv) may be empty.
\end{theorem}
\begin{proof}
Lemma~\ref{an:quotients} identifies $\Dual(Q)$ with sethood of $\mathcal S$. Separation extracts $\mathcal S$ from $X^*$, while Replacement on $\ell^1(\N) \times \mathcal S$ via Proposition~\ref{an:atomic} reconstructs $X^*$, proving (i)$\Leftrightarrow$(ii). Separation extracts $\mathcal F$ from $\mathcal S$; conversely, if $\mathcal F$ is a set, Jordan decomposition (Lemma~\ref{an:lattice-calculus}) exhibits $\mathcal S$ as the difference image of $\mathcal C \times \mathcal C$ where $\mathcal C = \{t\mu : t \in \R_{\geq 0},\ \mu \in \mathcal F\} \cup \{0\}$. Finally, Separation extracts $\mathcal L$ from $\mathcal F$, while Lemma~\ref{an:TJ} reconstructs $\mathcal F = \{L \circ J : L \in \mathcal L\}$ by Replacement on $\mathcal L$.
\end{proof}

\subsection{Reflexivity and weak compactness of classical sequence spaces}
\label{refl:section}

Call a Banach space $E$ \emph{reflexive} if $\Iter_2(E)$ holds and the canonical evaluation map $E\to E^{**}$ is a surjective isometry. Weak compactness of $B_E$ requires $\Dual(E)$ and refers to basic compactness for the weak rational-evaluation base~\eqref{fnd:evaluation-base}; weak countable compactness means that every given sequence of weakly closed subsets of $B_E$ with the finite intersection property has nonempty intersection. The ball is weakly sequentially compact if for each sequence $(x_n)$ in $B_E$ there are a subsequence $(x_{n_k})$ and a point $x\in B_E$ such that $f(x_{n_k})\to f(x)$ for every individual $f\in E^*$. For an individual weakly closed set, its complement can be tested pointwise by finite evaluation neighborhoods even when $E^*$ is a class. Compare Delhomm\'e--Morillon~\cite[Remark~4]{DM1999} for choiceless reflexivity of $\ell^1(\N)$.

\begin{theorem}[Sequence-space reflexivity and weak compactness]\label{refl:sequence-spaces}
Over $\B$, the following assertions are equivalent:
\begin{enumerate}
\item $\neg\BL$;
\item $\ell^1(\N)$ is reflexive;
\item $\ell^\infty(\N)$ is reflexive;
\item $B_{\ell^\infty(\N)}$ is weakly compact;
\item $B_{\ell^\infty(\N)}$ is weakly countably compact;
\item $B_{\ell^\infty(\N)}$ is weakly sequentially compact.
\end{enumerate}
The ball $B_{\ell^1(\N)}$ is never weakly countably compact in $\B$, and $c_0(\N)$ is never reflexive.
\end{theorem}
\begin{proof}
Under $\neg\BL$, Proposition~\ref{an:charge} yields $\ell^1(\N)^* = X$ and $X^* = \ell^1(\N)$ with canonical bidual maps equal to the identity, proving (i)$\Rightarrow$(ii),(iii). Moreover, every functional $x\mapsto\sum_n a_nx_n$ with $a\in\ell^1(\N)$ is uniformly approximated on $B_X = [-1,1]^\N$ by finite coordinate combinations, so the weak topology on $B_X$ coincides with the product topology on $[-1,1]^\N$, which has a countable base and is sequentially compact by the diagonal subsequence argument. Given a weak basic cover, take all rational coordinate cylinders contained in some member. These cylinders form a countable cover by Separation on the countable product base. If it had no finite subcover, enumerate it and use countable choice to take $x_n$ outside its first $n$ members. A convergent subsequence would eventually lie in a cylinder containing its limit, a contradiction. A finite cylinder subcover yields a finite subcover by the original members. Basic compactness gives (v) by the closed-set criterion, and the diagonal argument gives (vi).

Conversely, assume $\BL$ and fix $L \in \mathcal L$. If $\ell^1(\N)^{**} = X^*$ exists, $L$ vanishes on all coordinate vectors $e_n$ while $L(\ind) = 1$, so $L$ is not evaluation at any $a \in \ell^1(\N)$, refuting (ii). If $X$ were reflexive, $D = X^*$ would exist and Replacement on $D$ via Proposition~\ref{an:atomic} would form $g \in D^*$ defined by $g(\varphi) = \sum_{n=0}^\infty \varphi(e_n)$ ($\norm{g} \leq 1$); evaluating $g(\delta_n) = 1$ would force any representing vector $x \in X$ to equal $\ind$, contradicting $g(L) = 0 \neq 1 = L(\ind)$, so (iii) fails. Likewise, the decreasing sequence of nonempty weakly closed sets
\[
  C_m = \{x \in B_X : x_k = 1 \text{ for all } k < m,\ L(x) = 0\}
\]
(witnessed by $x^{(m)} = \sum_{k<m} e_k$) has empty intersection, and $(x^{(m)})_{m\in\N}$ has no weakly convergent subsequence (coordinate evaluations force any limit to be $\ind$, whereas $L(x^{(m)}) = 0$), refuting (iv), (v), and (vi).

Finally, in $B_{\ell^1(\N)}$, the weakly closed decreasing sets $F_m = \bigl\{a \in B_{\ell^1(\N)} : a_k = 0\ (k < m),\ \sum_{n=0}^\infty a_n = 1\bigr\}$ (defined using functionals in $\ell^1(\N)^* = X$) are nonempty ($e_m \in F_m$) with empty intersection, and $c_0(\N)^{**} = X \supsetneq c_0(\N)$.
\end{proof}

\begin{corollary}\label{refl:classical-implications}
In $\B+\neg\BL$, the space $\ell^1(\N)$ is reflexive, its closed unit ball fails to be weakly countably compact, and the norm-one functional
\[
  a\longmapsto\sum_{n=0}^\infty \bigl(1-(n+2)^{-1}\bigr)a_n
\]
fails to attain its norm there. The reflexive space $\ell^\infty(\N)$ contains $c_0(\N)$ as a norm-closed, weakly dense, nonreflexive subspace.
\end{corollary}
\begin{proof}
The reflexivity and compactness assertions follow from Theorem~\ref{refl:sequence-spaces}. The displayed functional has norm one by evaluation on $e_n$ as $n\to\infty$. For every nonzero $a\in B_{\ell^1(\N)}$, its absolute value at $a$ is strictly less than $\sum_n\abs{a_n}\leq1$. Finally, the finite truncations of any $x\in\ell^\infty(\N)$ converge against every $a\in\ell^1(\N)$, which accounts for the entire dual by Proposition~\ref{an:charge}.
\end{proof}

\subsection{A complemented real-indexed subspace and the fourth dual}
\label{an:fourth-section}

A single Banach limit gives a family of mutually separated Banach limits indexed by $2^\N$. Their closed linear span is an isometric copy of $\ell^1(2^\N)$ with a contractive retraction defined on each singular functional. Proposition~\ref{fnd:real-spaces} supplies this coordinate space even if $\Pow(\R)$ fails.

\begin{lemma}\label{an:branch-means}
Given a Banach limit $L_0$, there exists in $\B$ a set-indexed family $(A_r, \mu_r)_{r\in 2^\N}$ of infinite subsets $A_r \subseteq \N$ and Banach limits $\mu_r \in \mathcal L$ such that $A_r \cap A_s$ is finite for $r \neq s$ and
\[
  \mu_r(\ind_{A_s}) = \delta_{rs}, \qquad \norm{\mu_r - \mu_s} = 2 \quad (r \neq s).
\]
\end{lemma}
\begin{proof}
Order $2^{<\N}$ by length and then lexicographically, partitioning $\N$ into consecutive pairwise disjoint integer blocks $B_t$ of length $\abs{B_t} = 2^{\abs{t}}$ ($t \in 2^{<\N}$). For each branch $r \in 2^\N$, set
\[
  A_r = \bigcup_{n\in\N} B_{r\upharpoonright n}, \qquad
  (T_r x)_n = 2^{-n} \sum_{k \in B_{r\upharpoonright n}} x_k, \qquad
  \mu_r = L_0 \circ T_r.
\]
Writing $b_n$ for the left endpoint of $B_{r\upharpoonright n}$, $\abs{(T_r Sx - T_r x)_n} = 2^{-n}\abs{x_{b_n + 2^n} - x_{b_n}} \leq 2^{1-n}\norm{x}_\infty \to 0$, so each $\mu_r$ is a Banach limit. Distinct branches share only finitely many prefixes, making $A_r \cap A_s$ finite and giving $\mu_r(\ind_{A_s}) = \delta_{rs}$; evaluating $\mu_r - \mu_s$ on $2\ind_{A_r} - \ind \in B_X$ yields $\norm{\mu_r - \mu_s} = 2$. Replacement over $2^\N$ collects $(A_r,\mu_r)_{r\in 2^\N}$.
\end{proof}

\begin{theorem}\label{an:complemented}
Assume $\BL$, and let $I = 2^\N$. In $\B$, the map
\[
  E : \ell^1(I) \longrightarrow \mathcal S, \qquad E(a)(x) = \sum_{r\in I} a_r \mu_r(x),
\]
is a linear isometry with set domain and set range, and for every individual $\psi \in \mathcal S$ the vector $P\psi = (\psi(\ind_{A_r}))_{r\in I}$ belongs to $\ell^1(I)$ with $\norm{P\psi}_1 \leq \norm{\psi}$ and $P(Ea) = a$. Whenever $\Dual(X)$ (equivalently $\Dual(Q)$) holds, $E[\ell^1(I)]$ is a $1$-complemented closed subspace of $\mathcal S \cong Q^*$ and of $X^*$.
\end{theorem}
\begin{proof}
For any finite $F \subseteq I$, removing all pairwise intersections among $\{A_r : r \in F\}$ yields pairwise disjoint sets $C_r \subseteq A_r$ with $A_r \setminus C_r$ finite. Because $\psi \in \mathcal S$ vanishes on finite sets,
\[
  \sum_{r\in F} \abs{\psi(\ind_{A_r})}
  = \psi\biggl(\sum_{r\in F} \sgn(\psi(\ind_{A_r})) \ind_{C_r}\biggr) \leq \norm{\psi},
\]
so Replacement over $I$ forms $P\psi \in \ell^1(I)$ with $\norm{P\psi}_1 \leq \norm{\psi}$. Conversely, $\sum_{r\in I} \abs{a_r \mu_r(x)} \leq \norm{a}_1 \norm{x}_\infty$ converges absolutely, so Replacement forms $E : \ell^1(I) \to \mathcal S$ and its range; Lemma~\ref{an:branch-means} gives $P(Ea) = a$, proving that $E$ is isometric with norm-closed range. When $X^*$ is a set, $E \circ P$ is a contractive projection on $\mathcal S$, and $E \circ P \circ \Pi_{\mathrm{s}}$ (where $\Pi_{\mathrm{s}}\varphi = \varphi - \varphi_a$ is contractive by Proposition~\ref{an:atomic}) projects $X^*$ contractively onto $E[\ell^1(I)]$.
\end{proof}

\begin{corollary}\label{an:dual-nonseparable}
Assume $\B+\BL$. If $X^*$ exists as a set, it is norm nonseparable. The same holds for the set of Banach limits whenever it exists.
\end{corollary}
\begin{proof}
A countable dense sequence $(d_n)$ would map each $r \in 2^\N$ to the least $n \in \N$ with $\norm{\mu_r - d_n} < 1/2$, contradicting $\norm{\mu_r - \mu_s} = 2$ for $r \neq s$ by injecting $2^\N$ into $\N$.
\end{proof}

\begin{theorem}[The fourth dual of $c_0(\N)$]\label{an:fourth}
Over $\B$, $\Iter_4(c_0(\N)) \leftrightarrow \Iter_2(Q)$, and
\[
  \B + \BL \vdash \Iter_4(c_0(\N)) \Longrightarrow \Pow(\R).
\]
Consequently, over $\B + \neg\Pow(\R)$,
\[
  \Iter_4(c_0(\N)) \longleftrightarrow \Iter_2(Q) \longleftrightarrow \neg\BL.
\]
\end{theorem}
\begin{proof}
Since $c_0(\N)^* = \ell^1(\N)$ and $\ell^1(\N)^* = X$, Theorem~\ref{an:collection} gives $\Iter_3(c_0(\N)) \leftrightarrow \Dual(X) \leftrightarrow \Dual(Q)$, and once $X^*$ exists, Proposition~\ref{an:atomic} identifies $X^* \cong \ell^1(\N) \oplus_1 \mathcal S$ with $\mathcal S \cong Q^*$. Restriction and the explicit projection $\Pi_{\mathrm{s}}$ construct $\mathcal S^*$ from $(X^*)^*$, while pairing $\ell^1(\N)^* = X$ with $\mathcal S^*$ via $H_{u,g}(\varphi) = \sum_{n=0}^\infty \varphi(e_n)u_n + g(\Pi_{\mathrm{s}}\varphi)$ reconstructs $(X^*)^*$ from $\mathcal S^*$, proving $\Iter_4(c_0(\N)) \leftrightarrow \Iter_2(Q)$.

Now assume $\BL$ and $\Iter_4(c_0(\N))$, so $D = X^*$ and $D^*$ are sets. Using $P \circ \Pi_{\mathrm{s}} : D \to \ell^1(I)$ ($I = 2^\N$) from Theorem~\ref{an:complemented}, which satisfies $(P\Pi_{\mathrm{s}})(\mu_r) = e_r$, each individual subset $A \subseteq I$ induces $F_A(\varphi) = \sum_{r\in A} (P\Pi_{\mathrm{s}}\varphi)_r \in B_{D^*}$ with $F_A(\mu_r) = \ind_A(r)$. Separating $\{F \in B_{D^*} : \forall r \in I\ (F(\mu_r) \in \{0,1\})\}$ and decoding $\{r \in I : F(\mu_r) = 1\}$ by Replacement produces $\mathcal P(I)$, hence $\Pow(\R)$. Under $\neg\Pow(\R)$, this excludes $\BL$ whenever $\Iter_4(c_0(\N))$ holds, while $\neg\BL$ supplies $\Iter_4(c_0(\N))$ by Proposition~\ref{an:charge}.
\end{proof}

\section{Local Hahn--Banach extensions, filter quotients, and weak\texorpdfstring{$^*$}{*} compactness}
\label{an:extension-section}

For $X=\ell^\infty(\N)$, extension from separable subspaces is equivalent to the existence of a Banach limit. Extension from arbitrary subspaces leads to a different question: which filters on $\N$ are supported by a finitely additive probability? The same extension problem also detects failure of weak$^*$ compactness in $B_{X^*}$.

\subsection{Separable-domain extension and probability support of filters}

Enumerate the functionals $a_q(x)=\sum_n q_nx_n$, where $q\in c_{00}(\N,\Q)$ and $\norm{q}_1\leq 1$, in a sequence $(a_k)_{k\in\N}$ in which each occurs infinitely often.

\begin{lemma}\label{an:finite-approximation}
Let $Y \subseteq X$ be a linear subspace and $f : Y \to \R$ a linear functional with $\norm{f} \leq 1$. For any $y_1,\dots,y_m \in Y$ and $\varepsilon > 0$, there exists $k \in \N$ such that $\max_{1\leq j\leq m} \abs{a_k(y_j) - f(y_j)} < \varepsilon$.
\end{lemma}
\begin{proof}
The closure $K \subseteq \R^m$ of $\{(a_k(y_1),\dots,a_k(y_m)) : k \in \N\}$ is compact and convex (convexity holds for rational convex combinations and passes to the closure). If $v = (f(y_1),\dots,f(y_m)) \notin K$, Euclidean nearest-point projection onto $K$ yields $c_1,\dots,c_m \in \R$ such that
\[
  f\biggl(\sum_{j=1}^m c_j y_j\biggr) > \sup_{k\in\N} a_k\biggl(\sum_{j=1}^m c_j y_j\biggr) = \norm[\bigg]{\sum_{j=1}^m c_j y_j}_\infty
\]
(evaluating at $q = \pm e_n$ for the last equality), contradicting $\norm{f} \leq 1$.
\end{proof}

\begin{theorem}[Separable-subspace Hahn--Banach on $\ell^\infty(\N)$]\label{an:local-HB}
Over $\B$, the following are equivalent:
\begin{enumerate}
\item $\BL$;
\item every bounded linear functional on every separable linear subspace of $X$ admits a norm-preserving linear extension to $X$;
\item the ordinary limit functional on the space $c$ of convergent sequences admits a norm-$1$ linear extension to $X$.
\end{enumerate}
\end{theorem}
\begin{proof}
Assume $\BL$ and fix $L_0 \in \mathcal L$. Given $0 \neq f : Y \to \R$ on a subspace $Y \subseteq X$ with dense sequence $(y_j)_{j\in\N}$, normalize to $\norm{f} = 1$, let $k_m \in \N$ be the least index supplied by Lemma~\ref{an:finite-approximation} satisfying $\abs{a_{k_m}(y_j) - f(y_j)} < 2^{-m}$ for all $j \leq m$, and set $\Phi(x) = L_0((a_{k_m}(x))_{m\in\N})$. Then $\Phi \in B_{X^*}$ agrees with $f$ on $(y_j)$ and hence on $Y$, proving (i)$\Rightarrow$(ii). Since $c$ is separable (rational constants plus $c_{00}(\N,\Q)$ are dense), (ii)$\Rightarrow$(iii) is immediate. Finally, any norm-$1$ extension $\Phi$ of $\lim$ on $c$ satisfies $\Phi(\ind) = 1$, vanishes on $X_0$, and is positive (for $0 \leq x \leq \ind$, $\Phi(x) = 1 - \Phi(\ind - x) \geq 1 - \norm{\ind - x}_\infty \geq 0$), so $\Phi \in \mathcal F$ and Proposition~\ref{an:charge} gives $\BL$.
\end{proof}

\begin{corollary}\label{an:countable-norming}
Under $\B + \BL$, if a normed space $E$ carries a given sequence $(g_n)_{n\in\N}$ of linear functionals satisfying $\norm{x}_E = \sup_{n\in\N} \abs{g_n(x)}$ for all $x \in E$, then every bounded linear functional on a separable subspace of $E$ admits a norm-preserving extension to $E$.
\end{corollary}
\begin{proof}
Embed $E$ isometrically into $X$ via $x \mapsto (g_n(x))_{n\in\N}$ and apply Theorem~\ref{an:local-HB}.
\end{proof}

Let $\HB_X$ mean that each bounded linear functional on a linear subspace of $X$ has a norm-preserving extension to $X$. A finitely additive probability $\mu$ on $\mathcal P(\N)$ \emph{supports} a proper filter $\mathcal G$ on $\N$ if $\mu(A)=1$ for every $A\in\mathcal G$. A \emph{free filter} is a proper filter containing all cofinite sets.

\begin{theorem}\label{an:filter-support}
Over $\B$, the following are equivalent:
\begin{enumerate}
\item $\HB_X$;
\item every proper filter on $\N$ admits a supporting finitely additive probability;
\item every free filter on $\N$ admits a supporting finitely additive probability.
\end{enumerate}
\end{theorem}
\begin{proof}
Under $\HB_X$, given a proper filter $\mathcal G$, prescribe $f_0\bigl(\sum_{j=1}^m c_j \ind_{A_j}\bigr) = \sum_{j=1}^m c_j$ on $\spanr\{\ind_A : A \in \mathcal G\}$; evaluating at any point of $\bigcap_{j=1}^m A_j \neq \varnothing$ shows well-definedness and $\norm{f_0} = f_0(\ind) = 1$, so a norm-preserving extension to $X$ is positive and restricts to a supporting probability, proving (i)$\Rightarrow$(ii)$\Rightarrow$(iii).

Conversely, assume (iii) and let $f : Y \to \R$ have $\norm{f} \leq 1$. By Lemma~\ref{an:finite-approximation} and infinitely repeated enumeration of $(a_k)$, the sets $A_{y,\varepsilon} = \{k \in \N : \abs{a_k(y) - f(y)} < \varepsilon\}$ ($y \in Y$, $\varepsilon \in \Q_{>0}$) together with all cofinite subsets of $\N$ generate a free filter $\mathcal G \subseteq \mathcal P(\N)$ (formed by Separation on $\mathcal P(\N)$). If $\mu$ supports $\mathcal G$ with integration functional $I_\mu$ on $X$, then $\Phi(x) = I_\mu((a_k(x))_{k\in\N})$ has $\norm{\Phi} \leq 1$ and satisfies $\abs{\Phi(y) - f(y)} \leq \varepsilon$ for all $\varepsilon \in \Q_{>0}$ because $\mu(A_{y,\varepsilon}) = 1$, giving $\Phi|_Y=f$. Apply the construction to $f/\norm{f}$ when $f\ne0$ and rescale to obtain an extension of norm $\norm{f}$. The zero functional extends by zero.
\end{proof}

\begin{proposition}\label{an:countable-filter-support}
Over $\B$, $\BL$ is equivalent to the assertion that every countably based free filter on $\N$ admits a supporting finitely additive probability.
\end{proposition}
\begin{proof}
Given $L_0\in\mathcal L$ and a countable filter base $(A_j)$, choose $k_n$ successively as the least point of $\bigcap_{j\leq n}A_j$ exceeding all earlier $k_i$. Each intersection is infinite since the filter is free. Then $B \mapsto L_0((\ind_B(k_n))_{n\in\N})$ supports the filter. Conversely, supporting the Fr\'echet cofinite filter yields a free state and hence $\BL$ (Proposition~\ref{an:charge}).
\end{proof}

\subsection{Nonzero filter quotients with trivial dual}

For any free filter $\mathcal G$ on $\N$, define
\[
  I_{\mathcal G} = \bigl\{x \in X : \{n \in \N : \abs{x_n} < \varepsilon\} \in \mathcal G \text{ for every } \varepsilon > 0\bigr\},
  \qquad E_{\mathcal G} = X / I_{\mathcal G}.
\]

\begin{lemma}\label{an:filter-quotient}
For every free filter $\mathcal G$, $I_{\mathcal G}$ is a proper norm-closed order ideal of $X$ containing $X_0$, and $E_{\mathcal G}$ is a Banach space with quotient norm
\[
  \norm{[x]}_{E_{\mathcal G}} = \inf_{A \in \mathcal G} \sup_{n \in A} \abs{x_n};
  \qquad \text{in particular, } \norm{[\ind]}_{E_{\mathcal G}} = 1.
\]
\end{lemma}
\begin{proof}
The filter axioms make $I_{\mathcal G}$ a linear order ideal containing $X_0$ and excluding $\ind$. If $x\in\overline{I_{\mathcal G}}$, choose $z\in I_{\mathcal G}$ with $\norm{x-z}_\infty<\varepsilon/2$. The set $\{n:\abs{x_n}<\varepsilon\}$ contains $\{n:\abs{z_n}<\varepsilon/2\}\in\mathcal G$, so it too belongs to $\mathcal G$. Thus $I_{\mathcal G}$ is closed, and Lemma~\ref{an:quotients} gives completeness of $E_{\mathcal G}$. For $A \in \mathcal G$, $x\ind_{\N\setminus A} \in I_{\mathcal G}$ yields $\norm{[x]} \leq \sup_{n\in A} \abs{x_n}$; conversely, for $z \in I_{\mathcal G}$ and $\varepsilon > 0$, $B = \{n : \abs{z_n} < \varepsilon\} \in \mathcal G$ satisfies $\sup_{n\in B} \abs{x_n} \leq \norm{x - z}_\infty + \varepsilon$, giving the reverse inequality.
\end{proof}

\begin{lemma}\label{an:filter-state}
In $\B$, $E_{\mathcal G}$ admits a nonzero bounded linear functional if and only if $\mathcal G$ admits a supporting finitely additive probability. Moreover, $\Dual(X)$ implies $\Dual(E_{\mathcal G})$ for every free filter $\mathcal G$.
\end{lemma}
\begin{proof}
If $\mu$ supports $\mathcal G$ and $x\in I_{\mathcal G}$, then $\{n:\abs{x_n}<\varepsilon\}$ has full $\mu$-measure for every $\varepsilon>0$. Hence $\abs{I_\mu(x)}\leq\varepsilon$ for every $\varepsilon>0$. Integration descends to the quotient and takes the value $1$ at $[\ind]$. Conversely, pulling back $0 \neq \widetilde h \in E_{\mathcal G}^*$ gives $0 \neq h \in X^*$ vanishing on the order ideal $I_{\mathcal G}$; by Lemma~\ref{an:lattice-calculus}, $\abs{h}$ also vanishes on $I_{\mathcal G}$, and since $\ind_{\N\setminus A} \in I_{\mathcal G}$ for all $A \in \mathcal G$, $\abs{h}/\abs{h}(\ind)$ supports $\mathcal G$; compare Luxemburg--V\"ath~\cite{LV}. When $X^*$ is a set, separating the annihilator of $I_{\mathcal G}$ and descending via Replacement constructs $E_{\mathcal G}^*$.
\end{proof}

\begin{theorem}[Nonextendible functionals and dual-less quotients]\label{an:missing-pattern}
Assume $\Dual(X)$ and $\neg\Pow(\R)$. Then the following hold.
\begin{enumerate}
\item on the fixed closed subspace $Y = \overline{\spanr}\{u_r : r \in \R\} \subseteq X$ isometric to $\ell^1(\R)$ (Corollary~\ref{fnd:real-independent-family}), there exists a norm-$1$ linear functional with no bounded linear extension to $X$;
\item there exists a free filter $\mathcal G$ on $\N$ such that $E_{\mathcal G}$ is a nonzero continuous quotient of $Q = X/X_0$ satisfying $E_{\mathcal G}^* = \{0\}$; if $\BL$ also holds, every countably based free subfilter of $\mathcal G$ admits a supporting probability while $\mathcal G$ itself does not.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $\iota : \ell^1(\R) \to Y \subseteq X$ be the isometry $\iota(a) = \sum_{r\in\R} a_r u_r$. Writing $D = X^*$, separate $D_{\pm} = \{g \in D : \forall r \in \R\ (g(u_r) \in \{-1,1\})\}$ and form $\{A_g : g \in D_{\pm}\}$ by Replacement, where $A_g = \{r \in \R : g(u_r) = 1\}$. Because $\Pow(\R)$ fails, some individual subset $A \subseteq \R$ is omitted from $\{A_g : g \in D_{\pm}\}$. Then $f_A(\iota(a)) = \sum_{r\in\R} (2\ind_A(r) - 1)a_r$ has norm $1$ on $Y$, yet any bounded linear extension $g \in D$ (of arbitrary norm) would belong to $D_{\pm}$ and satisfy $A_g = A$, a contradiction.

Next, put $B_r = \{n \in \N : u_r(n) = 1\}$ ($r \in \R$), and let $\mathcal G \subseteq \mathcal P(\N)$ be the free filter generated by all cofinite sets together with $\{B_r : r \in A\} \cup \{\N \setminus B_r : r \in \R \setminus A\}$ (every finite sign pattern occurs infinitely often). Any probability supporting $\mathcal G$ would integrate to $g \in B_D$ with $g(u_r) = 2\ind_A(r) - 1$, extending $f_A$. Hence $\mathcal G$ has no supporting probability, so Lemmas~\ref{an:filter-quotient} and~\ref{an:filter-state} yield $E_{\mathcal G} \neq \{0\}$ and $E_{\mathcal G}^* = \{0\}$, factoring through $Q$ since $X_0 \subseteq I_{\mathcal G}$; Proposition~\ref{an:countable-filter-support} gives the final claim under $\BL$.
\end{proof}

\begin{corollary}\label{an:uncountable-closed-gap}
Under $\B + \BL + \Dual(X) + \neg\Pow(\R)$, $B_{X^*}$ admits a real-indexed family $(K_r)_{r\in\R}$ of weak$^*$ closed convex slices whose every countable subfamily has nonempty intersection, whereas $\bigcap_{r\in\R} K_r = \varnothing$.
\end{corollary}
\begin{proof}
With $A \subseteq \R$ as in Theorem~\ref{an:missing-pattern} and $L_0 \in \mathcal L$, take $K_r = \{g \in B_{X^*} : g(u_r) = 2\ind_A(r) - 1\}$. For any sequence $(r_j)_{j\in\N}$, choosing at each step the least $n_m\in\N$ exceeding all earlier choices and realizing the signs $2\ind_A(r_j) - 1$ for all $j \leq m$ makes $x \mapsto L_0((x_{n_m})_{m\in\N})$ belong to $\bigcap_{j\in\N} K_{r_j}$, while any $g \in \bigcap_{r\in\R} K_r$ would extend $f_A$.
\end{proof}

\begin{proposition}\label{an:wellordered-reals}
If $\R$ admits a well-ordering ($\WO(\R)$), then $\HB_X$ holds in $\B$. Consequently,
\[
  \B + \WO(\R) \vdash \Dual(X) \longleftrightarrow \Pow(\R).
\]
\end{proposition}
\begin{proof}
Transferring a well-ordering of $\R$ along $X \hookrightarrow \R$ well-orders $X$, allowing deterministic transfinite recursion in $\B$ to extend any norm-at-most-one functional one vector at a time by taking the midpoint of $\bigl[\sup_{y\in H}(g(y) - \norm{y - x}), \inf_{y\in H}(g(y) + \norm{y - x})\bigr]$ at successor steps and unions at limit stages. Theorem~\ref{an:missing-pattern}(i) then yields $\Dual(X) \Rightarrow \Pow(\R)$, while $\Pow(\R) \Rightarrow \Dual(X)$ holds via functional-graph coding in $X \times \R \cong \R$.
\end{proof}

\subsection{Weak\texorpdfstring{$^*$}{*} compactness of \texorpdfstring{$B_{X^*}$}{B\_\{X*\}} and countable compactness principles}
\label{an:compactness-section}

Let $\BAX$ assert $\Dual(X)$ together with basic weak$^*$ compactness of $B_{X^*}$ with respect to the rational-evaluation base~\eqref{fnd:evaluation-base}, and let $\BPI$ assert that every proper filter in a Boolean algebra whose carrier injects into $\R$ extends to an ultrafilter.

\begin{lemma}\label{an:cantor-compactness}
Over $\B + \Pow(\R)$, the following are equivalent:
\begin{enumerate}
\item $\BPI$;
\item for every set $J$ equipped with an injection $J \hookrightarrow \R$, the Cantor cube $2^J$ (with its finite-coordinate cylinder base) is basically compact;
\item $2^\R$ is basically compact.
\end{enumerate}
\end{lemma}
\begin{proof}
Identify $J$ with its image in $\R$. The assumption $\Pow(\R)$ gives $2^J$. The Boolean algebra $\mathfrak A_J$ of subsets of $2^J$ depending on finitely many coordinates is formed by finite lists and truth tables; ordering the finite set of essential coordinates of each $C \in \mathfrak A_J$ via $J \hookrightarrow \R$ injects $\mathfrak A_J$ into $\R$. If a cylinder cover of $2^J$ has no finite subcover, the complements of its members generate a proper filter in $\mathfrak A_J$, whose ultrafilter extension under $\BPI$ defines a point $h \in 2^J$ missing every member of the cover, proving (i)$\Rightarrow$(ii)$\Rightarrow$(iii).

Conversely, given a Boolean algebra $A \hookrightarrow \R$ and a proper filter $F \subseteq A$, restriction $2^\R \twoheadrightarrow 2^A$ (split by zero-extension) makes $2^A$ basically compact under (iii). Imposing the set-indexed family of closed conditions $h(0) = 0$, $h(1) = 1$, $h(\neg a) = 1 - h(a)$, $h(a \wedge b) = h(a)h(b)$ ($a,b \in A$), and $h(f)=1$ ($f\in F$) gives a $\{0,1\}$-homomorphism once finite satisfiability is checked. For a finite group of conditions, take the finite subalgebra generated by the elements mentioned. Choose an atom below the meet of the finitely many prescribed filter elements (the empty meet is $1$). The atom defines a homomorphism on this finite subalgebra. Giving the value zero elsewhere on $A$ gives a point of $2^A$ satisfying the chosen conditions. Compactness now gives a common solution, and its preimage of $1$ is the required ultrafilter.
\end{proof}

\begin{theorem}[Fixed-space Banach--Alaoglu on $\ell^\infty(\N)$]\label{an:compactness}
For $X = \ell^\infty(\N)$,
\[
  \B \vdash \BAX \longleftrightarrow \bigl(\Pow(\R) \wedge \BPI\bigr),
\]
and both are equivalent to each of the assertions:
\begin{enumerate}
\item $\mathcal F$ is a nonempty basically weak$^*$ compact set;
\item $\mathcal L$ is a nonempty basically weak$^*$ compact set.
\end{enumerate}
\end{theorem}
\begin{proof}
Assume $\BAX$. Using $(u_r)_{r\in\R}$ from Corollary~\ref{fnd:real-independent-family}, for any individual $A \subseteq \R$ the closed slices $\{\varphi \in B_{X^*} : \varphi(u_r) = 2\ind_A(r) - 1\}$ ($r \in \R$) have the finite intersection property (realized by $\delta_n$), so compactness produces a common $\varphi \in B_{X^*}$. Separating $D_{\pm} = \{\varphi \in B_{X^*} : \forall r \in \R\ (\varphi(u_r) \in \{-1,1\})\}$ and decoding $\{r \in \R : \varphi(u_r) = 1\}$ by Replacement proves $\Pow(\R)$, while $\varphi \mapsto ((\varphi(u_r)+1)/2)_{r\in\R}$ maps the compact set $D_{\pm}$ continuously onto $2^\R$, giving $\BPI$ by Lemma~\ref{an:cantor-compactness}.

Conversely, assume $\Pow(\R)\wedge\BPI$. For any normed space $Z$ with a given injection into $\R$, all graphs of maps $Z\to\R$ are subsets of a real-coded set. Thus $K_Z=\{f:Z\to\R:\abs{f(z)}\leq\norm z\text{ for all }z\}$ is a set. Since $Z\times\N$ injects into $\R$, Lemma~\ref{an:cantor-compactness} gives basic compactness of $2^{Z\times\N}$. The map
\[
   b\longmapsto\biggl(z\longmapsto\norm z\Bigl(2\sum_{n=0}^\infty 2^{-n-1}b(z,n)-1\Bigr)\biggr)
\]
is continuous for the finite-coordinate bases and maps onto $K_Z$. For $z\ne0$ use the floor-defined binary expansion of $(1+f(z)/\norm z)/2$, using all ones at value $1$. For $z=0$ use all zeros. The linearity conditions are closed and their common solution set in $K_Z$ is $B_{Z^*}$, so this ball is basically weak$^*$ compact. Taking $Z=X$ proves $\BAX$. For the global Banach--Alaoglu theorem see Rossi~\cite{Rossi}.

Under $\BAX$, the nonempty decreasing closed sets $F_n = \{\varphi \in B_{X^*} : \varphi(\ind) = 1,\ \varphi(e_k) = 0\ (k < n)\}$ ($\delta_n \in F_n$) intersect in $\mathcal F$, so $\mathcal F$ is nonempty and weak$^*$ compact; $\mathcal L$ is closed in $\mathcal F$ and nonempty by Proposition~\ref{an:charge}, hence compact. Conversely, if $\mathcal L$ is nonempty and compact, Lemma~\ref{an:TJ} exhibits $\mathcal F = \{L \circ J : L \in \mathcal L\}$ as its continuous image; if $\mathcal F$ is nonempty and compact, fix $\mu_0\in\mathcal F$. Each finite sign prescription on the $u_r$ is realized on an infinite set $P\subseteq\N$. For its increasing enumeration $e_P$, the free state $x\mapsto\mu_0(x\circ e_P)$ realizes that prescription. Compactness gives a free state for every binary assignment on $\R$. As in the first paragraph, decode these states to obtain $\Pow(\R)$. The closed subset of $\mathcal F$ defined by $\mu(u_r)\in\{-1,1\}$ for all $r$ then maps continuously onto $2^\R$, which gives $\BPI$.
\end{proof}

Countable systems of linear inequalities characterize $\BL$. Allowing arbitrary weak$^*$ closed sets in the dual ball gives a criterion for the existence of a free ultrafilter.

\begin{proposition}[Countable linear-inequality compactness]\label{an:linear-compactness}
Over $\B$, $\BL$ is equivalent to the principle that for every normed space $E$ and every sequence $((y_j,c_j))_{j\in\N}$ in $E \times \R$, if every finite subsystem $\varphi(y_j) \leq c_j$ ($j < n$) admits a solution $\varphi \in B_{E^*}$, then the entire countable system admits a common solution $\varphi \in B_{E^*}$.
\end{proposition}
\begin{proof}
Given $L_0 \in \mathcal L$, Collection gathers witnesses for all finite subsystems into a set, countable choice selects a sequence $(\varphi_n)_{n\in\N}$ solving the first $n$ inequalities, and $\varphi(y) = L_0((\varphi_n(y))_{n\in\N})$ defines an individual solution in $B_{E^*}$. Conversely, solving $\varphi(\ind) = 1$ and $\varphi(e_n) = 0$ ($n \in \N$) on $X$ (each finite subsystem is satisfied by $\delta_m$ when $m$ exceeds every constrained coordinate) produces a member of $\mathcal F$ and hence $\BL$.
\end{proof}

\begin{theorem}[Weak$^*$ countable compactness of $B_{X^*}$]\label{an:countable-compactness}
Over $\B + \Dual(X)$, the following are equivalent:
\begin{enumerate}
\item there exists a free ultrafilter on $\N$;
\item $B_{X^*}$ is weak$^*$ countably compact;
\item $\mathcal L$ is nonempty and weak$^*$ countably compact.
\end{enumerate}
\end{theorem}
\begin{proof}
Given a free ultrafilter $U$ on $\N$ and $(\varphi_n)_{n\in\N}$ in $B_{X^*}$, boundedness of $(\varphi_n(x))$ in $[-\norm{x}_\infty,\norm{x}_\infty]$ and interval compactness supply the real ultralimit $\varphi(x) = \lim_{n\to U} \varphi_n(x)$, formed as $\varphi \in B_{X^*}$ by Replacement on $X$. Every basic weak$^*$ neighborhood of $\varphi$ contains $U$-many $\varphi_n$. Given a sequence $(C_j)$ of weak$^*$ closed subsets with the finite intersection property, use countable choice to pick $\varphi_n\in\bigcap_{j\leq n}C_j$. Each tail belongs to $U$, so $\varphi\in\bigcap_j C_j$. This proves (ii). The ultrafilter state $x\mapsto\lim_{n\to U}x_n$ is free and yields a Banach limit by Proposition~\ref{an:charge}. Since $\mathcal L$ is weak$^*$ closed in $B_{X^*}$, (iii) follows.

Assume (ii). The nonempty decreasing weak$^*$ tail closures $C_m = \overline{\{\delta_n : n \geq m\}}^{\,w^*} \subseteq B_{X^*}$ intersect in some $\varphi \in \mathcal F$ satisfying the closed condition $\varphi(\ind_A) \in \{0,1\}$ for every $A \subseteq \N$, so $\{A \subseteq \N : \varphi(\ind_A) = 1\}$ is a free ultrafilter on $\N$.

Assume (iii) and fix $L_0 \in \mathcal L$ together with an explicit partition of $\N$ into infinite sets $(B_n)_{n\in\N}$ with increasing enumerations $h_n : \N \to B_n$. Put $\mu_n(x) = L_0(x \circ h_n) \in \mathcal F$ and $L_n = \mu_n \circ T \in \mathcal L$, and choose $L \in \bigcap_{m\in\N} \overline{\{L_n : n \geq m\}}^{\,\mathcal L,w^*}$. Setting $B_A = \bigcup_{n\in A} B_n$ for $A \subseteq \N$, Lemma~\ref{an:TJ} gives $L_n(J\ind_{B_A}) = \mu_n(\ind_{B_A}) = \ind_A(n)$. For each $A$, the set $\{M\in\mathcal L:M(J\ind_{B_A})\in\{0,1\}\}$ is closed and contains every $L_n$, hence also $L$. If $A$ is finite, $L_n(J\ind_{B_A})=0$ on a tail and so $L(J\ind_{B_A})=0$. The map $A\mapsto L(J\ind_{B_A})$ is finitely additive by linearity and has mass one because $J\ind=\ind$. Its sets of mass one form a free ultrafilter on $\N$.
\end{proof}

\begin{corollary}\label{an:no-BL-noncompact}
In $\B + \neg\BL$, $B_{X^*}$ exists as a set ($B_{X^*} \cong B_{\ell^1(\N)}$) but fails to be weak$^*$ countably compact, and hence fails to be basically weak$^*$ compact.
\end{corollary}
\begin{proof}
Proposition~\ref{an:charge} supplies $B_{X^*}$, while Theorem~\ref{an:countable-compactness} (or emptiness of $\bigcap_{n\in\N} F_n$) precludes weak$^*$ countable compactness since any free ultrafilter would induce $\BL$.
\end{proof}

\section{Operation-tree projection bands and residual functional collection}
\label{band:section}

Fix a free state $\lambda$ on $X$. Starting with the coordinate evaluations, we close under finite linear combinations and bounded pointwise $\lambda$-averages. Countable trees encode the resulting functionals by reals, so their collection $\Gamma_\lambda$ is a set even when $\Dual(X)$ fails. A band projection onto $\Gamma_\lambda$ then reduces the existence of $X^*$ to the existence of the set of Banach limits in its disjoint complement.

\subsection{Countable powers of \texorpdfstring{$X^*$}{X*} and \texorpdfstring{$\lambda$}{lambda}-operation trees}

Disjoint coordinate blocks allow a single functional on $X$ to encode a sequence of functionals. Section~\ref{bro:operator-section} uses this observation to collect operators with domain $X$.

\begin{proposition}\label{band:countable-power}
In $\B$, if $D = X^*$ is a set, then the countable power $D^\omega$ exists as a set and admits an injection $D^\omega \hookrightarrow B_D$; consequently, the collection of all countable subsets of $D$ is a set.
\end{proposition}
\begin{proof}
Fix a bijection $b : \N \times \N \to \N$ and define contractions $P_n, J_n : X \to X$ by $(P_n x)_k = x_{b(n,k)}$ and $(J_n x)_{b(m,k)} = \delta_{mn} x_k$, so $P_m J_n = \delta_{mn}\id_X$. Any individual sequence $(\varphi_n)_{n\in\N}$ in $D$ encodes into $\Phi \in B_D$ via
\[
  \psi_n = \frac{\varphi_n}{1 + \norm{\varphi_n}}, \qquad
  \Phi(x) = \sum_{n=0}^\infty 2^{-n-1} \psi_n(P_n x),
\]
from which $2^{n+1}(\Phi \circ J_n) = \psi_n$ and $\varphi_n = \psi_n / (1 - \norm{\psi_n})$. Separating $E_0 = \{\Phi \in B_D : \forall n \in \N,\ \norm{2^{n+1}(\Phi \circ J_n)} < 1\}$ and applying Replacement along $\N$ and then over $E_0$ decodes the full set $D^\omega$, injecting $D^\omega$ into $B_D$. Taking ranges of members of $D^\omega$ and adjoining $\varnothing$ collects all countable subsets of $D$.
\end{proof}

We return to the fixed free state $\lambda\in\mathcal F$.

\begin{definition}[$\lambda$-operation trees]\label{band:trees}
A \emph{$\lambda$-operation tree} is a countable well-founded rooted tree $T \subseteq \N^{<\N}$ carrying a positive integer norm bound $c_v \in \N_{>0}$ and an operation label at each node $v \in T$ of one of four types:
\begin{enumerate}
\item a leaf labeled by a coordinate functional $\delta_n$, with $c_v \geq 1$;
\item a finite linear combination $\sum_{j=1}^m a_j \varphi_{v_j}$ of child values, with $\sum_{j=1}^m \abs{a_j} c_{v_j} \leq c_v$;
\item the pointwise $\lambda$-average $x \mapsto \lambda((\varphi_{v_j}(x))_{j\in\N})$ of countably many children, with $c_{v_j} \leq c_v$ for every child $v_j$;
\item the normalization $\mathcal N(\varphi_w) = \varphi_w / \max(1,\norm{\varphi_w})$ of a single child $w$, with $c_v = 1$.
\end{enumerate}
Let $\Gamma_\lambda$ denote the collection of root functionals evaluated from all $\lambda$-operation trees.
\end{definition}

\begin{proposition}\label{band:tree-set}
In $\B$, $\Gamma_\lambda$ is a set admitting a canonical surjection $e_\lambda : \R \twoheadrightarrow \Gamma_\lambda$. It is a norm-closed linear subspace of $X^*$ containing all $\ell^1(\N)$-functionals, $\lambda$ itself, and at least one Banach limit, and it is closed under pointwise $\lambda$-averages of uniformly norm-bounded sequences in $\Gamma_\lambda$.
\end{proposition}
\begin{proof}
A real codes the tree $T\subseteq\N^{<\N}$, its integer bounds, and all its labels, including its real coefficients. Under $\DC$, well-foundedness is equivalent to the absence of a branch in $\N^\N$. This is a first-order condition on a code, so Separation on $\R$ gives the set of valid codes. Well-founded recursion assigns to each node $v$ an individual functional $\varphi_v\in X^*$ with $\norm{\varphi_v}\leq c_v$ (using Replacement on $X$ to form functional graphs and bounded real suprema on $B_X$ to compute $\norm{\varphi_w}$ at normalization nodes). Replacement on the code set forms $\Gamma_\lambda$, and assigning $0 \in \Gamma_\lambda$ to invalid real codes produces $e_\lambda : \R \twoheadrightarrow \Gamma_\lambda$.

Given a sequence $(\varphi_n)_{n\in\N}$ in $\Gamma_\lambda$ with $\sup_n \norm{\varphi_n} \leq M$ ($M \in \N_{>0}$), countable choice selects a tree code for each $\varphi_n$; scaling each root by $1/M$ and appending a normalization node resets its certificate bound to $c = 1$ without altering its functional value $\varphi_n / M$, after which joining the normalized trees beneath an average node and multiplying by $M$ produces a valid code for $x \mapsto \lambda((\varphi_n(x))_{n\in\N})$. For a norm-Cauchy sequence $(\varphi_n)$, the scalar sequence $(\varphi_n(x))$ converges for every $x$. Its ordinary limit agrees with its $\lambda$-average, and the uniform Cauchy bound on $B_X$ gives convergence in norm. Thus $\Gamma_\lambda$ is complete. If an individual $f\in X^*$ lies in its norm closure, countable choice in the set $\Gamma_\lambda$ gives $f_n\in\Gamma_\lambda$ with $\norm{f_n-f}<2^{-n}$. Completeness and uniqueness of the limit give $f\in\Gamma_\lambda$. Finite linear combinations of the $\delta_n$ are dense in the atomic $\ell^1(\N)$-functionals. Averaging the sequence $(\delta_n)$ gives $\lambda$, and averaging the initial Ces\`aro means of the $\delta_n$ gives the Banach limit $\lambda\circ C$.
\end{proof}

\begin{lemma}\label{band:precomposition}
If $A : X \to X$ is a bounded linear operator satisfying $\delta_n \circ A \in \Gamma_\lambda$ for all $n \in \N$, then $\varphi \circ A \in \Gamma_\lambda$ for every $\varphi \in \Gamma_\lambda$. In particular, $\Gamma_\lambda$ is invariant under precomposition by multiplication operators $M_h x = hx$ ($h \in X$) and by the operators $T$ and $J$ of~\eqref{an:TJ-def}.
\end{lemma}
\begin{proof}
Induct along a $\lambda$-operation tree for $\varphi$: leaves satisfy $\delta_n \circ A \in \Gamma_\lambda$, finite linear combinations and bounded pointwise $\lambda$-averages commute with precomposition by $A$ (multiplying uniform bounds by $\norm{A}$), and a normalization node becomes $(\varphi_w \circ A)/\max(1,\norm{\varphi_w})$, a scalar multiple of $\varphi_w \circ A \in \Gamma_\lambda$. For $M_h$, $J$, and $T$, each $\delta_n \circ A$ is a finite linear combination of coordinate functionals.
\end{proof}

\subsection{Order-ideal closure, band projection, and residual collection}

For positive functionals write $\mu\perp\nu$ if $\mu\wedge\nu=0$. For any fixed $\lambda$, write $\Gamma_\lambda^d$ for the class of all $\varphi\in X^*$ such that $\abs{\varphi}\wedge\abs{\gamma}=0$ for every $\gamma\in\Gamma_\lambda$.

\begin{lemma}\label{band:lattice}
The space $\Gamma_\lambda$ is closed under modulus $\abs{\varphi}$, Jordan parts $\varphi^\pm$, and finite lattice suprema and infima.
\end{lemma}
\begin{proof}
For $\varphi \in \Gamma_\lambda$, total variation over finite partitions of $\N$ together with $\DC$ supplies sign sequences $h_n \in \{-1,1\}^\N$ with $\varphi(h_n) > \norm{\varphi} - 2^{-n}$. Because $\abs{\varphi} - \varphi \circ M_{h_n} \geq 0$, Lemma~\ref{an:lattice-calculus} gives
\[
  \norm[\big]{\abs{\varphi} - \varphi \circ M_{h_n}} = \abs{\varphi}(\ind) - \varphi(h_n) = \norm{\varphi} - \varphi(h_n) < 2^{-n}.
\]
Lemma~\ref{band:precomposition} and norm-closure of $\Gamma_\lambda$ place $\abs{\varphi} \in \Gamma_\lambda$, whence $\varphi^\pm = (\abs{\varphi} \pm \varphi)/2$ and $\varphi \vee \psi = (\varphi + \psi + \abs{\varphi - \psi})/2$ lie in $\Gamma_\lambda$.
\end{proof}

\begin{lemma}[Dominated Radon--Nikodym approximation]\label{band:dominated}
If $0 \leq \nu \leq \mu$ are individually given bounded functionals on $X$, there exists in $\B$ a sequence $(h_n)_{n\in\N}$ in $X$ such that $\lim_{n\to\infty} \norm{\nu - \mu \circ M_{h_n}} = 0$.
\end{lemma}
\begin{proof}
Assume $\mu \neq 0$ and equip $X$ with the positive semidefinite inner product $\langle x,y\rangle_\mu = \mu(xy)$. Because every sequence in the quotient $X / \{x : \mu(x^2) = 0\}$ lifts by $\DC$ to a sequence in $X$, Cauchy sequences in the pre-Hilbert quotient are collected by Replacement from a Separation subset of $X^\N$ (which exists in $\B$ via real coding), forming the Hilbert completion $H_\mu$ in $\B$ without invoking $\BC$. Cauchy--Schwarz gives $\abs{\nu(x)}^2 \leq \nu(\ind)\nu(x^2) \leq \mu(\ind)\mu(x^2)$, so $\nu$ extends to a bounded linear functional on $H_\mu$. By Theorem~\ref{bro:hilbert-core}(iii), $\nu$ is represented by some $h \in H_\mu$; choosing $h_n \in X$ converging to $h$ in $H_\mu$ yields
\[
  \abs{\nu(x) - \mu(h_n x)} \leq \norm{h - h_n}_{2,\mu} \norm{x}_{2,\mu} \leq \mu(\ind)^{1/2} \norm{h - h_n}_{2,\mu} \norm{x}_\infty,
\]
so $\norm{\nu - \mu \circ M_{h_n}} \to 0$.
\end{proof}

\begin{corollary}\label{band:ideal}
The space $\Gamma_\lambda$ is a norm-closed order ideal in the class $X^*$: whenever $\gamma \in \Gamma_\lambda$ and $\abs{\varphi} \leq \abs{\gamma}$, one has $\varphi \in \Gamma_\lambda$.
\end{corollary}
\begin{proof}
Combine Lemmas~\ref{band:precomposition}, \ref{band:lattice}, and~\ref{band:dominated} with norm-closure of $\Gamma_\lambda$ on $\varphi^+$ and $\varphi^-$.
\end{proof}

\begin{theorem}[Canonical band projection]\label{band:projection}
For every individually given positive functional $\mu$ on $X$, the set $S_\mu = \{\gamma \in \Gamma_\lambda : 0 \leq \gamma \leq \mu\}$ possesses a largest element $P_\lambda \mu$, and $Q_\lambda \mu = \mu - P_\lambda \mu \geq 0$ satisfies $Q_\lambda \mu \perp \gamma$ for all $\gamma \in \Gamma_\lambda^+$. Extending $P_\lambda$ and $Q_\lambda$ by Jordan decomposition defines positive contractive linear projections on the definable class $X^*$ satisfying
\[
  \varphi = P_\lambda \varphi + Q_\lambda \varphi, \qquad
  \norm{\varphi} = \norm{P_\lambda \varphi} + \norm{Q_\lambda \varphi}.
\]
Whenever $\Dual(X)$ holds, $P_\lambda$ and $Q_\lambda$ are bounded operators on the dual space and $X^* = \Gamma_\lambda \oplus_1 \Gamma_\lambda^d$.
\end{theorem}
\begin{proof}
Form $S_\mu$ by Separation on $\Gamma_\lambda$ and let $t=\sup_{\nu\in S_\mu}\nu(\ind)$. This supremum is at most $\mu(\ind)$. Choose $\nu_n\in S_\mu$ with $\nu_n(\ind)>t-2^{-n}$. The finite suprema $\gamma_n=\nu_0\vee\cdots\vee\nu_n$ belong to $S_\mu$ and increase. For $m\geq n$,
\[
  \norm{\gamma_m-\gamma_n}=\gamma_m(\ind)-\gamma_n(\ind)
  \leq t-\gamma_n(\ind)<2^{-n}.
\]
Their norm limit $\gamma$ lies in $S_\mu$ and has mass $t$. For each $\nu\in S_\mu$, the positive functional $(\gamma\vee\nu)-\gamma$ has mass zero. Hence $\nu\leq\gamma$, so $P_\lambda\mu=\gamma$.

Set $\eta=\mu-\gamma\geq0$. For $\rho\in\Gamma_\lambda^+$, Corollary~\ref{band:ideal} gives $\eta\wedge\rho\in\Gamma_\lambda^+$, and $\gamma + (\eta \wedge \rho) \leq \mu$ forces $\eta \wedge \rho = 0$ by maximality; conversely, any decomposition $\mu = \gamma' + \eta'$ with $\gamma' \in \Gamma_\lambda^+$ and $\eta' \perp \Gamma_\lambda^+$ forces $\gamma' = P_\lambda \mu$ because $(\nu-\gamma')^+$ is dominated both by $\eta'$ and by $\nu\in\Gamma_\lambda^+$ for every $\nu\in S_\mu$.

If $\eta_1,\eta_2$ are positive and disjoint from $\Gamma_\lambda$, let $0\leq\rho\leq\eta_1+\eta_2$ also be dominated by some $\nu\in\Gamma_\lambda^+$. Then $\rho\wedge\eta_1$ and $\rho-\rho\wedge\eta_1$ are dominated by $\nu$ and respectively by $\eta_1$ and $\eta_2$, so both are zero. Thus disjoint positive remainders are closed under addition. Uniqueness of the decomposition gives additivity and positive homogeneity of the two components on $(X^*)^+$. They extend linearly by taking differences. For either component $D=P_\lambda,Q_\lambda$, we have $0\leq D\varphi^\pm\leq\varphi^\pm$, so $D\varphi^+$ and $D\varphi^-$ are disjoint. This gives $\abs{P_\lambda \varphi} = P_\lambda\abs{\varphi}$, $\abs{Q_\lambda \varphi} = Q_\lambda\abs{\varphi}$, and $\norm{\varphi} = \abs{\varphi}(\ind) = \norm{P_\lambda\varphi} + \norm{Q_\lambda\varphi}$.
\end{proof}

\begin{definition}\label{band:residual}
Let $\mathcal R_\lambda = \{L \in \mathcal L : \forall \gamma \in \Gamma_\lambda^+,\ L \perp \gamma\}$ denote the definable class of \emph{residual Banach limits} disjoint from $\Gamma_\lambda$.
\end{definition}

\begin{theorem}[Residual collection]\label{band:collection}
For every free state $\lambda$ on $X$,
\[
  \Dual(X) \quad\Longleftrightarrow\quad \mathcal R_\lambda \text{ is a set}.
\]
Every individual bounded linear functional $\varphi$ on $X$ admits a representation
\begin{equation}\label{band:five-param}
  \varphi = \gamma + a(L_+ \circ J) - b(L_- \circ J), \qquad
  \gamma \in \Gamma_\lambda,\ a,b \in \R_{\geq 0},\ L_+,L_- \in \mathcal R_\lambda \cup \{0\}.
\end{equation}
Moreover, $\mathcal R_\lambda = \varnothing \Leftrightarrow X^* = \Gamma_\lambda \Leftrightarrow \mathcal L \subseteq \Gamma_\lambda$.
\end{theorem}
\begin{proof}
If $\eta\in\Gamma_\lambda^d$ is positive and normalized, then $0\leq\eta(e_n)\delta_n\leq\eta$. Since $\delta_n\in\Gamma_\lambda$, disjointness implies $\eta(e_n)=0$. Thus $\eta$ vanishes on $X_0$ and belongs to $\mathcal F$, and by Lemma~\ref{an:TJ}, $L = \eta \circ T \in \mathcal L$ satisfies $L \circ J = \eta$. Furthermore, $L \in \mathcal R_\lambda$: if $0 \leq \rho \leq L$ and $\rho \leq \gamma \in \Gamma_\lambda^+$, then $0 \leq \rho \circ J \leq \eta$ and $\rho \circ J \leq \gamma \circ J \in \Gamma_\lambda^+$ (Lemma~\ref{band:precomposition}), forcing $\rho \circ J = 0$ and hence $\rho(\ind) = \rho(J\ind) = 0$, so $\rho = 0$.

Applying this construction to the normalized positive and negative parts of $q = Q_\lambda \varphi$ alongside $\gamma = P_\lambda \varphi$ establishes~\eqref{band:five-param}. Separation extracts $\mathcal R_\lambda$ from $X^*$, while Replacement over $\Gamma_\lambda \times \R_{\geq 0}^2 \times (\mathcal R_\lambda \cup \{0\})^2$ via~\eqref{band:five-param} reconstructs $X^*$ whenever $\mathcal R_\lambda$ is a set. If any $\varphi \in X^* \setminus \Gamma_\lambda$ exists, normalizing $Q_\lambda\abs{\varphi} \neq 0$ and composing with $T$ produces an element of $\mathcal R_\lambda$, proving the final equivalences.
\end{proof}

\subsection{Absorption, diagonal non-compactness, and countable compactness in \texorpdfstring{$\Gamma_\lambda$}{Gamma\_lambda}}
\label{cls:generated-section}

Write $K_\lambda = B_{\Gamma_\lambda}$, $F_\lambda = \Gamma_\lambda \cap \mathcal F$, and $L_\lambda = \Gamma_\lambda \cap \mathcal L$, all of which are nonempty norm-closed convex sets in $\B$ equipped with the relative weak$^*$ rational-evaluation base~\eqref{fnd:evaluation-base}.

\begin{proposition}[Countable absorption]\label{cls:absorption}
If $\lambda, \mu \in \mathcal F$ satisfy $\lambda \in \Gamma_\mu$, then $\Gamma_\lambda \subseteq \Gamma_\mu$. For every sequence of free states $(\lambda_n)_{n\in\N}$ there is a free state $\mu$ such that $\Gamma_{\lambda_n}\subseteq\Gamma_\mu$ for all $n$. Under $\BL$, every sequence $(\varphi_n)_{n\in\N}$ of bounded functionals on $X$ is contained in some $\Gamma_\mu$.
\end{proposition}
\begin{proof}
Suppose $\lambda\in\Gamma_\mu$. The only step in the induction along a $\lambda$-operation tree that depends on the state is averaging. At a node with uniformly bounded children $\varphi_j \in \Gamma_\mu$, $Ax = (\varphi_j(x))_{j\in\N}$ defines a bounded operator $A : X \to X$ with $\delta_j \circ A = \varphi_j \in \Gamma_\mu$, so $\lambda \circ A \in \Gamma_\mu$ by Lemma~\ref{band:precomposition}. For a sequence $(\lambda_n)$ in $\mathcal F$, $\mu = \sum_{n=0}^\infty 2^{-n-1} \lambda_n \in \mathcal F$ dominates $2^{-n-1}\lambda_n$, so $\lambda_n\in\Gamma_\mu$ by Corollary~\ref{band:ideal}. The first assertion now gives $\Gamma_{\lambda_n}\subseteq\Gamma_\mu$ for every $n$.

For a general sequence $(\varphi_n)$, fix a free state $\lambda_0$ using $\BL$ and Proposition~\ref{an:charge}. Writing $\varphi_n=\varphi_{a^{(n)}}+\psi_n$ with $a^{(n)}_k=\varphi_n(e_k)$ as in Proposition~\ref{an:atomic} and setting $\nu_n = \abs{\psi_n}/\norm{\psi_n}$ when $\psi_n \neq 0$ (and $\nu_n = \lambda_0$ otherwise) gives $\mu=\tfrac12\lambda_0+\sum_{n=0}^\infty 2^{-n-2}\nu_n\in\mathcal F$. Each $\nu_n$ lies in $\Gamma_\mu$ by domination. The ideal property gives $\psi_n\in\Gamma_\mu$, and the atomic part belongs to $\Gamma_\mu$ by Proposition~\ref{band:tree-set}.
\end{proof}

Fix the independent family $(u_r)_{r\in\R}$ of Corollary~\ref{fnd:real-independent-family} and put $w_r = J u_r \in X$, spanning $Y = \overline{\spanr}\{w_r : r \in \R\} \cong \ell^1(\R)$.

\begin{theorem}[Diagonal extension obstruction in $\Gamma_\lambda$]\label{cls:diagonal}
For every free state $\lambda$, there exists in $\B$ a function $\varepsilon_\lambda : \R \to \{-1,1\}$ such that the norm-$1$ functional $f_\lambda\bigl(\sum_{r\in\R} a_r w_r\bigr) = \sum_{r\in\R} \varepsilon_\lambda(r) a_r$ on $Y$ admits no bounded linear extension in $\Gamma_\lambda$, whereas for every given sequence $(r_j)_{j\in\N}$ in $\R$ there exists $L \in L_\lambda$ satisfying $L(w_{r_j}) = \varepsilon_\lambda(r_j)$ for all $j \in \N$.
\end{theorem}
\begin{proof}
Using the canonical code surjection $e_\lambda : \R \twoheadrightarrow \Gamma_\lambda$ of Proposition~\ref{band:tree-set}, define $\varepsilon_\lambda(r) = -1$ if $e_\lambda(r)(w_r) = 1$, and $\varepsilon_\lambda(r) = 1$ otherwise. Any $\varphi \in \Gamma_\lambda$ has $\varphi = e_\lambda(r)$ for some $r \in \R$, whence $\varphi(w_r) \neq \varepsilon_\lambda(r) = f_\lambda(w_r)$. Conversely, given $(r_j)_{j\in\N}$, at stage $k$ take the least $n_k\in\N$ exceeding all earlier choices and satisfying $u_{r_j}(n_k) = \varepsilon_\lambda(r_j)$ for all $j \leq k$; then $\mu(x) = \lambda((x_{n_k})_{k\in\N}) \in F_\lambda$ and $L = \mu \circ T \in L_\lambda$ (Lemma~\ref{band:precomposition}) satisfy $L(w_{r_j}) = \mu(TJ u_{r_j}) = \mu(u_{r_j}) = \varepsilon_\lambda(r_j)$ by Lemma~\ref{an:TJ}.
\end{proof}

\begin{corollary}\label{cls:never-compact}
For every free state $\lambda$, none of $K_\lambda$, $F_\lambda$, or $L_\lambda$ is basically weak$^*$ compact (even in $\mathsf{ZFC}$): in each set, the closed affine slices $C_r = \{\varphi : \varphi(w_r) = \varepsilon_\lambda(r)\}$ ($r \in \R$) have nonempty intersection on every countable subfamily while $\bigcap_{r\in\R} C_r = \varnothing$.
\end{corollary}
\begin{proof}
Each $L$ supplied by Theorem~\ref{cls:diagonal} lies in $L_\lambda\subseteq F_\lambda\subseteq K_\lambda$. A point in all the slices in any of the three sets would extend $f_\lambda$.
\end{proof}

\begin{lemma}\label{cls:convex-average}
If $C \subseteq K_\lambda$ is convex and relatively weak$^*$ closed, and $(\varphi_n)_{n\in\N}$ in $K_\lambda$ lies in $C$ eventually, then the pointwise $\lambda$-average $\varphi(x) = \lambda((\varphi_n(x))_{n\in\N})$ belongs to $C$.
\end{lemma}
\begin{proof}
We have $\varphi \in K_\lambda$ by Proposition~\ref{band:tree-set}. If $\varphi\notin C$, take a basic neighborhood of $\varphi$ disjoint from $C$. Its finite evaluation tuple $x_1,\dots,x_m\in X$ separates $v = (\varphi(x_1),\dots,\varphi(x_m))$ from the closure $H \subseteq \R^m$ of $\{(\psi(x_1),\dots,\psi(x_m)) : \psi \in C\}$. Since $H$ is compact and convex, Euclidean nearest-point separation supplies $a_1,\dots,a_m \in \R$ with $\sum_{j=1}^m a_j \varphi(x_j) > \sup_{\psi\in C} \sum_{j=1}^m a_j \psi(x_j)$, contradicting positivity and freeness of $\lambda$ applied to the scalar sequence $\bigl(\sum_{j=1}^m a_j \varphi_n(x_j)\bigr)_{n\in\N}$.
\end{proof}

\begin{theorem}[Convex versus full countable compactness in $\Gamma_\lambda$]\label{cls:generated-compactness}
In $\B$, every sequence of relatively weak$^*$ closed convex subsets of $K_\lambda$, $F_\lambda$, or $L_\lambda$ with the finite intersection property has nonempty intersection. For arbitrary sequences of relatively weak$^*$ closed subsets, the following are equivalent:
\begin{enumerate}
\item $\Gamma_\lambda$ contains the state $\nu_U$ of some free ultrafilter $U$ on $\N$;
\item $K_\lambda$ is weak$^*$ countably compact;
\item $F_\lambda$ is weak$^*$ countably compact;
\item $L_\lambda$ is weak$^*$ countably compact.
\end{enumerate}
In particular, for any free ultrafilter $U$ on $\N$, the norm-complete band ball $K_{\nu_U}$ is weak$^*$ countably compact yet not weak$^*$ compact.
\end{theorem}
\begin{proof}
Both $F_\lambda$ and $L_\lambda$ are relatively weak$^*$ closed and convex in $K_\lambda$: positivity, normalization, vanishing on $X_0$, and shift invariance are closed evaluation conditions. Thus a relatively closed convex subset of either is also closed and convex in $K_\lambda$. For a sequence $(C_j)$ with the finite intersection property, use $\DC$ to pick $\varphi_n\in\bigcap_{j\leq n}C_j$. Lemma~\ref{cls:convex-average} places their $\lambda$-average in every $C_j$.

If $\nu_U \in \Gamma_\lambda$ for a free ultrafilter $U$, then for any $(\varphi_n)_{n\in\N}$ in $K_\lambda$, $Ax = (\varphi_n(x))_{n\in\N}$ satisfies $\delta_n \circ A = \varphi_n \in \Gamma_\lambda$, so $\nu_U \circ A \in K_\lambda$ by Lemma~\ref{band:precomposition}; since $\nu_U \circ A$ is the weak$^*$ $U$-ultralimit of $(\varphi_n)$, $K_\lambda$ and its closed subsets $F_\lambda, L_\lambda$ are weak$^*$ countably compact, proving (i)$\Rightarrow$(ii)$\Rightarrow$(iii)$\Rightarrow$(iv).

Conversely, under (ii), intersecting the relative tail closures $\overline{\{\delta_n : n \geq m\}}^{\,K_\lambda,w^*}$ produces a $\{0,1\}$-valued free state $\nu_U \in F_\lambda \subseteq \Gamma_\lambda$. Under (iv), fix $L_0 \in L_\lambda$ and an explicit partition $\N = \bigsqcup_{n\in\N} B_n$ into infinite sets with increasing enumerations $h_n : \N \to B_n$. By Lemma~\ref{band:precomposition}, $\mu_n(x) = L_0(x \circ h_n) \in F_\lambda$ and $L_n = \mu_n \circ T \in L_\lambda$. Choosing $L \in \bigcap_{m\in\N} \overline{\{L_n : n \geq m\}}^{\,L_\lambda,w^*}$ and defining $(Kx)_k = x_n$ for $k \in B_n$, Lemma~\ref{band:precomposition} places $\eta = L \circ J \circ K \in \Gamma_\lambda$, and $\eta$ is a state since $J$ and $K$ are positive and unital. For each $A\subseteq\N$ we have $L_n(JK\ind_A)=\mu_n(\ind_{\bigcup_{m\in A} B_m})=\ind_A(n)$. Membership of $L$ in all tail closures gives $\eta(\ind_A)\in\{0,1\}$ and $\eta(\ind_A)=0$ for finite $A$. Therefore $U=\{A\subseteq\N:\eta(\ind_A)=1\}$ is a free ultrafilter. Uniform approximation by step sequences gives $\eta=\nu_U$, proving (iv)$\Rightarrow$(i).
\end{proof}

\subsection{Amplification of nonzero residual bands}

\begin{theorem}[Residual $\ell^1(2^\N)$ amplification]\label{cls:residual-amplification}
In $\B$, if $\Gamma_\lambda$ does not exhaust all individual bounded linear functionals on $X$, then $\mathcal R_\lambda$ contains a set-indexed family $(L_r)_{r\in 2^\N}$ of pairwise lattice-disjoint Banach limits whose closed linear span is canonically isometric to $\ell^1(2^\N)$ (and $1$-complemented in $\Gamma_\lambda^d$ whenever $\Dual(X)$ holds).
\end{theorem}
\begin{proof}
By Theorem~\ref{band:collection}, any functional outside $\Gamma_\lambda$ yields a positive normalized free state $\eta \in \Gamma_\lambda^d$. Using the dyadic tree blocks $B_t$, branches $A_r$, and operators $T_r$ of Lemma~\ref{an:branch-means}, put $L_r=\eta\circ T_r$ for $r\in2^\N$. Each $T_r$ is positive and unital. The block estimate in that lemma gives $\abs{(T_rSx-T_rx)_n}\leq2^{1-n}\norm{x}_\infty$. Since $\eta$ vanishes on $c_0(\N)$, this proves $L_r\circ S=L_r$ and hence $L_r\in\mathcal L$. Define $J_r:X\to X$ by assigning $x_n$ on $B_{r\upharpoonright n}$ and $0$ outside $A_r$, so $T_r J_r = \id_X$ and $J_r \ind = \ind_{A_r}$. Each coordinate of $J_r$ is a coordinate functional or $0$, so $\gamma \circ J_r \in \Gamma_\lambda$ for all $\gamma \in \Gamma_\lambda$ by Lemma~\ref{band:precomposition}. If $0 \leq \rho \leq L_r$ and $\rho \leq \gamma \in \Gamma_\lambda^+$, then $0 \leq \rho \circ J_r \leq \eta$ and $\rho \circ J_r \leq \gamma \circ J_r \in \Gamma_\lambda^+$, forcing $\rho \circ J_r = 0$; since $L_r(\ind_{\N\setminus A_r}) = 0$ also forces $\rho(\ind_{\N\setminus A_r}) = 0$, we get $\rho(\ind) = \rho(\ind_{A_r}) = \rho(J_r\ind) = 0$, so $L_r \in \mathcal R_\lambda$. Almost disjointness of $(A_r)_{r\in 2^\N}$ and freeness give $L_r \perp L_s$ ($r \neq s$) and $L_r(\ind_{A_s}) = \delta_{rs}$, whereupon the isometry $E : \ell^1(2^\N) \to \Gamma_\lambda^d$ and contractive left inverse $P\psi = (\psi(\ind_{A_r}))_{r\in 2^\N}$ follow exactly as in Theorem~\ref{an:complemented}.
\end{proof}

In the ambient $\mathsf{ZFC}$ universe the residual class can be counted. For a free ultrafilter $U$, write $\Gamma_U=\Gamma_{\nu_U}$ and $\mathcal R_U=\mathcal R_{\nu_U}$. Section~\ref{uf:section} considers the corresponding internal cardinality question.

\begin{proposition}\label{band:external-large}
In $\mathsf{ZFC}$, for every free ultrafilter $U$ on $\N$, $\Gamma_U^d$ contains $2^{\mathfrak c}$ pairwise disjoint ultrafilter states and $\mathcal R_U$ contains $2^{\mathfrak c}$ pairwise disjoint Banach limits.
\end{proposition}
\begin{proof}
Since $e_{\nu_U} : \R \twoheadrightarrow \Gamma_U$, $\abs{\Gamma_U} \leq \mathfrak c$, whereas extending binary assignments on the independent family of Corollary~\ref{fnd:real-independent-family} yields $2^{\mathfrak c}$ free ultrafilters on $\N$. Every ultrafilter state $\nu$ is a lattice atom in $X^*$ ($0 \leq \rho \leq \nu \Rightarrow \rho = \rho(\ind)\nu$), so any $\nu \notin \Gamma_U$ has $P_{\nu_U}\nu = 0$ and lies in $\Gamma_U^d$, leaving $2^{\mathfrak c}$ pairwise disjoint ultrafilter states $\nu \in \Gamma_U^d$. Mapping $\nu \mapsto L_\nu = \nu \circ T \in \mathcal R_U$ preserves pairwise disjointness since $0 \leq \rho \leq L_\nu, L_{\nu'}$ implies $0 \leq \rho \circ J \leq \nu, \nu'$ and hence $\rho(\ind) = \rho(J\ind) = 0$.
\end{proof}

\part{Operator ideals and Schatten classes}
\label{part:operators}

\section{Collection criteria for operator ideals and the adjoint obstruction}
\label{bro:operator-section}

For normed spaces $E$ and $F$, write $\mathcal L(E,F)$ for the class of bounded linear operators $E\to F$. Its subclasses $\mathcal F(E,F)$ and $\mathcal K(E,F)$ consist of the finite-rank and compact operators, respectively. Here $T$ is \emph{compact} if $T(B_E)$ is totally bounded in $F$. When $F$ is Banach, this is equivalent under $\DC$ to metric compactness of $\overline{T(B_E)}$. Let $\mathcal N(E,F)$ denote the definable class of \emph{nuclear} operators, i.e., operators admitting an individual series representation
\[
  Tx = \sum_{n=0}^\infty f_n(x) y_n \qquad (x \in E), \qquad \sum_{n=0}^\infty \norm{f_n}_{E^*} \norm{y_n}_F < \infty,
\]
where $(f_n)_{n\in\N}$ is a sequence of bounded linear functionals on $E$ and $(y_n)_{n\in\N}$ is a sequence in $F$. The definition requires convergence in $F$ for each $x$, which follows from the norm bound whenever $F$ is complete. When $E = F$, we write $\mathcal L(E) = \mathcal L(E,E)$, $\mathcal F(E) = \mathcal F(E,E)$, $\mathcal K(E) = \mathcal K(E,E)$, and $\mathcal N(E) = \mathcal N(E,E)$. Unless noted otherwise, all theorems in Part~\ref{part:operators} are proved in $\B$.

\subsection{Finite-rank operators and countably separated targets}

\begin{theorem}\label{bro:finite-rank}
For every normed space $E$ and every nonzero normed space $F$,
\[
  \mathcal F(E,F) \text{ is a set} \quad\Longleftrightarrow\quad \Dual(E).
\]
When $F$ is finite-dimensional and nonzero, the same equivalence holds with $\mathcal L(E,F)$, $\mathcal K(E,F)$, or $\mathcal N(E,F)$ in place of $\mathcal F(E,F)$.
\end{theorem}
\begin{proof}
If $D = E^*$ is a set, Replacement on $(D \times F)^{<\omega}$ sends $((f_0,y_0),\dots,(f_{m-1},y_{m-1}))$ to $x \mapsto \sum_{j<m} f_j(x) y_j$; expanding any finite-rank bounded operator in a basis of its range shows that every member of $\mathcal F(E,F)$ occurs. Conversely, fix $0 \neq y \in F$ and separate from $\mathcal F(E,F)$ those operators with range contained in $\R y$; each such $T$ determines a unique functional $f_T \in E^*$ via $Tx = f_T(x)y$ ($\norm{f_T} = \norm{T}/\norm{y}$), and Replacement recovers $E^*$ without requiring any functional on $F$. When $\dim F < \infty$, all four operator classes coincide.
\end{proof}

\begin{lemma}\label{bro:separable-functionals}
In $\B$:
\begin{enumerate}
\item every nonzero separable normed space $F$ admits a sequence $(\rho_n)_{n\in\N}$ in $B_{F^*}$ satisfying $\norm{y}_F = \sup_{n\in\N} \abs{\rho_n(y)}$ for all $y \in F$;
\item every infinite-dimensional normed space $F$ carrying a given countable point-separating sequence $(\rho_m)_{m\in\N}$ of bounded linear functionals admits a biorthogonal sequence $(y_n,\sigma_n)_{n\in\N}$ in $F \times F^*$ satisfying $\norm{y_n}_F = 1$ and $\sigma_n(y_k) = \delta_{nk}$ for all $n,k \in \N$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), fix a dense sequence $(d_n)$ in $F$. Given a functional $g$ on a subspace $D$ with bound $M$, skip a vector $d_n\in D$. Otherwise the possible values of an extension at $d_n$, with the same bound, form the interval
\[
  \bigl[\sup_{z\in D}\{g(z)-M\norm{d_n-z}\},\,
        \inf_{z\in D}\{g(z)+M\norm{d_n-z}\}\bigr].
\]
Both endpoints are real. Indeed, $g(z)-g(w)\leq M\norm{z-w}\leq M(\norm{z-d_n}+\norm{w-d_n})$, and $z=0$ gives a finite bound on each side. Take the midpoint and extend linearly to $D+\R d_n$. Recursion from the original domain $D$ gives a functional on the dense subspace $D+\spanr\{d_n:n\in\N\}$, with a unique continuous extension to $F$. For each $n$, apply this rule to $td_n\mapsto t\norm{d_n}$ on $\R d_n$, using the zero functional for $d_n=0$. Replacement gives a sequence with $\norm{\rho_n}\leq1$ and $\rho_n(d_n)=\norm{d_n}$. Now $\rho_n(y)\geq\norm y-2\norm{y-d_n}$, proving the asserted norm formula.

For (ii), form $D_0 = \spanr\{\rho_m : m \in \N\}$ via finite lists without assuming $\Dual(F)$. Given a partial biorthogonal list $(y_0,\sigma_0),\dots,(y_{n-1},\sigma_{n-1}) \in (F \times D_0)^n$, the common kernel $\bigcap_{j<n} \ker\sigma_j \subseteq F$ has finite codimension and is therefore nonzero; select a unit vector $y_n \in \bigcap_{j<n} \ker\sigma_j$, let $m$ be the least index with $\rho_m(y_n) \neq 0$, and set
\[
  \sigma_n = \frac{\rho_m - \sum_{j<n} \rho_m(y_j)\sigma_j}{\rho_m(y_n)} \in D_0.
\]
Then $\sigma_n(y_n) = 1$ and $\sigma_n(y_j) = 0 = \sigma_j(y_n)$ for $j < n$. Thus each valid finite list has a successor. These lists form a set by Separation on $(F\times D_0)^{<\omega}$, so $\DC$ gives the sequence.
\end{proof}

Write $\DSeq(E)$ for the conjunction of $\Dual(E)$ and sethood of $(E^*)^\omega$.

\begin{theorem}[Operator collection into countably separated targets]\label{bro:operator-sequences}
Let $F$ be an infinite-dimensional Banach space equipped with a countable separating sequence of bounded linear functionals, and let $E$ be any normed space. Over $\B$, the following are equivalent:
\begin{enumerate}
\item $\DSeq(E)$;
\item $\mathcal L(E,F)$ is a set;
\item $\mathcal K(E,F)$ is a set;
\item $\mathcal N(E,F)$ is a set.
\end{enumerate}
The equivalence remains valid if any of the operator classes is replaced by its closed operator-norm unit ball. In particular, this applies to every infinite-dimensional separable Banach target $F$.
\end{theorem}
\begin{proof}
Assume (i), put $D = E^*$, and let $(\rho_n)_{n\in\N}$ separate points of $F$. By Separation on $D^\omega$, extract those sequences $(g_n)_{n\in\N}$ for which there exists $M \in \N_{>0}$ such that every $x \in E$ admits a (necessarily unique) $y \in F$ satisfying $\rho_n(y) = g_n(x)$ for all $n \in \N$ and $\norm{y}_F \leq M\norm{x}_E$. Replacement on $E$ forms the corresponding bounded linear operator $T : E \to F$, and Replacement over the separated code set forms $\mathcal L(E,F)$, since every bounded $T : E \to F$ arises from $(\rho_n \circ T)_{n\in\N} \in D^\omega$. Full first-order Separation then extracts $\mathcal K(E,F)$, $\mathcal N(E,F)$, and their unit balls (quantifying over individual sequence graphs in the nuclear definition).

Conversely, fix a biorthogonal sequence $(y_n,\sigma_n)_{n\in\N}$ in $F \times F^*$ by Lemma~\ref{bro:separable-functionals}(ii). Any individual sequence $(f_n)_{n\in\N}$ of bounded functionals on $E$ defines
\[
  \psi_n = \frac{f_n}{1 + \norm{f_n}}, \qquad
  Tx = \sum_{n=0}^\infty 2^{-n-1} \psi_n(x) y_n \qquad (x \in E).
\]
Completeness of $F$ ensures uniform convergence on $B_E$ to an operator $T \in B_{\mathcal L(E,F)}$ that is nuclear by the displayed expansion. Its finite-rank partial sums converge in operator norm, so $T$ is compact. Biorthogonality gives $2^{n+1}(\sigma_n \circ T) = \psi_n$ and $f_n = \psi_n / (1 - \norm{\psi_n})$. Suppose that one of the three operator classes or its unit ball is a set $\mathcal C$. Separate
\[
  \mathcal C_0 = \bigl\{T \in \mathcal C : \forall n \in \N,\ \norm{2^{n+1}(\sigma_n \circ T)} < 1\bigr\},
\]
decode the sequence $\bigl(2^{n+1}(\sigma_n \circ T) / (1 - \norm{2^{n+1}(\sigma_n \circ T)})\bigr)_{n\in\N}$ for each $T \in \mathcal C_0$ by Replacement over $\N$, and collect all decoded sequences by Replacement over $\mathcal C_0$. Because every individual sequence $(f_n)$ occurs, this image is $(E^*)^\omega$, and projecting onto the $0$th coordinate yields $E^*$.
\end{proof}

\begin{corollary}\label{bro:linfty-operator-classification}
For $X = \ell^\infty(\N)$ and any nonzero Banach space $F$ admitting a countable separating sequence of bounded linear functionals (in particular, $F = X$ or any nonzero separable Banach space), each of $\mathcal L(X,F)$, $\mathcal K(X,F)$, and $\mathcal N(X,F)$ is a set in $\B$ if and only if $\Dual(X)$ holds.
\end{corollary}
\begin{proof}
Proposition~\ref{band:countable-power} gives $\Dual(X) \Rightarrow \DSeq(X)$, after which Theorem~\ref{bro:operator-sequences} (and Theorem~\ref{bro:finite-rank} when $\dim F < \infty$) yields both directions.
\end{proof}

\begin{proposition}\label{bro:separable-range}
If $\DSeq(E)$ holds and $F$ is a Banach space for which $F^\omega$ exists, then all bounded linear operators $E \to F$ with separable range closure form a set in $\B$; in particular, $\mathcal K(E,F)$ and $\mathcal N(E,F)$ are sets.
\end{proposition}
\begin{proof}
Use codes $((g_n),(y_m),(a_{nj}))\in(E^*)^\omega\times F^\omega\times\R^{\omega\times\omega}$. Enumerate the rational span of $(y_m)$ by finite rational words as $(v_j)$, and let $Y$ be its closure. Require each row $(a_{nj})_j$ to define a functional $\rho_n$ of norm at most one on $Y$ by $\rho_n(v_j)=a_{nj}$, with $\sup_n\abs{\rho_n(y)}=\norm y$ for all $y\in Y$. As in Theorem~\ref{bro:operator-sequences}, require the evaluations $\rho_n(Tx)=g_n(x)$ to define a bounded map $T:E\to Y$. This map is unique. Finally require that for each $j,k$ some $x\in E$ satisfies $\norm{Tx-v_j}<2^{-k}$. Then $\overline{T(E)}=Y$. All these conditions are predicates on the displayed set of codes. Conversely, take a dense sequence in the range closure of a given operator and use Lemma~\ref{bro:separable-functionals}(i) there. For the zero operator take zero rows. Replacement on the valid codes now gives exactly the asserted set.

For a compact operator, countable choice supplies finite tuples in $T(B_E)$ forming $2^{-k}$-nets for all $k$. Their union has rational span dense in $\overline{T(E)}$. For a nuclear operator, the vectors of a nuclear representation span a separable closed space containing $\overline{T(E)}$. This subspace too is separable: from each member of a countable metric base that meets it, choose one point of the intersection by countable choice. Separation therefore gives both operator ideals.
\end{proof}

\begin{corollary}\label{bro:hilbert-target-collections}
For any infinite subset $I \subseteq \R$ and any normed space $E$, $\DSeq(E)$ is equivalent over $\B$ to sethood of $\mathcal K(E,\ell^2(I))$, of $\mathcal N(E,\ell^2(I))$, and of the separable-range bounded operators $E \to \ell^2(I)$.
\end{corollary}
\begin{proof}
By Proposition~\ref{fnd:real-spaces}, $\ell^2(I) \hookrightarrow \R$, so $\ell^2(I)^\omega$ exists in $\B$ and Proposition~\ref{bro:separable-range} gives the forward implications; conversely, choosing distinct $(i_n)_{n\in\N}$ in $I$ by $\DC$ provides the biorthogonal coordinate system $(e_{i_n},\delta_{i_n})$ inside a separable closed subspace of $\ell^2(I)$ for the nuclear decoding of Theorem~\ref{bro:operator-sequences}.
\end{proof}

\subsection{Exact collection criterion for a separable source}

\begin{theorem}[Operator collection from a separable source]\label{bro:separable-source}
Let $E$ be an infinite-dimensional separable normed space and $F$ any Banach space (without assuming any separating functionals on $F$). Over $\B$, the following are equivalent:
\begin{enumerate}
\item the countable power $F^\omega$ exists as a set;
\item $\mathcal L(E,F)$ is a set;
\item $\mathcal K(E,F)$ is a set;
\item $\mathcal N(E,F)$ is a set;
\item the operator-norm limits of finite-rank operators $E \to F$ form a set.
\end{enumerate}
Each of (ii)--(v) may be replaced by its closed operator-norm unit ball.
\end{theorem}
\begin{proof}
Assume (i), and fix an enumeration $(d_n)_{n\in\N}$ of $\spanq$ of a dense sequence in $E$. Separating from $F^\omega$ those sequences $(z_n)_{n\in\N}$ preserving all finite $\Q$-linear relations among $(d_n)$ and satisfying $\norm{z_n}_F \leq M\norm{d_n}_E$ for some $M \in \N_{>0}$ defines bounded $\Q$-linear maps on $\{d_n\}$, each extending uniquely by completeness of $F$ (via least indices $n_k$ with $\norm{x - d_{n_k}}_E < 2^{-k}$) to a bounded $\R$-linear operator $T : E \to F$ with $Td_n = z_n$. Replacement forms $\mathcal L(E,F)$. Within this set, Separation gives the compact operators, the nuclear operators, the norm closure of the finite-rank operators, and the respective unit balls.

Conversely, Lemma~\ref{bro:separable-functionals} supplies a biorthogonal sequence $(x_n,\sigma_n)_{n\in\N}$ in $E \times E^*$ with $\norm{x_n}_E = 1$ and $\sigma_n(x_m) = \delta_{nm}$. Any individual sequence $(y_n)_{n\in\N}$ in $F$ encodes into
\[
  v_n = \frac{y_n}{1 + \norm{y_n}_F}, \qquad
  Tx = \sum_{n=0}^\infty 2^{-n-1} \frac{\sigma_n(x)}{1 + \norm{\sigma_n}_{E^*}}\,v_n \qquad (x \in E),
\]
which belongs to the unit ball of $\mathcal N(E,F)$, is an operator-norm limit of finite-rank partial sums (hence compact), and satisfies $v_m = 2^{m+1}(1 + \norm{\sigma_m})Tx_m$ and $y_m = v_m/(1 - \norm{v_m}_F)$. Separating $\{T \in \mathcal C : \forall m \in \N,\ \norm{2^{m+1}(1 + \norm{\sigma_m})Tx_m}_F < 1\}$ from any assumed operator set $\mathcal C$ and decoding via Replacement over $\N$ and $\mathcal C$ produces $F^\omega$ (covering $F = \{0\}$ trivially as well).
\end{proof}

\subsection{Weak\texorpdfstring{$^*$}{*} continuous dual operators and the adjoint obstruction}
\label{adj:subsection}

By Corollary~\ref{bro:linfty-operator-classification}, $\Dual(X)$ ($X = \ell^\infty(\N)$) already implies that the full operator algebra $\mathcal L(X)$ is a set, and Replacement sends each $T \in \mathcal L(X)$ to its dual operator $T^* : X^* \to X^*$. The action on the coordinate evaluations determines which of the band projections in Sections~\ref{an:singular-section} and~\ref{band:section} occur as adjoints.

\begin{proposition}[Weak$^*$ continuous operators on $\ell^\infty(\N)^*$]\label{adj:classification}
Assume $\Dual(X)$ for $X = \ell^\infty(\N)$, and put $D = X^*$. Every bounded weak$^*$ continuous linear operator $P : D \to D$ admits a unique preadjoint $T \in \mathcal L(X)$ such that $P = T^*$ and $\norm{P} = \norm{T}$; consequently, all bounded weak$^*$ continuous endomorphisms of $D$ form a set in $\B$. Moreover, the weak$^*$ continuous band projections on $D$ are precisely
\[
  P_A \varphi = \varphi \circ M_{\ind_A} \qquad (A \subseteq \N),
\]
forming a set parametrized bijectively by $\mathcal P(\N)$.
\end{proposition}
\begin{proof}
Let $P : D \to D$ be bounded and weak$^*$ continuous. For each fixed $x \in X$, weak$^*$ continuity of $\varphi \mapsto (P\varphi)(x)$ at $0$ yields $y_1,\dots,y_m \in X$ such that $(P\varphi)(x) = 0$ whenever $\varphi(y_1) = \dots = \varphi(y_m) = 0$, so $\varphi \mapsto (P\varphi)(x)$ factors linearly through $\{(\varphi(y_j))_{j=1}^m : \varphi \in D\} \subseteq \R^m$, yielding $y = \sum_{j=1}^m a_j y_j \in X$ with $(P\varphi)(x) = \varphi(y)$ for all $\varphi \in D$. Point separation by $(\delta_n)_{n\in\N}$ makes $y$ unique, so Replacement over $X$ defines $Tx = y$ with $\norm{Tx}_\infty = \sup_n \abs{(P\delta_n)(x)} \leq \norm{P}\norm{x}_\infty$, giving $P = T^*$ and $\norm{P} = \norm{T}$. Thus $\{T^* : T \in \mathcal L(X)\}$ is a set by Corollary~\ref{bro:linfty-operator-classification}.

If $P = T^*$ is a band projection ($0 \leq P \leq \id_D$, $P^2 = P$), atomic order minimality of each $\delta_n$ forces $P\delta_n = t_n \delta_n$ with $t_n \in \{0,1\}$. Setting $A = \{n \in \N : t_n = 1\} \in \mathcal P(\N)$ gives $(Tx)_n = (P\delta_n)(x) = \ind_A(n)x_n$, so $T = M_{\ind_A}$ and $P = P_A$; conversely, each $P_A = M_{\ind_A}^*$ and $P_{\N\setminus A}$ are complementary positive weak$^*$ continuous projections, hence band projections.
\end{proof}

\begin{corollary}\label{adj:singular-obstruction}
Under $\B + \Dual(X) + \BL$, the singular band projection $\Pi_{\mathrm{s}} : X^* \to \mathcal S$ is neither weak$^*$ continuous nor the adjoint of any operator in $\mathcal L(X)$. More generally, for any free state $\lambda$, the band projection $P_\lambda : X^* \to \Gamma_\lambda$ of Theorem~\ref{band:projection} is weak$^*$ continuous if and only if $\Gamma_\lambda = X^*$.
\end{corollary}
\begin{proof}
Since $\Pi_{\mathrm{s}}(\delta_n) = 0$ for all $n \in \N$, weak$^*$ continuity would force $\Pi_{\mathrm{s}} = P_\varnothing = 0$ by Proposition~\ref{adj:classification}, contradicting $\Pi_{\mathrm{s}}(L) = L \neq 0$ for $L \in \mathcal L$. Similarly, $P_\lambda(\delta_n) = \delta_n$ for all $n \in \N$ forces any weak$^*$ continuous $P_\lambda$ to equal $P_\N = \id_{X^*}$.
\end{proof}

\section{Compact operators and Schatten--von Neumann duality on \texorpdfstring{$\ell^2(\R)$}{l2(R)}}
\label{bro:compact-hilbert-section}

Let $H=\ell^2(\R)$, which exists in $\B$ and injects into $\R$ by Proposition~\ref{fnd:real-spaces}. A compact operator on $H$ has only finitely many coordinate columns of norm exceeding any fixed positive threshold. This gives real codes for compact operators and hence for the Schatten classes. For general bounded operators, coordinate projections recover every subset of $\R$.

\subsection{Real-coded compact operators and the Hilbert operator dichotomy}

\begin{lemma}\label{bro:compact-columns}
Let $I$ be a set for which $\ell^2(I)$ exists, let $F$ be a Banach space, and let $T : \ell^2(I) \to F$ be a compact linear operator. Then $\{i \in I : \norm{Te_i}_F \geq \varepsilon\}$ is finite for every $\varepsilon > 0$.
\end{lemma}
\begin{proof}
If the set were infinite, $\DC$ would extract distinct indices $(i_n)_{n\in\N}$ in it, and total boundedness of $T(B_{\ell^2(I)})$ with completeness of $F$ would yield a subsequence (relabeled $(i_n)$) with $Te_{i_n} \to y \in F$, $\norm{y}_F \geq \varepsilon$. Then the Ces\`aro means $N^{-1}\sum_{n<N} Te_{i_n}$ would converge to $y \neq 0$, contradicting
\[
  \norm[\bigg]{\frac{1}{N}\sum_{n<N} Te_{i_n}}_F \leq \norm{T} \norm[\bigg]{\frac{1}{N}\sum_{n<N} e_{i_n}}_2 = \frac{\norm{T}}{\sqrt{N}} \longrightarrow 0. \qedhere
\]
\end{proof}

\begin{theorem}\label{bro:compact-real-coded}
Let $I \subseteq \R$, and let $F$ be a Banach space equipped with an injection $F \hookrightarrow \R$. In $\B$, the full space $\mathcal K(\ell^2(I),F)$ exists as a set, admits an explicit injection into $\R$, and is a Banach space in the operator norm.
\end{theorem}
\begin{proof}
Consider families $a : I \to F$ such that $F_n(a) = \{i \in I : \norm{a_i}_F \geq (n+1)^{-1}\}$ is finite for every $n \in \N$. Ordering each $F_n(a)$ in strictly increasing real order and recording $(i, \text{code}(a_i))$ produces a canonical real code determining $a$ uniquely (with $a_i = 0$ outside $\bigcup_n F_n(a)$), so Separation on $\R$ and Replacement collect all such families together with an injection into $\R$.

Select by Separation those families $a$ admitting $M \in \N_{>0}$ such that $\norm{\sum_{i\in A} c_i a_i}_F \leq M\bigl(\sum_{i\in A} \abs{c_i}^2\bigr)^{1/2}$ for all finite $A \subseteq I$ and $c_i \in \R$. Each selected family extends uniquely from $c_{00}(I)$ (via canonical finite threshold truncations of each $x \in \ell^2(I)$ and completeness of $F$) to a bounded operator $T : \ell^2(I) \to F$ with $Te_i = a_i$. By Lemma~\ref{bro:compact-columns}, every compact operator arises in this set; since total boundedness of $T(B_{\ell^2(I)})$ is first-order (witnessed by finite nets in $F^{<\omega}$), Separation extracts $\mathcal K(\ell^2(I),F)$, inheriting the injection into $\R$. Sums and scalar multiples preserve total boundedness. An operator-norm Cauchy sequence $(T_j)$ converges pointwise to a bounded operator $T$ by completeness of $F$, and the uniform Cauchy estimate on the unit ball gives $\norm{T_j-T}\to0$. A finite $\varepsilon/2$-net for $T_j(B_{\ell^2(I)})$ covers $T(B_{\ell^2(I)})$ by $\varepsilon$-balls as soon as $\norm{T_j-T}<\varepsilon/2$. Thus $T$ is compact.
\end{proof}

\begin{corollary}[Operator and subspace dichotomy on $\ell^2(\R)$]\label{bro:hilbert-operator-dichotomy}
Put $H = \ell^2(\R)$. In $\B$, $\mathcal K(H)$, the compact self-adjoint operators on $H$, and $\mathcal N(H)$ are sets admitting injections into $\R$. The following conditions on all bounded operators and closed subspaces are equivalent over $\B$.
\begin{enumerate}
\item $\Pow(\R)$;
\item $\mathcal L(H)$ is a set;
\item all bounded self-adjoint operators on $H$ form a set;
\item all orthogonal operators (surjective linear isometries) on $H$ form a set;
\item all orthogonal projections on $H$ form a set;
\item all closed linear subspaces of $H$ form a set.
\end{enumerate}
\end{corollary}
\begin{proof}
Theorem~\ref{bro:compact-real-coded} furnishes $\mathcal K(H) \hookrightarrow \R$, and Separation extracts compact self-adjoint and nuclear operators (every nuclear operator is compact by finite-rank series truncation). Under $\Pow(\R)$, $H \hookrightarrow \R$ supplies $\mathcal P(H)$ and $\mathcal P(H \times H)$, giving (ii)--(vi) by Separation. Conversely, each individual $A \subseteq \R$ defines the coordinate orthogonal projection $(P_A x)_r = \ind_A(r)x_r$, the orthogonal involution $V_A = 2P_A - \id_H$, and the closed subspace $H_A = \{x \in H : \supp(x) \subseteq A\}$; separating operators with $Te_r \in \{0,e_r\}$ (or $Te_r \in \{e_r,-e_r\}$) and decoding $\{r \in \R : Te_r = e_r\}$, or mapping $Y \mapsto \{r \in \R : e_r \in Y\}$, recovers $\mathcal P(\R)$ from any of (ii)--(vi).
\end{proof}

\subsection{Singular-value decompositions and Schatten classes}

Individual compact operators between arbitrary Hilbert spaces admit spectral and singular-value decompositions in $\B$ without choosing an orthonormal basis of the ambient space.

\begin{proposition}[Individual singular-value decomposition]\label{bro:compact-svd}
In $\B$, every compact operator $T : H \to K$ between given Hilbert spaces admits a finite or countable singular-value decomposition
\[
  Tx = \sum_n s_n \langle x, u_n\rangle v_n \qquad (x \in H),
\]
with orthonormal sequences (or finite tuples) $(u_n)$ in $H$ and $(v_n)$ in $K$, nonincreasing positive singular values $s_n$ (satisfying $s_n \to 0$ when infinite), and partial sums converging to $T$ in operator norm.
\end{proposition}
\begin{proof}
For any nonzero positive self-adjoint compact operator $A : H \to H$ with $\lambda = \norm{A} > 0$, Cauchy--Schwarz for the positive form $\langle Ax,y\rangle$ yields $\norm{Ax}^2 \leq \lambda\langle Ax,x\rangle$ and $\lambda = \sup_{\norm{x}=1} \langle Ax,x\rangle$. Countable choice on the unit sphere supplies $x_j$ with $\langle Ax_j,x_j\rangle\to\lambda$. This gives $\norm{(A - \lambda\id_H)x_j}^2 \leq \lambda(\lambda - \langle Ax_j,x_j\rangle) \to 0$; compactness of $A$ extracts a convergent subsequence of $(Ax_j)$ and hence of $(x_j)$, whose unit limit $u$ satisfies $Au = \lambda u$.

Form $A=T^*T$ by Theorem~\ref{bro:hilbert-core}(iv). The valid finite tuples of successive unit eigenvectors form a subset of $H^{<\omega}$. After a tuple $(u_j)_{j<n}$, the subspace $W_n=\{u_j:j<n\}^\perp$ is invariant under $A$. If $A|_{W_n}$ is nonzero, adjoin a unit eigenvector with eigenvalue $\lambda_n=\norm{A|_{W_n}}$ by the preceding argument. At a zero restriction allow the tuple to repeat. This relation is serial, and $\DC$ gives either a terminal tuple or an infinite orthonormal sequence. In the infinite case $\lambda_n\downarrow0$, since the vectors $Au_n=\lambda_n u_n$ would otherwise contradict total boundedness of $A(B_H)$. Set $s_n=\sqrt{\lambda_n}$ and $v_n=Tu_n/s_n$ for the positive eigenvalues. The $v_n$ are orthonormal, and
\[
  \Bigl\|T-\sum_{j<n}s_j\langle\,\cdot\,,u_j\rangle v_j\Bigr\|
    =\norm{T|_{W_n}}=\sqrt{\norm{A|_{W_n}}}.
\]
The error vanishes at a terminal tuple and tends to zero in the infinite case.
\end{proof}

\begin{corollary}\label{bro:schatten}
For any $I, J \subseteq \R$ and any real $p > 0$, the full Schatten--von Neumann class $\mathcal S_p(\ell^2(I),\ell^2(J))$ exists as a set in $\B$ and injects into $\R$. Moreover, $\mathcal N(\ell^2(I),\ell^2(J)) = \mathcal S_1(\ell^2(I),\ell^2(J))$.
\end{corollary}
\begin{proof}
If either space is zero, both assertions are immediate. Assume both are nonzero. By Theorems~\ref{bro:hilbert-core}(iii) and~\ref{bro:finite-rank}, $\mathcal F(\ell^2(I),\ell^2(J))$ is a set in $\B$, so for each $T \in \mathcal K(\ell^2(I),\ell^2(J))$ and $n \geq 1$ the approximation number
\[
  a_n(T) = \inf\bigl\{\norm{T - S} : S \in \mathcal F(\ell^2(I),\ell^2(J)),\ \operatorname{rank}(S) < n\bigr\}
\]
is a well-defined real. Index the positive singular values from $1$. In sums involving singular vectors, use only the indices of positive singular values. By Proposition~\ref{bro:compact-svd}, $a_n(T) = s_n(T)$ (with $0$ beyond $\operatorname{rank}(T)$): truncating at $n-1$ gives $a_n(T) \leq s_n$, and if $s_n>0$, any $S$ of rank $<n$ has a unit vector $x\in\ker S\cap\spanr\{u_1,\dots,u_n\}$. Orthogonality of the $v_j$ gives $\norm{T-S}\geq\norm{Tx}\geq s_n$. If $s_n=0$, the reverse inequality is automatic. Hence $\sum_{n\geq 1} a_n(T)^p < \infty$ is a first-order property, allowing Separation on $\mathcal K(\ell^2(I),\ell^2(J))$ (Theorem~\ref{bro:compact-real-coded}) to form $\mathcal S_p(\ell^2(I),\ell^2(J)) \hookrightarrow \R$.

Finally, $\sum_n s_n < \infty$ immediately exhibits the SVD of $T$ as nuclear; conversely, if $Tx = \sum_j \langle x,z_j\rangle y_j$ with $\sum_j \norm{z_j}\norm{y_j} < \infty$, interchanging sums and applying Cauchy--Schwarz and Bessel's inequality gives
\[
  \sum_{n<m} s_n = \sum_j \sum_{n<m} \langle u_n, z_j\rangle \langle y_j, v_n\rangle \leq \sum_j \norm{z_j}\norm{y_j}
\]
for every $m$, so $T \in \mathcal S_1$.
\end{proof}

\subsection{Trace duality and the intermediate Schatten classes}

Write $H = \ell^2(\R)$, $\mathcal K(H) = \mathcal K(H,H)$, and $\mathcal S_p(H) = \mathcal S_p(H,H)$, and denote rank-one operators by $(x \otimes y)(z) = \langle z,y\rangle x$; cf.\ Thiel~\cite[\S3.1]{Thiel2018} for the classical $\mathsf{ZFC}$ trace dualities.

\begin{theorem}[Trace-class duality and bidual of $\mathcal K(\ell^2(\R))$]\label{bro:trace-duality}
Let $H = \ell^2(\R)$ and equip $\mathcal S_1(H)$ with the trace norm $\norm{A}_1 = \sum_{n\geq 1} a_n(A)$. In $\B$, $\mathcal S_1(H)$ is a Banach space and $\Dual(\mathcal K(H))$ holds with the canonical isometric identification
\[
  \mathcal K(H)^* \cong \mathcal S_1(H), \qquad f_A(T) = \Tr(A^* T).
\]
Furthermore, every individual bounded linear functional on $\mathcal S_1(H)$ is uniquely represented as $T \mapsto \Tr(A^* T)$ by an individual bounded operator $A : H \to H$ of equal norm. Consequently, without any Hahn--Banach hypothesis,
\[
  \Iter_2(\mathcal K(H)) \longleftrightarrow \Dual(\mathcal S_1(H)) \longleftrightarrow \mathcal L(H) \text{ is a set} \longleftrightarrow \Pow(\R).
\]
\end{theorem}
\begin{proof}
For a nuclear representation $C=\sum_n x_n\otimes y_n$, let $C_m=\sum_{n<m}x_n\otimes y_n$. Bessel's inequality and Cauchy--Schwarz give, for every finite $F\subseteq\R$,
\[
  \sum_{r\in F}\abs{\langle (C-C_m)e_r,e_r\rangle}
  \leq \sum_{n\ge m}\norm{x_n}\norm{y_n}.
\]
At $m=0$ the diagonal is thus in $\ell^1(\R)$. For $C_m$ its sum is $\sum_{n<m}\langle x_n,y_n\rangle$, by the coordinate inner product. The uniform tail bound gives $\Tr(C)=\sum_{r\in\R}\langle Ce_r,e_r\rangle=\sum_n\langle x_n,y_n\rangle$, independent of the representation. Using individual SVDs (Proposition~\ref{bro:compact-svd}), composition of an element of $\mathcal S_1(H)$ with any individual bounded operator on $H$ is nuclear, satisfying $\abs{\Tr(A^*T)} \leq \norm{A}_1 \norm{T}$ ($A \in \mathcal S_1(H)$) and $\abs{\Tr(A^*T)} \leq \norm{A}\norm{T}_1$ ($T \in \mathcal S_1(H)$), with $\Tr(A^*(x \otimes y)) = \langle Ay,x\rangle$.

Given an individual $f \in \mathcal K(H)^*$, Riesz representation on $x \mapsto f(x \otimes y)$ and Replacement over $H$ construct an individual bounded operator $A : H \to H$ with $f(x \otimes y) = \langle Ay,x\rangle$ and $\norm{A} \leq \norm{f}$. Fix a finite $F\subseteq\R$ with coordinate projection $P_F$. For this $F$, a finite-dimensional SVD $AP_F = \sum_{j=1}^m t_j (v_j \otimes u_j)$ ($t_j > 0$, $u_j \in P_F H$) and partial isometry $Q_F = \sum_{j=1}^m v_j \otimes u_j \in B_{\mathcal K(H)}$ yield
\[
  \sum_{r\in F} \norm{Ae_r}^2 = \sum_{j=1}^m t_j^2 \leq \biggl(\sum_{j=1}^m t_j\biggr)^2 = f(Q_F)^2 \leq \norm{f}^2.
\]
Hence $(\norm{Ae_r}^2)_{r\in\R} \in \ell^1(\R)$, so the finite threshold sets $F_n = \{r \in \R : \norm{Ae_r}^2 \geq (n+1)^{-1}\}$ satisfy $\norm{A(\id_H - P_{F_n})} \leq \bigl(\sum_{r\notin F_n} \norm{Ae_r}^2\bigr)^{1/2} \to 0$, proving that $A \in \mathcal K(H)$. Taking the SVD $A = \sum_j s_j (v_j \otimes u_j)$ and testing $f$ on $Q_m = \sum_{j<m} v_j \otimes u_j$ gives $\sum_{j<m} s_j = f(Q_m) \leq \norm{f}$ for all $m$, so $A \in \mathcal S_1(H)$ with $\norm{A}_1 \leq \norm{f}$. Finite-rank density in $\mathcal K(H)$ forces $f = f_A$ uniquely with $\norm{f_A} = \norm{A}_1$; Replacement over $\mathcal S_1(H)$ forms $\mathcal K(H)^* \cong \mathcal S_1(H)$, and Lemma~\ref{fnd:unit-dual} transfers the Banach-space structure to $(\mathcal S_1(H),\norm{\,\cdot\,}_1)$.

Similarly, any individual $g \in \mathcal S_1(H)^*$ determines via $g(x \otimes y) = \langle Ay,x\rangle$ ($\norm{x \otimes y}_1 = \norm{x}\norm{y}$) a unique bounded operator $A : H \to H$ with $\norm{A} = \norm{g}$ and $g(T) = \Tr(A^*T)$ (by trace-norm density of SVD truncations in $\mathcal S_1(H)$). Thus Replacement equates $\Dual(\mathcal S_1(H))$ with sethood of $\mathcal L(H)$, which is equivalent to $\Pow(\R)$ by Corollary~\ref{bro:hilbert-operator-dichotomy}.
\end{proof}

\begin{theorem}[Intermediate Schatten--von Neumann dualities]\label{bro:schatten-duality}
Let $H = \ell^2(\R)$, $1 < p < \infty$, and $q = p/(p-1)$. In $\B$, $\mathcal S_p(H)$ equipped with $\norm{T}_p = \bigl(\sum_{n\geq 1} a_n(T)^p\bigr)^{1/p}$ is a reflexive Banach space whose full dual exists and is canonically isometric to $\mathcal S_q(H)$ via $f_A(T) = \Tr(A^*T)$; in particular, $\Iter_n(\mathcal S_p(H))$ holds in $\B$ for every $n \in \N$.
\end{theorem}
\begin{proof}
We first prove Schatten--H\"older:
\begin{equation}\label{bro:schatten-holder}
  \norm{A^* T}_1 \leq \norm{A}_q \norm{T}_p \qquad (A \in \mathcal S_q(H),\ T \in \mathcal S_p(H)).
\end{equation}
Suppose $q \geq 2$. Given any orthonormal sequence $(w_j)$ and SVD $A = \sum_i a_i (v_i \otimes u_i)$, Bessel's inequality gives $\sum_i \abs{\langle w_j,v_i\rangle}^2 \leq 1$ for each $j$, so convexity of $t \mapsto t^{q/2}$ (assigning the remaining weight $1 - \sum_i \abs{\langle w_j,v_i\rangle}^2$ to $t = 0$) followed by Bessel's inequality over $j$ yields
\[
  \sum_j \norm{A^* w_j}^q
  = \sum_j \biggl(\sum_i a_i^2 \abs{\langle w_j,v_i\rangle}^2\biggr)^{q/2}
  \leq \sum_j \sum_i a_i^q \abs{\langle w_j,v_i\rangle}^2
  \leq \sum_i a_i^q = \norm{A}_q^q.
\]
Writing the SVD $T = \sum_j t_j (w_j \otimes z_j)$, scalar H\"older gives $\sum_j t_j \norm{A^* w_j} \leq \norm{T}_p \norm{A}_q$, so the nuclear representation $A^* T = \sum_j t_j (A^* w_j) \otimes z_j$ satisfies~\eqref{bro:schatten-holder} by Corollary~\ref{bro:schatten}; when $q < 2$, $p > 2$ and applying the argument to $T^* A$ gives $\norm{A^* T}_1 = \norm{T^* A}_1 \leq \norm{T}_p \norm{A}_q$.

Separation on $\mathcal F(H)$ forms $\mathcal D_q = \{B \in \mathcal F(H) : \norm{B}_q \leq 1\}$. By~\eqref{bro:schatten-holder} and finite-dimensional scalar $\ell^p$--$\ell^q$ duality tested against the SVD of any $T \in \mathcal K(H)$,
\begin{equation}\label{bro:schatten-tests}
  \bigl(\forall B \in \mathcal D_q,\ \abs{\Tr(B^* T)} \leq C\bigr)
  \quad\Longleftrightarrow\quad
  T \in \mathcal S_p(H) \text{ and } \norm{T}_p \leq C.
\end{equation}
Criterion~\eqref{bro:schatten-tests} gives linearity and the triangle inequality on $\mathcal S_p(H)$. Suppose $(T_n)$ is Cauchy in $\norm{\,\cdot\,}_p$. Since $\norm{T_n-T_m}\leq\norm{T_n-T_m}_p$, the sequence has an operator-norm limit $T\in\mathcal K(H)$. Fix $\varepsilon>0$ and choose $N$ with $\norm{T_n-T_m}_p\leq\varepsilon$ for $n,m\geq N$. For each finite-rank $B\in\mathcal D_q$, the functional $S\mapsto\Tr(B^*S)$ is operator-norm continuous. Letting $m\to\infty$ gives $\abs{\Tr(B^*(T_n-T))}\leq\varepsilon$ for every such $B$. Applying~\eqref{bro:schatten-tests} to $T_n-T$ shows that $T\in\mathcal S_p(H)$ and $\norm{T_n-T}_p\leq\varepsilon$ for $n\geq N$. Finally, the rank-$m$ truncations of an individual singular-value expansion converge in $p$-norm because their errors have $p$th powers $\sum_{j>m}s_j^p$.

Now let $f \in \mathcal S_p(H)^*$ be individually given, and construct $A : H \to H$ via $f(x \otimes y) = \langle Ay,x\rangle$ ($\norm{A} \leq \norm{f}$). Put $\delta=\inf_{S\in\mathcal F(H)}\norm{A-S}$. If $\delta=0$, the unit-ball image of a finite-rank approximant within $\varepsilon/2$ has a finite $\varepsilon/2$-net, giving a finite $\varepsilon$-net for $A(B_H)$. Thus noncompactness would imply $\delta>0$. In that case let $W_n=\spanr\{u_j,A^*v_j:j<n\}$. Since $AP_{W_n}$ has finite rank, $\norm{A|_{W_n^\perp}}=\norm{A-AP_{W_n}}\geq\delta$. Recursively choosing unit vectors $u_n\in W_n^\perp$ with $\norm{Au_n}>\delta/2$ by $\DC$ and setting $v_n = Au_n / \norm{Au_n}$ produces orthonormal sequences $(u_n),(v_n)$ such that $Q_m = \sum_{j<m} v_j \otimes u_j$ satisfies
\[
  \frac{m\delta}{2} < \sum_{j<m} \norm{Au_j} = f(Q_m) \leq \norm{f}\norm{Q_m}_p = \norm{f} m^{1/p},
\]
contradicting $p > 1$ for large $m$. Thus $A$ is compact. If $A=\sum_j a_j(v_j\otimes u_j)$, then for each finite scalar sequence $(b_j)$ the functional $f$ takes the value $\sum_j a_jb_j$ on $\sum_j b_j(v_j\otimes u_j)$, whose $p$-norm is $\norm{b}_p$. Finite-dimensional duality gives $\norm{A}_q\leq\norm{f}$. The two functionals $f$ and $f_A$ agree on rank-one operators and hence on $\mathcal S_p(H)$ by density. Inequality~\eqref{bro:schatten-holder} gives the reverse norm bound, and the rank-one tests determine $A$ uniquely. Replacement over $\mathcal S_q(H)$ forms $\mathcal S_p(H)^* \cong \mathcal S_q(H)$, and $\Tr(A^* T) = \Tr(T^* A)$ over $\R$ identifies the canonical bidual embedding with $\id_{\mathcal S_p(H)}$.
\end{proof}

\subsection{Weak\texorpdfstring{$^*$}{*} compactness of nonseparable dual balls}
\label{spc:subsection}

The weak compactness of Hilbert balls from Corollary~\ref{uc:hilbert} yields weak$^*$ compactness for the dual balls of $c_0(\R)$ and $\mathcal K(\ell^2(\R))$. For the dual ball of the trace class, diagonal operators give a different criterion.

\begin{theorem}\label{spc:dual-balls}
In $\B$, without $\Pow(\R)$ or $\HB$, the full unit dual balls of $c_0(\R)$ and $\mathcal K(\ell^2(\R))$---canonically identified with $B_{\ell^1(\R)}$ and $B_{\mathcal S_1(\ell^2(\R))}$---exist and are basically weak$^*$ compact.
\end{theorem}
\begin{proof}
Put $H = \ell^2(\R)$; $B_H$ is weakly compact in $\B$ by Corollary~\ref{uc:hilbert}. Separation on $B_H$ forms the weakly closed subset
\[
  C_1 = \biggl\{a \in B_H : \forall F \in [\R]^{<\omega},\ \sum_{r\in F} \abs{a_r} \leq 1\biggr\} = B_{\ell^1(\R)},
\]
which is therefore weakly compact. For each $x \in c_0(\R)$, finite threshold truncations $x^{(n)} \in c_{00}(\R)$ define weakly continuous pairings $a \mapsto \sum_{r\in\R} a_r x_r^{(n)}$ converging uniformly on $C_1$ to $\sum_{r\in\R} a_r x_r$, so the identification $C_1 \to B_{c_0(\R)^*}$ is weak-to-weak$^*$ continuous and surjective, proving weak$^*$ compactness of $B_{c_0(\R)^*}$.

Similarly, $G = \ell^2(\R \times \R)$ exists in $\B$ with $B_G$ weakly compact. For $c=(c_{rs})\in G$, retain the finitely many entries with $\abs{c_{rs}}\geq1/(n+1)$ to obtain $c^{(n)}$. Cauchy--Schwarz bounds the operator norm of each finite matrix by its $G$-norm. Since $c^{(n)}\to c$ in $G$, the associated finite-rank operators converge in operator norm to a compact $A_c$ with matrix $c$ and $\norm{A_c}\leq\norm c_G$. Using the existing set $\mathcal Q = \{Q \in \mathcal F(H) : \norm{Q} \leq 1\}$ and associating to each $Q \in \mathcal Q$ its matrix $q_Q \in G$, $\langle c, q_Q\rangle_G = \Tr(A_c^* Q)$ holds, and Separation forms the weakly closed---hence weakly compact---subset
\[
  C_{\mathrm{tr}} = \bigl\{c \in B_G : \forall Q \in \mathcal Q,\ \abs{\langle c, q_Q\rangle_G} \leq 1\bigr\}.
\]
The map $c\mapsto A_c$ identifies $C_{\mathrm{tr}}$ with $B_{\mathcal S_1(H)}$. By Theorem~\ref{bro:trace-duality}, the trace bound against finite-rank contractions holds for every member of this ball. Moreover, each $A\in B_{\mathcal S_1(H)}$ has a square-summable matrix of norm $\norm{A}_2\leq\norm{A}_1$, as follows by summing the squares in its singular-value expansion. Conversely, for $c\in C_{\mathrm{tr}}$, test against the partial isometries of a singular-value expansion of $A_c$. Every partial sum of the singular values is then at most $1$. For each $T\in\mathcal K(H)$ take finite-rank $T_n$ converging to $T$ in operator norm. The weakly continuous maps $c\mapsto\Tr(A_c^*T_n)$ converge uniformly on $C_{\mathrm{tr}}$ to $c\mapsto\Tr(A_c^*T)$, since $\norm{A_c}_1\leq1$. Thus $c\mapsto f_{A_c}$ is a continuous surjection from the weakly compact set $C_{\mathrm{tr}}$ onto $B_{\mathcal K(H)^*}$.
\end{proof}

\begin{theorem}\label{spc:trace-endpoint}
Let $H=\ell^2(\R)$. Over $\B$, the assertion that the unit ball of $\mathcal S_1(H)^*$ exists as a set and is basically weak$^*$ compact is equivalent to $\Pow(\R)\wedge\BPI$.
\end{theorem}
\begin{proof}
Assume $B_{\mathcal S_1(H)^*}$ exists and is basically weak$^*$ compact. Lemma~\ref{fnd:unit-dual} gives the full dual as a set. Theorem~\ref{bro:trace-duality} then yields $\Pow(\R)$ and identifies $B_{\mathcal S_1(H)^*}$ with $B_{\mathcal L(H)}$. Diagonal operators form a weak$^*$ closed subset of $B_{\mathcal L(H)}$ (cut out by $\Tr(A^*(e_r \otimes e_s)) = 0$ for $r \neq s$) mapping continuously onto $[-1,1]^\R$, whose closed subset $\{-1,1\}^\R \cong 2^\R$ is therefore compact, giving $\BPI$ by Lemma~\ref{an:cantor-compactness}.

Conversely, $\mathcal S_1(H)$ injects into $\R$ by Corollary~\ref{bro:schatten}. Apply the cube argument in the proof of Theorem~\ref{an:compactness} to $Z=\mathcal S_1(H)$ with its trace norm. Under $\Pow(\R)\wedge\BPI$ it gives the full dual ball as a set and proves its basic weak$^*$ compactness.
\end{proof}

\section{Global operator collection, compact hyperspaces, and analytic-curve coding}
\label{bop:section}

We shall use the following abbreviations for assertions about all Banach spaces $E,F$.
\begin{itemize}
\item $\BCE$: for every Banach space $E$, the countable power $E^\omega$ exists as a set;
\item $\BPow$: for every Banach space $E$, $\Pow(E)$ holds;
\item $\BO$, $\BK$, $\BN$: for every pair of Banach spaces $E,F$, the full class $\mathcal L(E,F)$, $\mathcal K(E,F)$, or $\mathcal N(E,F)$, respectively, is a set.
\end{itemize}

\subsection{Equivalence of global operator principles and separated nets}

\begin{theorem}[Global operator-collection equivalence]\label{bop:global-equivalence}
Over $\B$,
\[
  \BO \longleftrightarrow \BK \longleftrightarrow \BN \longleftrightarrow \BPow \longleftrightarrow (\BD \wedge \BCE).
\]
\end{theorem}
\begin{proof}
First-order Separation gives $\BO \Rightarrow \BK$ and $\BO \Rightarrow \BN$. Under either $\BK$ or $\BN$, taking $F = \R$ (where every bounded functional is compact and has rank at most one, hence is nuclear) yields $\BD$, while fixing $E = \ell^1(\N)$ and varying the Banach target $F$ yields $F^\omega$ by Theorem~\ref{bro:separable-source}, proving $\BD \wedge \BCE$. Next, under $\BD \wedge \BCE$, every Banach carrier $E$ admits $E^\omega$, so Theorem~\ref{coord:BD-powers} yields $\Pow(E \times \omega)$ and hence $\Pow(E)$ (in fact $\Pow^n(E)$ for all $n < \omega$), proving $\BPow$. Finally, under $\BPow$, for any Banach spaces $E$ and $F$ the product $E \times F$ with $\norm{(x,y)} = \max(\norm{x}_E,\norm{y}_F)$ is a Banach space, so $\mathcal P(E \times F)$ exists and Separation extracts all bounded linear operator graphs $\mathcal L(E,F)$, proving $\BO$.
\end{proof}

\begin{remark}\label{bop:local-equivalence}
For any individual nonzero Banach space $E$ with unit vector $u \in E$, the map $E \times \N \to E$ sending $(x,n) \mapsto 3nu + x/(1 + \norm{x})$ is injective because the open unit balls around $3nu$ ($n \in \N$) are pairwise disjoint; hence $\Pow(E)$ already implies sethood of $\mathcal P(E \times \N)$ and therefore of $E^\omega$ in $\B$. Consequently, under $\BD$, $\Pow(E)$ and sethood of $E^\omega$ are equivalent for each individual Banach space $E$.
\end{remark}

A separated net allows sequences of its points to be recovered from convergent series in $E$.

\begin{proposition}[Countable powers from separated nets]\label{bop:separated-net}
In $\B$, let $E$ be a Banach space admitting a nonempty subset $S \subseteq B_E$ and constants $a > 0$, $0 < b < 1$ such that $\norm{s - t} \geq a$ for all distinct $s,t \in S$ and $\inf_{s\in S} \norm{x - s} \leq b$ for every $x \in B_E$. Then $E^\omega$ exists (and under $\BD$, $\Pow(E)$ holds).
\end{proposition}
\begin{proof}
Fix an integer $q > 1 + 2/a$. Each individual sequence $s : \N \to S$ sums in $E$ to $z_s = \sum_{n=0}^\infty q^{-n-1} s(n)$, and if $s,t$ first differ at $m$, $\norm{z_s - z_t} \geq q^{-m-1}(a - 2/(q-1)) > 0$; separating from $E$ those points admitting such a representation and decoding by Replacement forms $S^\omega$. To prove density, fix $b<\rho<1$. For a nonzero residual $v$, choose $s\in S$ within $\rho$ of $v/\norm v$. Subtracting $\norm v\,s$ leaves a residual of norm at most $\rho\norm v$. Iteration gives finite real linear combinations converging to any prescribed $x\in E$. Approximating their finitely many coefficients by rationals shows that $D=\spanq(S)$ is dense in $E$. Flattening sequences of finite words over $S \times \Q$ using $S^\omega \times \Q^\omega \times \N^\omega$ and lifting individual $D$-sequences by countable choice forms $D^\omega$, hence its Cauchy subset $C \subseteq D^\omega$ and $C^\omega$ by flattening double sequences using $\omega\times\omega\cong\omega$. The limit map $L : C \to E$ is surjective by density and $\DC$, so the Replacement image of $C^\omega$ under $(c_n)_{n\in\N} \mapsto (L(c_n))_{n\in\N}$ equals $E^\omega$ by countable choice.
\end{proof}

\begin{corollary}\label{bop:wellordered-dense}
In $\B$, every Banach space $E$ admitting a well-orderable dense subset satisfies sethood of $E^\omega$ (and $\Pow(E)$ under $\BD$).
\end{corollary}
\begin{proof}
Map a well-ordered dense set radially onto a dense subset of $B_E$ by $x\mapsto x/\max(1,\norm x)$. Order its image by least preimages and denote its enumeration by $(z_\xi)_{\xi<\alpha}$. By transfinite recursion on $\alpha$, put $b_\xi=1$ if $\norm{z_\xi-z_\eta}\geq1/4$ for every $\eta<\xi$ with $b_\eta=1$, and put $b_\xi=0$ otherwise. The image of the accepted indices is $1/4$-separated. Every rejected point lies within $1/4$ of an accepted one, and every point of the ball lies within $1/4$ of an enumerated point. Proposition~\ref{bop:separated-net} applies with $b=1/2$.
\end{proof}

\begin{proposition}[Countable powers from unions of separated families]\label{bop:separated-families}
In $\B$, let $E$ be a Banach space, let $I$ be a set for which $I^\omega$ exists, and let $(S_i, a_i)_{i\in I}$ be a set-indexed family with $S_i \subseteq B_E$, $a_i > 0$, and $\norm{s - t} \geq a_i$ for distinct $s,t \in S_i$. Then $S = \bigcup_{i\in I} S_i$ admits $S^\omega$, and if $\spanq(S)$ is dense in $E$, then $E^\omega$ exists.
\end{proposition}
\begin{proof}
Assume $S \neq \varnothing$. For any label sequence $i \in I^\omega$, define positive weights recursively by $w_0 = 1$ and $w_{n+1} = \frac{1}{4} w_n \min(1, a_{i(n)})$. Any sequence $s$ with $s(n) \in S_{i(n)}$ sums to $z = \sum_{n=0}^\infty w_n s(n) \in E$, and if $s,t$ with the same label sequence $i$ first differ at $m$,
\[
  \norm[\bigg]{\sum_{n=0}^\infty w_n s(n) - \sum_{n=0}^\infty w_n t(n)}_E \geq w_m a_{i(m)} - 2\sum_{n>m} w_n \geq \frac{1}{3} w_m a_{i(m)} > 0.
\]
Separating valid pairs $(i,z)$ from $I^\omega \times E$, decoding $s$ uniquely by Replacement, and lifting arbitrary individual sequences in $S$ to a label sequence in $I^\omega$ via countable choice forms $S^\omega$. Density of $\spanq(S)$ then yields $E^\omega$ exactly as in Proposition~\ref{bop:separated-net}.
\end{proof}

\subsection{Countable algebraic self-sums, compact hyperspaces, and dual transfer}

For a Banach space $E$, let $c_{00}(\N,E)$ be the set of finitely supported sequences in $E$, equipped with $\norm{v}_p = \bigl(\sum_{n\in\N} \norm{v(n)}_E^p\bigr)^{1/p}$ ($1 \leq p < \infty$) or $\norm{v}_\infty = \sup_{n\in\N} \norm{v(n)}_E$, and write $\Comp(E)$ for the class of compact subsets of $E$, including $\varnothing$. Compactness of a given $K\subseteq E$ is tested against individual covers from the metric base of rational-radius balls, as in Section~\ref{fnd:framework}. 

\begin{theorem}[Self-sums and compact hyperspaces]\label{bop:selfsum-hyperspace}
For every given Banach space $E$, the following assertions are equivalent over $\B$:
\begin{enumerate}
\item the countable power $E^\omega$ exists as a set;
\item for at least one of the norms $\norm{\,\cdot\,}_p$ ($1 \leq p < \infty$) or $\norm{\,\cdot\,}_\infty$, $c_{00}(\N,E)$ admits a linear isometric embedding into some Banach space;
\item for every one of these norms, $c_{00}(\N,E)$ admits a Banach completion;
\item the full compact hyperspace $\Comp(E)$ exists as a set.
\end{enumerate}
When $E = H$ is a Hilbert space, (i)--(iv) are also equivalent to the existence of a Hilbert completion of $c_{00}(\N,H)$ under its $\ell^2$ inner product.
\end{theorem}
\begin{proof}
Under (i), Separation on $E^\omega$ forms the Bochner sequence spaces $\ell^p(\N,E)$ and $c_0(\N,E)$, which are complete with $c_{00}(\N,E)$ dense by coordinatewise Cauchy limits and finite-sum estimates, giving (i)$\Rightarrow$(iii)$\Rightarrow$(ii) (and yielding a Hilbert completion when $E = H$, $p = 2$).

Assume (ii), let $j : c_{00}(\N,E) \to Y$ be an isometric linear embedding into a Banach space $Y$, and replace $Y$ by $\overline{j[c_{00}(\N,E)]}$. Each coordinate projection $v \mapsto v(n)$ is $1$-Lipschitz and extends uniquely via $\DC$ and completeness of $E$ to a $1$-Lipschitz map $P_n : Y \to E$, formed across $n \in \N$ by Replacement. Any individual sequence $x : \N \to E$ defines $r_n = 2^{-n-1} x(n)/(1 + \norm{x(n)}_E)$, whose finite-support partial sums converge in $Y$ to a limit $y$ satisfying $P_n(y) = r_n$. Defining $D(y)(n) = z_n / (1 - \norm{z_n}_E)$ when $z_n = 2^{n+1} P_n(y)$ satisfies $\norm{z_n}_E < 1$ (and $0$ otherwise), Replacement over $\N$ and $Y$ forms $\{D(y) : y \in Y\} = E^\omega$, proving (ii)$\Rightarrow$(i).

Assume (i) to prove (iv). Every nonempty compact subset $K \subseteq E$ is closed and admits finite $(1/m)$-nets in $K$ for each $m \geq 1$; countable choice selects a sequence of such finite nets in $K^{<\omega}$, concatenating to a sequence in $E^\omega$ whose range has closure $K$. Replacement on $E^\omega$ forms $\{\overline{\ran(s)} : s \in E^\omega\}$, Separation selects the compact closures (a first-order metric property), and adjoining $\varnothing$ yields $\Comp(E)$.

Conversely, assume (iv) and $E \neq \{0\}$; fix a unit vector $u \in E$. Each individual sequence $x : \N \to E$ defines $y_n = 2^{-n}\bigl(u + \frac{1}{4} x(n)/(1 + \norm{x(n)}_E)\bigr) \to 0$, so $K_x = \{0\} \cup \{y_n : n \in \N\}$ is compact and meets the pairwise disjoint open annuli $A_n = \{y \in E : \frac{3}{4}\,2^{-n} < \norm{y}_E < \frac{5}{4}\,2^{-n}\}$ in the unique point $y_n$. Decoding $D(K)(n) = z/(1 - \norm{z}_E)$ whenever $K \cap A_n = \{y\}$ is a singleton and $z = 4(2^n y - u)$ satisfies $\norm{z}_E < 1$ (and $0$ otherwise), Replacement over $\Comp(E)$ forms $\{D(K) : K \in \Comp(E)\} = E^\omega$.
\end{proof}

\begin{proposition}[Dual-sequence transfer under $\BD$]\label{bop:dual-transfer}
Assume $\B + \BD$, and let $E$ be a Banach space.
\begin{enumerate}
\item If $E$ admits a point-separating subset $\Phi \subseteq E^*$ for which $\Phi^\omega$ exists, then $\Pow(E)$ holds and $E^\omega$ exists.
\item Existence of $E^\omega$ implies existence of $(E^*)^\omega$; the converse holds whenever $E^*$ separates points of $E$.
\item All assertions ``$(E^*)^\omega$ exists,'' ``$(E^{**})^\omega$ exists,'' ``$(E^{***})^\omega$ exists,'' $\dots$ are mutually equivalent (and equivalent to ``$E^\omega$ exists'' whenever $E^*$ separates $E$).
\end{enumerate}
\end{proposition}
\begin{proof}
Recall from Theorem~\ref{coord:BD-powers} that $\BD$ propagates $I^\omega$ to $\mathcal P^k(I)$ and $(\mathcal P^k(I))^\omega$ for every finite $k$. For (i), assume $\Phi \neq \varnothing$ (otherwise $E = \{0\}$), set $I = \Phi \times \N$, and enumerate $\Q = \{q_n : n \in \N\}$. Since $I^\omega$ exists, $\mathcal P(I)$ and $\mathcal P(\mathcal P(I))$ exist; point separation makes $c : E \to \mathcal P(I)$, $c(x) = \{(\varphi,n) \in I : q_n < \varphi(x)\}$, injective, so pulling back subsets from $\mathcal P(\mathcal P(I))$ via Replacement yields $\Pow(E)$, and Remark~\ref{bop:local-equivalence} supplies $E^\omega$.

For (ii), if $E^\omega$ exists, put $I = E \times \N$; then $f \mapsto \{(x,n) \in I : q_n < f(x)\}$ injects $E^*$ into $\mathcal P(I)$, and separating sequences in $(\mathcal P(I))^\omega$ taking values in the image of $E^*$ decodes $(E^*)^\omega$ by Replacement. The converse under point separation is (i) with $\Phi = E^*$. Since canonical evaluations $\{\widehat x : x \in E\} \subseteq E^{**}$ always separate points of $E^*$, iterating (ii) establishes (iii).
\end{proof}

\subsection{Vector-valued analytic-curve coding and \texorpdfstring{$\SVC(\R)$}{SVC(R)}}

A sequence in $E$ determines a vector-valued power series. Any infinite subset of its graph over a compact subinterval of $(-1,1)$ determines the sequence uniquely. This observation allows us to form $E^\omega$ from covers of $E$.

\begin{lemma}[Finite intersection of analytic sequence graphs]\label{bop:analytic-graphs}
In $\B$, let $E$ be a Banach space and put $J = [1/4, 1/2]$. Each individual sequence $x : \N \to E$ defines a set function
\[
  F_x : J \longrightarrow E, \qquad
  F_x(t) = \sum_{n=0}^\infty t^n \frac{x(n)}{1 + \norm{x(n)}_E},
\]
with graph $G_x = \{(F_x(t),t) : t \in J\} \subseteq E \times J$. For any two distinct sequences $x \neq y$, the intersection $G_x \cap G_y$ is finite.
\end{lemma}
\begin{proof}
Geometric tail bounds and completeness of $E$ define $F_x(t)$ for each $t \in J$, and Replacement over $J$ forms $G_x$. Suppose $x \neq y$, and set $d_n = x(n)/(1 + \norm{x(n)}_E) - y(n)/(1 + \norm{y(n)}_E)$; since $z \mapsto z/(1 + \norm{z}_E)$ is injective on $E$, some $d_m \neq 0$, while $\norm{d_n}_E \leq 2$ for all $n$. The closed linear span $V = \overline{\spanr}\{d_n : n \in \N\}$ is a separable Banach subspace of $E$, so the deterministic separable Hahn--Banach construction of Lemma~\ref{bro:separable-functionals}(i) furnishes a bounded linear functional $h : V \to \R$ with $h(d_m) \neq 0$. Then $g(t) = \sum_{n=0}^\infty h(d_n) t^n$ is a non-identically-zero scalar power series with radius of convergence at least $1$. Its zero set $\{t \in J : g(t) = 0\}$ is finite (otherwise Bolzano--Weierstrass on $J$ and the real-analytic identity theorem would force $h(d_n) = 0$ for all $n$). Because $F_x(t) = F_y(t)$ implies $g(t) = h(F_x(t) - F_y(t)) = 0$, $G_x \cap G_y$ is finite.
\end{proof}

\begin{theorem}[Analytic-curve coding across covers]\label{bop:analytic-sequence-cover}
In $\B$, let $E$ be a Banach space and $J = [1/4,1/2]$.
\begin{enumerate}
\item If $E \times J = \bigcup_{n\in\N} Y_n$ for a given countable cover such that $Y_n^\omega$ exists for every $n \in \N$, then $E^\omega$ exists.
\item Assume additionally $\neg\WO(\R)$. If $E \times J = \bigcup_{\xi < \alpha} Y_\xi$ for a given ordinal-indexed cover such that $Y_\xi^\omega$ exists for every $\xi < \alpha$, then $E^\omega$ exists.
\end{enumerate}
\end{theorem}
\begin{proof}
Consider first an ordinal-indexed cover $(Y_\xi)_{\xi<\alpha}$ under $\neg\WO(\R)$ and an individual sequence $x : \N \to E$. We claim that $G_x \cap Y_\xi$ is infinite for at least one $\xi < \alpha$: if every $G_x \cap Y_\xi$ were finite, assigning to each $t \in J$ the least ordinal $\xi(t) < \alpha$ with $(F_x(t),t) \in Y_{\xi(t)}$ and the finite rank $k(t) \in \N$ of $t$ in the increasing real order of the finite set $\{s \in J : (F_x(s),s) \in Y_{\xi(t)}\}$ would inject $J$ into $\alpha \times \N$, well-ordering $J$ and hence $\R$, a contradiction. For a countable cover ($\alpha = \omega$), the same map would inject $J$ into $\N \times \N$, contradicting the uncountability of $J$ without assuming $\neg\WO(\R)$.

Because each full countable power $Y_\xi^\omega$ is a uniquely determined set, Replacement over the index set collects $\mathcal U = \{(\xi,a) : \xi < \alpha,\ a \in Y_\xi^\omega,\ \ran(a) \text{ is infinite}\}$. Using full first-order Separation on $\mathcal U$ (quantifying over individual sequence graphs $x : \N \to E$), form the code set
\[
  \mathcal U_0 = \bigl\{(\xi,a) \in \mathcal U : \exists x : \N \to E\ \bigl(\ran(a) \subseteq G_x\bigr)\bigr\}.
\]
By Lemma~\ref{bop:analytic-graphs}, at most one sequence $x$ can satisfy $\ran(a) \subseteq G_x$ when $\ran(a)$ is infinite, so Replacement on $\mathcal U_0$ decodes a set of sequences $\{x_{(\xi,a)} : (\xi,a) \in \mathcal U_0\}$. For any individual $x : \N \to E$, taking the least index $\xi$ with $G_x\cap Y_\xi$ infinite and applying $\DC$ to finite injective tuples in $G_x \cap Y_\xi$ produces an injective sequence $a \in Y_\xi^\omega$ with $\ran(a) \subseteq G_x$, witnessing $(\xi,a) \in \mathcal U_0$ and $x_{(\xi,a)} = x$. Thus the decoded image is $E^\omega$.
\end{proof}

\begin{remark}\label{bop:analytic-power-cover}
Theorem~\ref{bop:analytic-sequence-cover} holds equally if existence of $Y_\xi^\omega$ is replaced by $\Pow(Y_\xi)$ for each $\xi$: one collects $\{(\xi,A) : \xi < \alpha,\ A \in \mathcal P(Y_\xi),\ A \text{ is infinite}\}$ and uses the infinite set $A = G_x \cap Y_\xi$ directly as a uniquely decodable witness for $x$, without even invoking $\DC$ to extract an injective sequence.
\end{remark}

\begin{corollary}\label{bop:CE-covered-carrier}
In $\B$, if a Banach space $E$ admits a countable cover $E = \bigcup_{n\in\N} A_n$ (or, assuming $\neg\WO(\R)$, an ordinal-indexed cover $E = \bigcup_{\xi<\alpha} A_\xi$) such that each $A_\xi^\omega$ exists, then $E^\omega$ exists (and under $\BD$, $\Pow(E)$ holds).
\end{corollary}
\begin{proof}
Since $J^\omega$ exists in $\B$, $(A_\xi \times J)^\omega \cong A_\xi^\omega \times J^\omega$ exists for every $\xi$; apply Theorem~\ref{bop:analytic-sequence-cover} to $Y_\xi = A_\xi \times J$, and Remark~\ref{bop:local-equivalence} if $\BD$ is assumed.
\end{proof}

\begin{corollary}\label{bop:ordinal-real-generated}
In $\B$, if a Banach space $E$ is a surjective image of $\alpha \times \R$ for some ordinal $\alpha$, then $E^\omega$ exists.
\end{corollary}
\begin{proof}
Let $q : \alpha \times \R \twoheadrightarrow E$ be surjective. If $\WO(\R)$ holds, $\alpha \times \R$ is well-orderable and least preimages under $q$ well-order $E$, so Corollary~\ref{bop:wellordered-dense} yields $E^\omega$. If $\neg\WO(\R)$ holds, set $A_\xi = q[\{\xi\} \times \R]$ ($\xi < \alpha$); the map $s\mapsto (q(\xi,s(n)))_{n\in\N}$ on $\R^\omega$ has image $A_\xi^\omega$, since countable choice lifts each given sequence in this one slice, and Corollary~\ref{bop:CE-covered-carrier} yields $E^\omega$.
\end{proof}

For any nonempty set $S$, let $\SVC(S)$ assert that every nonempty set is a surjective image of $\alpha \times S$ for some ordinal $\alpha$ (the standard generating-set formulation of Small Violations of Choice~\cite[\S2.1.4]{RyanSmithSVC}).

\begin{theorem}[Banach-carrier exponentiation under $\SVC(\R)$]\label{bop:SVC-real-closure}
Every Banach carrier has a countable power under $\SVC(\R)$:
\[
  \B + \SVC(\R) \vdash \BCE.
\]
Consequently, over $\B + \SVC(\R)$,
\[
  \BD \longleftrightarrow \BPow \longleftrightarrow \BO \longleftrightarrow \BK \longleftrightarrow \BN.
\]
More generally, over $\B + \neg\WO(\R)$, if $S$ is a nonempty set for which $S^\omega$ exists and every nonempty Banach carrier is a surjective image of $\alpha \times S$ for some ordinal $\alpha$, then $\BCE$ and the displayed five-way equivalence hold.
\end{theorem}
\begin{proof}
Applying Corollary~\ref{bop:ordinal-real-generated} to every Banach space gives $\B + \SVC(\R) \vdash \BCE$, and Theorem~\ref{bop:global-equivalence} supplies the five-way equivalence. Under $\neg\WO(\R)$ and sethood of $S^\omega$, any surjection $q : \alpha \times S \twoheadrightarrow E$ covers $E$ by slices $A_\xi = q[\{\xi\} \times S]$ ($\xi < \alpha$) whose countable powers $A_\xi^\omega$ exist as Replacement images of $S^\omega$ by countable choice, so Corollary~\ref{bop:CE-covered-carrier} again yields $E^\omega$.
\end{proof}

The strong Freiling principle $\Fr$ of Definition~\ref{mdl:freiling-definition} implies $\neg\WO(\R)$~\cite[\S2]{MF}. Indeed, a well-order of $\R$ would well-order $[0,1]^\N$. For each sequence $t$, let $f(t)$ be the range of the least sequence eventually equal to $t$. Each such range is countable and has a Borel null code. For any $s$, its one-term deletions $d_i(s)$ are eventually equal to one another. Their common representative agrees eventually with $d_0(s)$, so its range contains $s_i$ for every sufficiently large $i$. Thus $s$ cannot witness $\Fr$ for this $f$. Under $\BD$, Theorem~\ref{coord:BD-powers} gives $S^\omega$ for $S=\mathcal P^n(\R)$ and each fixed $n<\omega$. Thus over $\B+\Fr+\BD$ the last clause applies if, for that $n$, every Banach carrier is a surjective image of $\alpha\times\mathcal P^n(\R)$ for some ordinal $\alpha$.

\begin{question}\label{bop:remaining-question}
Does $\B + \BD$ imply $\BCE$ (equivalently $\BPow$ or $\BO$)?
\end{question}

\part{Inner models and separation}
\label{part:models}

\section{Hereditary-size cuts, ordinal--real generation, and strong-limit obstructions}
\label{fnd:models-section}

We compute cardinalities and transitive closures in an ambient model of $\mathsf{ZFC}$ unless a superscript indicates another model. Proposition~\ref{prop:fixed-support-bce} uses $\mathsf{ZFA}+\mathsf{AC}$. A hereditary-size cut can contain each subset or functional belonging to an inner model even when the full collection exceeds the cutoff. In the relative consistency arguments, generic extension notation stands for the corresponding forcing interpretation over $\mathsf{ZFC}$.

\subsection{Classical \texorpdfstring{$\mathsf{ZFC}$}{ZFC} hereditary cuts, strictness, and Banach-carrier cardinalities}

For an uncountable regular cardinal $\lambda$ in a $\mathsf{ZFC}$ universe $W$, let $H_\lambda = \{x : \abs{\tc(\{x\})} < \lambda\}$. Whenever $\lambda > \mathfrak c$, $H_\lambda$ is a transitive set containing $\omega$, $\mathcal P(\omega)$, $\R$, and $\R^\omega$.

\begin{lemma}\label{fnd:H-basic}
In $\mathsf{ZFC}$, for every regular cardinal $\lambda > \mathfrak c$,
\[
  H_\lambda \models \B + \HB + \WO,
\]
where $\WO$ asserts that every set admits a well-ordering.
\end{lemma}
\begin{proof}
Transitivity and regularity of $\lambda$ yield Extensionality, Empty Set, Pairing, Union, Infinity, Foundation, and Separation, while $\abs{\tc(\mathcal P(\omega))} = \mathfrak c < \lambda$ supplies $\Pow(\omega)$. For Collection, given $u \in H_\lambda$ and a formula $\vartheta$ with parameters in $H_\lambda$ such that $H_\lambda \models \forall x \in u\,\exists y\,\vartheta(x,y)$, external choice selects one witness $y_x \in H_\lambda$ for each $x \in u$ (using the satisfaction relation for the set $H_\lambda$). Since $\abs{u} < \lambda$ and $\lambda$ is regular, $\{y_x : x \in u\} \in H_\lambda$. External $\DC$-sequences and well-orderings on any $Y \in H_\lambda$ have hereditary size $< \lambda$ and hence belong to $H_\lambda$. Finally, any normed space $E \in H_\lambda$ and subspace functional have an external Hahn--Banach extension whose graph $G \subseteq E \times \R$ satisfies $\abs{\tc(\{G\})} \leq \max(\abs{\tc(\{E\})}, \mathfrak c) < \lambda$, placing $G \in H_\lambda$.
\end{proof}

\begin{proposition}[Strictness of the finite dual hierarchies]\label{fnd:strict-hierarchy}
In $\mathsf{ZFC}$, define $\delta_0 = \mathfrak c$ and $\delta_{m+1} = 2^{\delta_m}$ ($m \in \N$). For each $m \geq 0$,
\[
  H_{\delta_m^+} \models \B + \HB + \CE + \Pow^m(\R) + \neg\Pow^{m+1}(\R).
\]
Consequently,
\[
  H_{\delta_m^+} \models \Iter_{m+2}(c_0(\N)) \wedge \neg\Iter_{m+3}(c_0(\N)), \qquad
  H_{\delta_m^+} \models \Iter_{m+1}(c_0(\R)) \wedge \neg\Iter_{m+2}(c_0(\R)).
\]
\end{proposition}
\begin{proof}
Externally, $I_j = \mathcal P^j(\R)$ has hereditary size $\delta_j \leq \delta_m$ for $j \leq m$, so $I_j \in H_{\delta_m^+}$. Every individual external subset of $I_m$ likewise has hereditary size $\leq \delta_m$ and belongs to $H_{\delta_m^+}$, whereas $\abs{\mathcal P(I_m)} = 2^{\delta_m} \geq \delta_m^+$ precludes $\mathcal P(I_m) \in H_{\delta_m^+}$. Thus $H_{\delta_m^+} \models \Pow^m(\R) + \neg\Pow^{m+1}(\R)$. Since $\delta_m^{\aleph_0} = \delta_m$, every $I \in H_{\delta_m^+}$ satisfies $\abs{\tc(\{I^\omega\})} \leq \delta_m$, giving $\CE$. Lemma~\ref{fnd:H-basic} and Theorem~\ref{fnd:finite-hierarchy} complete the proof.
\end{proof}

\begin{proposition}[Failure of universal completion]\label{fnd:completion-failure}
In $\mathsf{ZFC}$, put $\lambda = \beth_\omega$. Then $H_{\lambda^+} \models \B + \HB + \WO + \neg\CE + \neg\BC$, and within $H_{\lambda^+}$ the space $c_{00}(\lambda \times \omega)$ with its $\ell^1$ norm admits no Banach completion.
\end{proposition}
\begin{proof}
Every individual function $\omega \to \lambda$ has hereditary size $\leq \lambda$ and lies in $H_{\lambda^+}$, whereas K\"onig's theorem gives $\lambda^{\aleph_0} > \lambda$ since $\cf(\lambda) = \omega$, excluding $\lambda^\omega$ from $H_{\lambda^+}$. Apply Lemma~\ref{fnd:H-basic} and the proof of Theorem~\ref{fnd:completion}.
\end{proof}

To determine when $H_{\kappa^+}$ satisfies $\BD$, we use the classical $\mathsf{ZFC}$ cardinal constraint on complete normed spaces.

\begin{lemma}\label{glob:banach-cardinal}
In $\mathsf{ZFC}$, every nonzero real Banach space $E$ satisfies $\abs{E}^{\aleph_0} = \abs{E}$. If $E$ is infinite-dimensional of density character $\kappa$, then $\abs{E} = \kappa^{\aleph_0}$.
\end{lemma}
\begin{proof}
If $0 < \dim E < \infty$, $\abs{E} = \mathfrak c = \mathfrak c^{\aleph_0}$. Suppose $E$ is infinite-dimensional of density $\kappa$. Approximating each vector within $2^{-n}$ from a dense subset of size $\kappa$ gives $\abs{E} \leq \kappa^{\aleph_0}$. Conversely, transfinite recursion of length $\kappa$ via Riesz's lemma constructs unit vectors $(u_\alpha)_{\alpha<\kappa}$ with $\norm{u_\alpha - u_\beta} > 1/2$ for $\alpha \neq \beta$ (for $\kappa>\aleph_0$ the closed span of the preceding vectors has density at most $\max(\aleph_0,\abs{\alpha})<\kappa$, and for $\kappa=\aleph_0$ their span is finite-dimensional and proper). Mapping $s \in \kappa^\N$ to $z_s = \sum_{n=0}^\infty 16^{-n-1} u_{s(n)} \in E$ is injective because $\norm{z_s - z_t} > 16^{-m-1}(\frac{1}{2} - \frac{2}{15}) > 0$ at the first disagreement $m$, giving $\abs{E} \geq \kappa^{\aleph_0}$.
\end{proof}

\begin{proposition}[Criterion for $\BD$ in classical hereditary cuts]\label{mdl2:ordinary-duals}
In $W \models \mathsf{ZFC}$, let $\kappa \geq \mathfrak c^W$ be a cardinal and $M = H_{\kappa^+}^W$. The following are equivalent (with cardinal arithmetic in $W$):
\begin{enumerate}
\item $M \models \BD$.
\item For every infinite cardinal $\mu \leq \kappa$, $\mu^{\aleph_0} \leq \kappa$ implies $2^\mu \leq \kappa$.
\item $M \models \BPow$.
\item Every finite power-set iterate of every Banach-space carrier in $M$ exists in $M$.
\end{enumerate}
Equivalently, if $\delta \leq \kappa$ is the least infinite cardinal with $2^\delta > \kappa$, then $M \models \BD \Leftrightarrow \delta^{\aleph_0} > \kappa$.
\end{proposition}
\begin{proof}
Because every $W$-countable sequence in any $E \in M$ has hereditary size $\leq \kappa$ and lies in $M$, internal and external Banach spaces in $M$ coincide. Under (i), any infinite $\mu \leq \kappa$ with $\mu^{\aleph_0} \leq \kappa$ gives $E = \ell^1(\mu) \in M$ ($\abs{\tc(\{E\})} = \mu^{\aleph_0} \leq \kappa$). Every individual functional in $E^* = \ell^\infty(\mu)$ lies in $M$, so sethood of $E^*$ in $M$ forces $2^\mu = \abs{\ell^\infty(\mu)} \leq \kappa$, proving (ii). Under (ii), any nonzero Banach space $E \in M$ has $\rho = \abs{E} = \rho^{\aleph_0} \leq \kappa$ by Lemma~\ref{glob:banach-cardinal}, so $2^\rho \leq \kappa$ and $(2^\rho)^{\aleph_0} = 2^\rho$. Iterating (ii) places $\mathcal P^n(E) \in M$ for all $n$, proving (iv). Clearly (iv) implies (iii). Applying (iii) to $E \times \R$ and using Separation gives (i). The final restatement follows directly from minimality of $\delta$.
\end{proof}

\begin{corollary}\label{glob:ordinary-separation}
In any $\mathsf{ZFC}$ universe, $H_{\beth_\omega^+} \models \B + \HB + \WO + \BD + \BO + \neg\BC + \neg\AxPow$.
\end{corollary}
\begin{proof}
Combine Lemma~\ref{fnd:H-basic}, Proposition~\ref{fnd:completion-failure}, Proposition~\ref{mdl2:ordinary-duals} (here $\delta = \beth_\omega$ satisfies $\delta^{\aleph_0} > \delta$), and Theorem~\ref{bop:global-equivalence}.
\end{proof}

\subsection{Cuts of real--ordinal definable inner models and Solovay regularity}
\label{mdl:cuts-section}

We now allow the inner model to lack choice. Let $\HOD_{\R,A}^W$ consist of all sets hereditarily definable in $W$ from ordinals, finitely many reals, and a fixed set parameter $A$. A single real codes any finite tuple of real parameters.

\begin{lemma}[Inner-model hereditary cut lemma]\label{mdl:cut}
Let $W \models \mathsf{ZFC}$ and let $A$ be a fixed parameter such that $N = \HOD_{\R,A}^W$ is a transitive inner model of $\mathsf{ZF} + \DC$ containing $\R^W$. For every regular cardinal $\lambda > \mathfrak c^W$ of $W$,
\[
  M_\lambda = H_\lambda^W \cap N \models \B,
\]
and $M_\lambda$ contains precisely the same individual subsets of $\R$ as $N$.
\end{lemma}
\begin{proof}
Since $M_\lambda$ is definable in $W$ from $A$ and the ordinal $\lambda$, and $M_\lambda \subseteq N$, the set $M_\lambda$ and every member of its transitive closure are ordinal-definable from $A$ and reals. Thus $M_\lambda \in N$. Pairing, Union, Infinity, Foundation, and Separation hold in $M_\lambda$ by relativizing to $M_\lambda \in N$ and noting that subsets preserve hereditary size $< \lambda$. Because $\R^N = \R^W$ has hereditary size $\mathfrak c^W < \lambda$, $\mathcal P(\omega)^N \in M_\lambda$, giving $\Pow(\omega)$, and every individual $S \in \mathcal P^N(\R)$ has $\abs{\tc(\{S\})}^W \leq \mathfrak c^W < \lambda$, placing $S \in M_\lambda$. For $\DC$, any serial relation in $M_\lambda$ admits a choice sequence in $N$ whose range lies in the domain set, so its hereditary size is $< \lambda$ and it lies in $M_\lambda$.

For Collection, fix $u \in M_\lambda$ and a formula $\vartheta$ with parameters in $M_\lambda$ such that $M_\lambda \models \forall x \in u\,\exists y\,\vartheta(x,y)$. Use the definable well-order of finite ordinal tuples, ordered by maximum, then length, then lexicographically (with a separate code for the empty tuple), to code a rank, a formula number and its ordinal parameters by a single ordinal. In $W$, let $E(\alpha,r)$ be the unique object specified in the coded rank segment from $A$, $r$ and these ordinals, with default value $\varnothing$ if the code is invalid or the value lies outside $N$. Satisfaction for set-sized rank segments makes $E$ definable from $A$, and reflection gives every element of $N$ a code of this form. For each $x \in u$, let $\alpha_x \in \Ord$ be the least ordinal code for which some $r \in \R^W$ yields $y = E(\alpha_x,r) \in M_\lambda$ satisfying $M_\lambda \models \vartheta(x,y)$. Forming in $W$
\[
  v = \bigl\{E(\alpha_x,r) : x \in u,\ r \in \R^W,\ E(\alpha_x,r) \in M_\lambda,\ M_\lambda \models \vartheta(x,E(\alpha_x,r))\bigr\}
\]
uses all real witnesses at the least code. The set $v \subseteq M_\lambda \subseteq N$ is definable in $W$ from $A$, $\lambda$, and the parameters in $M_\lambda \subseteq N$ (replaceable by their own $\OD_{\R,A}^W$-definitions), so $v \in N$. Moreover, $\abs{v}^W \leq \abs{u}^W \cdot \mathfrak c^W < \lambda$, and every element of $v$ has hereditary size $< \lambda$, so regularity of $\lambda$ gives $\abs{\tc(\{v\})}^W < \lambda$ and $v \in M_\lambda$.
\end{proof}

\begin{remark}\label{mdl:cut-absoluteness}
The two models in Lemma~\ref{mdl:cut} have the same reals and hence the same real sequences, Polish Borel codes and real-coded spaces, including $X=\ell^\infty(\N)$. Each functional on $X$ belonging to $N$ has a graph of hereditary size at most $\mathfrak c^W$ and belongs to $M_\lambda$. A Borel code witnessing measurability modulo a null set, or openness modulo a meager set, gives the same witness in both models.
\end{remark}

For the next criterion, the sequences to be collected are those of the inner model $N$.

\begin{proposition}[Relative cut criterion without external sequence closure]\label{bop:relative-cut-criterion}
Let $W \models \mathsf{ZFC}$, let $N \subseteq W$ be a transitive inner model of $\mathsf{ZF}$, let $\kappa$ be an infinite cardinal of $W$, and suppose $M = H_{\kappa^+}^W \cap N \models \B$ with $\R^N \in M$. For every normed space $E \in M$ (over $\R^M = \R^N$):
\begin{enumerate}
\item $E$ is a Banach space in $M$ if and only if $E$ is a Banach space in $N$.
\item $M \models \Dual(E)$ if and only if $\abs{(E^*)^N}^W \leq \kappa$.
\item $E^\omega$ exists in $M$ if and only if $\abs{(E^\omega)^N}^W \leq \kappa$.
\end{enumerate}
\end{proposition}
\begin{proof}
Every individual function $\N \to E$ or $E \to \R^N$ belonging to $N$ has transitive closure bounded in $W$ by $\tc(\{E\}) \cup \tc(\{\R^N\})$ plus $\leq \kappa$ ordered pairs, hence has hereditary $W$-size $\leq \kappa$ and already belongs to $M$. Thus $M$ and $N$ share the exact same individual sequences in $E$ and individual bounded functionals on $E$, proving (i) and forcing any full dual or countable power in $M$ to coincide with $(E^*)^N$ or $(E^\omega)^N$, whose hereditary $W$-size is $\leq \kappa$ if and only if its $W$-cardinality is $\leq \kappa$.
\end{proof}

\begin{lemma}\label{mdl:BP-noBL}
Over $\B$, if every subset of $2^\omega$ has the Baire property, then $\neg\BL$ holds.
\end{lemma}
\begin{proof}
Any Banach limit restricts to a free finitely additive probability $\mu : \mathcal P(\omega) \to [0,1]$ invariant on $2^\omega$ under finite coordinate changes. By Baire's theorem (Theorem~\ref{bro:baire}), any Baire-property subset of $2^\omega$ invariant under finite changes is either meager or comeager. Nested dyadic subdivision of $[0,1]$ therefore produces a comeager set $C \subseteq 2^\omega$ on which $\mu$ takes a constant value $c$, and complementation forces $c = 1/2$. Pulling $C$ back along the three continuous open surjections $p_j : 3^\omega \to 2^\omega$, $p_j(x) = \{n \in \omega : x(n) = j\}$ ($j = 0,1,2$), yields a point in $\bigcap_{j=0}^2 p_j^{-1}(C)$ partitioning $\omega$ into three sets each of $\mu$-measure $1/2$, contradicting finite additivity.
\end{proof}

\begin{proposition}[The Solovay regularity cut]\label{mdl:solovay-cut}
Relative to the consistency of $\mathsf{ZFC}$ plus an inaccessible cardinal, there exists a model of $\B + \neg\Pow(\R) + \neg\BL$ in which every set of reals is Lebesgue measurable and has the Baire property, and $\Iter_n(c_0(\N))$ holds for every $n \in \N$.
\end{proposition}
\begin{proof}
Let $\kappa$ be inaccessible in $L$, force with $G \subseteq \Coll(\omega,{<}\kappa)$ to form $W = L[G]$, and set $N = \HOD_\R^W$. By Solovay~\cite{Solovay}, $N \models \mathsf{ZF} + \DC$ contains $\R^W$, and every set of reals in $N$ is Lebesgue measurable and has the Baire property. In $W$, $\mathfrak c^W = \kappa$ and $(2^\kappa)^W = \kappa^+$. For each $S \in \mathcal P(\kappa)^L$, the set $A_S \subseteq \R^W$ of real codes for countable well-orders with order type in $S$ belongs to $N$ (since $S \in L$ is ordinal-definable), and $S \mapsto A_S$ is injective because every ordinal $< \kappa$ is countable in $W$. Hence $\abs{\mathcal P^N(\R)}^W = \kappa^+$. By Lemma~\ref{mdl:cut} and Remark~\ref{mdl:cut-absoluteness}, $M = H_{\kappa^+}^W \cap N \models \B + \neg\Pow(\R)$ inherits both regularity properties, Lemma~\ref{mdl:BP-noBL} gives $\neg\BL$, and Proposition~\ref{an:charge} yields $\Iter_n(c_0(\N))$ for all $n$.
\end{proof}

\subsection{Descent of \texorpdfstring{$\SVC(\R)$}{SVC(R)} and \texorpdfstring{$\BCE$}{BCE} via ordinal-index compression}
\label{sec:svc-descent}

A surjection from an ordinal times $\R$ onto a small set may lie above the cutoff. We compress its ordinal factor before passing to the cut.

\begin{lemma}[Ordinal--real generation in $\HOD_{\R,A}^W$]\label{lem:hod-real-svc}
Let $W \models \mathsf{ZFC}$ and let $A$ be a parameter such that $N = \HOD_{\R,A}^W$ is a transitive inner model of $\mathsf{ZF}$. Then $N \models \SVC(\R)$.
\end{lemma}
\begin{proof}
Fix a nonempty $E\in N$ and $x_0\in E$. Use the ordinal coding of definitions over rank segments from the proof of Lemma~\ref{mdl:cut}, and denote the resulting evaluation at an ordinal $c$ and real $r$ by $D(c,r)$. For each $x\in E$, reflection gives some $c$ with $D(c,r)=x$ for some real $r$. Replacement in $W$ bounds the least such ordinals by a single ordinal $\alpha$. For $c<\alpha$, set $g(c,r)=D(c,r)$ if $D(c,r)\in E$ and $g(c,r)=x_0$ otherwise. This uses the whole initial segment $\alpha$, so the graph of $g$ is definable from $A,\alpha,E,x_0$. Its arguments and values belong to $N$, and $E,x_0$ themselves have ordinal--real definitions from $A$. Hence $g\in N$. Since $\R^N=\R^W$, the graph witnesses a surjection $\alpha\times\R^N\twoheadrightarrow E$ in $N$.
\end{proof}

\begin{lemma}[Compression of ordinal indices]\label{lem:svc-cut-descent}
In $W \models \mathsf{ZFC}$, let $N \subseteq W$ be a transitive inner model of $\mathsf{ZF}$, let $\kappa$ be an infinite cardinal of $W$, and put $M = H_{\kappa^+}^W \cap N$. If $X \in M$ is nonempty and $N \models \SVC(X)$, then every nonempty $E \in M$ admits a surjection $h : \gamma \times X \twoheadrightarrow E$ belonging to $M$ for some ordinal $\gamma < \kappa^+$.
\end{lemma}
\begin{proof}
Choose in $N$ a surjection $g : \alpha \times X \twoheadrightarrow E$ (neither $\alpha$ nor $g$ need belong to $M$). Inside $N$, define $b(x) = \min\{\beta < \alpha : \exists r \in X\ (g(\beta,r) = x)\}$ for $x \in E$, put $B = b[E] \subseteq \alpha$, and let $e : \gamma \to B$ be the increasing enumeration of $B$ from its order type $\gamma$. Externally, $\abs{\gamma}^W = \abs{B}^W \leq \abs{E}^W \leq \kappa$, so $\gamma < \kappa^+$ and $\gamma \in M$. Defining $h : \gamma \times X \to E$ in $N$ by $h(\xi,r) = g(e(\xi),r)$ produces a surjection onto $E$ whose graph is a subset of $(\gamma \times X) \times E$---eliminating the potentially large intermediate ordinals $e(\xi)$ from its transitive closure---so $\abs{\tc(\{h\})}^W \leq \kappa$ and $h \in M$.
\end{proof}

\begin{remark}\label{rem:svc-index-compression}
The hereditary-size estimate for $h$ uses only $\gamma$, $X$ and $E$. The ordinals $e(\xi)$ used to evaluate $g$ do not enter that estimate.
\end{remark}

\begin{corollary}\label{cor:hod-cuts-bce}
Let $N = \HOD_{\R,A}^W$ be a transitive inner model of $\mathsf{ZF}$ and suppose $M = H_{\kappa^+}^W \cap N \models \B$. Then $M \models \SVC(\R)$ and hence $M \models \BCE$, without assuming external countable-sequence closure of $N$. In every such cut, $\BD$, $\BPow$, $\BO$, $\BK$, and $\BN$ are mutually equivalent.
\end{corollary}
\begin{proof}
Since $M \models \Pow(\omega)$ and every real of $N$ is hereditarily countable in $W$, $\R^N \in M$. Combine Lemmas~\ref{lem:hod-real-svc} and~\ref{lem:svc-cut-descent} with Theorem~\ref{bop:SVC-real-closure}.
\end{proof}

When $N$ is closed under countable sequences in $W$, the continuum arithmetic of $W$ determines whether $\BC$ holds in the cut.

\begin{proposition}\label{bop:cut-exponentiation}
Let $W \models \mathsf{ZFC}$, let $N \subseteq W$ be a transitive inner model of $\mathsf{ZF}$ containing $\R^W$ and closed under $W$-countable sequences, and suppose $M = H_{\kappa^+}^W \cap N \models \B$ for a cardinal $\kappa \geq \mathfrak c^W$. Then:
\begin{enumerate}
\item $M \models \BCE$ (so $\mathcal L(E,F)$, $\mathcal K(E,F)$, and $\mathcal N(E,F)$ are sets in $M$ for every separable normed $E \in M$ and Banach $F \in M$).
\item $M \models \CE \Longleftrightarrow M \models \BC \Longleftrightarrow (\kappa^{\aleph_0})^W = \kappa$.
\end{enumerate}
\end{proposition}
\begin{proof}
Countable closure implies $(I^\omega)^N = (I^\omega)^W$ for every $I \in N$, and makes every $M$-Banach space $E \in M$ complete in $W$. By Lemma~\ref{glob:banach-cardinal}, $\abs{(E^\omega)^N}^W = (\abs{E}^W)^{\aleph_0} = \abs{E}^W \leq \kappa$ (for $E \neq \{0\}$), placing $(E^\omega)^N \in M$ and proving (i) (use Theorem~\ref{bro:separable-source} when the separable source is infinite-dimensional; a basis identifies the bounded operators from a finite-dimensional source with a finite power of $F$, from which Separation extracts the two ideals). For (ii), $(\kappa^{\aleph_0})^W = \kappa$ bounds $\abs{\tc(\{(I^\omega)^W\})}^W \leq \kappa$ for all $I \in M$, whereas $(\kappa^{\aleph_0})^W > \kappa$ puts every individual $f \in (\kappa^\omega)^W$ into $M$ while excluding $(\kappa^\omega)^W$ from $H_{\kappa^+}^W$. Apply Theorem~\ref{fnd:completion}.
\end{proof}

\subsection{Strong-limit cuts and external analytic-curve exponentiation}
\label{glob:section}

\begin{theorem}[Universal Banach duality without universal completion]\label{glob:strong-limit-cut}
Let $W \models \mathsf{ZFC}$, let $N = \HOD_{\R,A}^W$ be a transitive inner model of $\mathsf{ZF}$ containing $\R^W$ and closed under $W$-countable sequences, and let $\lambda > \mathfrak c^W$ be a strong-limit cardinal of $W$ with $\cf^W(\lambda) = \omega$. Put $M = H_{\lambda^+}^W \cap N$. Then $M \models \B$, every Banach space $E \in M$ admits every finite power-set iterate $\mathcal P^n(E)$ and every finite dual iterate in $M$, and
\[
  M \models \BD + \BO + \neg\CE + \neg\BC + \neg\Pow(\lambda).
\]
\end{theorem}
\begin{proof}
Every serial relation on a nonempty set in $N$ has a choice sequence in $W$, and countable-sequence closure puts that sequence in $N$. Thus $N\models\DC$, so Lemma~\ref{mdl:cut} gives $M\models\B$. For $E\in M$, every $W$-sequence in $E$ belongs to $N$ and has hereditary size at most $\lambda$. It therefore belongs to $M$, and every $M$-Banach space $E\in M$ is complete in $W$. Writing $\rho = \abs{E}^W \leq \lambda$, Lemma~\ref{glob:banach-cardinal} gives $\rho^{\aleph_0} = \rho$ (for $E \neq \{0\}$), while K\"onig's theorem gives $\lambda^{\aleph_0} > \lambda$. Hence $\rho < \lambda$. Since $\lambda$ is a strong limit, $\abs{(\mathcal P^n(E))^N}^W \leq \beth_n(\rho) < \lambda$ for every $n < \omega$, while elements of $E$ contribute at most $\abs{\tc(\{E\})}^W \leq \lambda$ to the transitive closure. Thus $(\mathcal P^n(E))^N \in M$ for all $n$, yielding $\BPow$ and hence $\BD$ and $\BO$ by Theorem~\ref{bop:global-equivalence}. Conversely, $(\lambda^{\aleph_0})^W > \lambda$ gives $\neg\CE$ and $\neg\BC$ by Proposition~\ref{bop:cut-exponentiation}(ii), and $\Pow(\lambda)$ in $M$ would code $\lambda^\omega$ via $\lambda \times \omega \hookrightarrow \lambda$, so $M \models \neg\Pow(\lambda)$.
\end{proof}

The next bound uses analytic curves in the external universe. It applies also when $N$ has fewer reals than $W$ or lacks closure under external sequences. For related criteria ensuring $\DC$ in symmetric models, see Karagila and Schilhan~\cite{KaragilaSchilhanDC}.

\begin{lemma}[External analytic coding of internal sequences]\label{lem:analytic-sequence-coding}
Let $W \models \mathsf{ZFC}$ and let $N \subseteq W$ be a transitive inner model of $\mathsf{ZF}$. For any $N$-Banach space $E \in N$, put $F = \R^N$ and $T = [1/4,1/2]^N$. Every sequence $s = (x_n)_{n<\omega} \in (E^\omega)^N$ defines in $N$ a graph $G_s = \{(f_s(t),t) : t \in T\} \subseteq E \times T$, where $f_s(t) = \sum_{n=0}^\infty t^n x_n/(1 + \norm{x_n}_E)$, satisfying $\abs{G_s}^W = \abs{T}^W = \abs{F}^W$ and $\abs{G_s \cap G_r}^W < \aleph_0$ for $s \neq r$.
\end{lemma}
\begin{proof}
Internal absolute convergence forms $G_s \in N$, projecting bijectively onto $T$. Externally in $W$, regard $E$ as a normed $\Q$-vector space. Its metric completion $\widehat E$ in $W$ carries a unique continuous $\R^W$-Banach structure extending $\Q$-scalar multiplication (without requiring $F = \R^W$). On $(-1,1)^W$, the series $\sum_{n=0}^\infty t^n x_n/(1 + \norm{x_n}_E)$ defines an $\widehat E$-valued analytic map agreeing with $f_s$ on $T \subseteq [1/4,1/2]^W$. For $s \neq r$, external Hahn--Banach on $\widehat E$ separates a nonzero normalized coefficient difference, producing a non-identically-zero scalar real-analytic function on $(-1,1)^W$ with only finitely many zeros in $[1/4,1/2]^W$, so $G_s \cap G_r$ is finite.
\end{proof}

\begin{theorem}[Strong-limit cuts satisfy $\BCE$ without external sequence closure]\label{thm:analytic-strong-limit-bce}
Let $W \models \mathsf{ZFC}$, let $N \subseteq W$ be a transitive inner model of $\mathsf{ZF}$, and let $\lambda$ be any uncountable strong-limit cardinal of $W$. If $M = H_{\lambda^+}^W \cap N \models \B$ and $\abs{\R^N}^W > \aleph_0$, then $M \models \BCE$.
\end{theorem}
\begin{proof}
If $\cf^W(\lambda) > \omega$, then $(\lambda^{\aleph_0})^W \leq \lambda \cdot \sup_{\mu<\lambda} 2^{\max(\mu,\aleph_0)} = \lambda$ in $W$, so $\abs{(E^\omega)^N}^W \leq \lambda$ and $(E^\omega)^N \in M$ for every $E \in M$ (even without completeness or $\abs{\R^N}^W > \aleph_0$).

Suppose now that $\cf^W(\lambda) = \omega$, and let $E \in M$ be an $M$-Banach space. As in Proposition~\ref{bop:relative-cut-criterion}(i), $E$ is an $N$-Banach space and $\R^M = \R^N \in M$, so $\aleph_1^W \leq \abs{\R^N}^W \leq \lambda$. Put $S = (E^\omega)^N$. If $\abs{E}^W < \lambda$, then $\abs{S}^W \leq (\abs{E}^W)^{\aleph_0} \leq 2^{\max(\abs{E}^W,\aleph_0)} < \lambda$. If $\abs{E}^W = \lambda$, write $E \times T = \bigcup_{k<\omega} Y_k$ in $W$ as an increasing union with $\abs{Y_k}^W = \lambda_k < \lambda$ ($T = [1/4,1/2]^N$). By Lemma~\ref{lem:analytic-sequence-coding}, each $s \in S$ has $\abs{G_s}^W = \abs{\R^N}^W > \aleph_0$, so in $W$ there is a least $k(s) < \omega$ for which $G_s \cap Y_{k(s)}$ is infinite, and finiteness of $G_s \cap G_r$ ($s \neq r$) makes $s \mapsto G_s \cap Y_k$ injective on $\{s \in S : k(s) = k\} \to \mathcal P^W(Y_k)$. Hence
\[
  \abs{S}^W \leq \sum_{k<\omega} 2^{\lambda_k} \leq \lambda,
\]
so $S \in M$ by Proposition~\ref{bop:relative-cut-criterion}(iii), establishing $M \models \BCE$.
\end{proof}

\begin{remark}\label{rem:strong-limit-obstruction-scope}
Thus at a strong-limit cutoff, a counterexample to $\BD\Rightarrow\BCE$ would require $\R^N$ to be countable in $W$, even when $N$ omits external countable sequences.
\end{remark}

We conclude this section with a corresponding cardinal bound for Fraenkel--Mostowski permutation models.

\begin{proposition}[Fixed-support bound in permutation models]\label{prop:fixed-support-bce}
Let $W \models \mathsf{ZFA} + \mathsf{AC}$ and let $N = \mathsf{HS} \subseteq W$ be a permutation model determined by a normal filter of subgroups. Let $E \neq \{0\}$ be a Banach space in $N$, and consider support subgroups $H$ fixing the normed-space structure of $E$. For each such $H$, $E^H = \{x \in E : \forall h \in H,\ h(x) = x\}$ is an externally complete real Banach subspace. If a family $\mathcal H$ of such subgroups is cofinal under reverse inclusion and satisfies $\abs{\mathcal H}^W \leq \abs{E}^W$, then $\abs{(E^\omega)^N}^W \leq \abs{E}^W$.
\end{proposition}
\begin{proof}
A permutation fixes each natural number and each pure real. Every external sequence in $E^H$ is therefore fixed by $H$ as a graph, and its entries are hereditarily symmetric since they belong to $E\in N$. The sequence is thus hereditarily symmetric and belongs to $N$. If it is Cauchy, its internal limit in $E$ is fixed by $H$ by uniqueness, proving external completeness of $E^H$. Since $(E^\omega)^N = \bigcup_{H\in\mathcal H} (E^H)^\omega$ and Lemma~\ref{glob:banach-cardinal} gives $\abs{(E^H)^\omega}^W = \abs{E^H}^W \leq \abs{E}^W$ whenever $E^H \neq \{0\}$ (and $1$ when $E^H = \{0\}$), taking the union over $\mathcal H$ yields $\abs{(E^\omega)^N}^W \leq \abs{\mathcal H}^W \cdot \abs{E}^W = \abs{E}^W$.
\end{proof}

\section{Canonical extension of functionals and parameterized random inner models}
\label{mdl:random-extension-section}

We first extend bounded functionals on $\ell^\infty(\N)$ across a product random extension. Restricting the resulting functionals to a definable inner model gives a lower bound for the size of its dual. A count of Boolean truth values gives the matching upper bound.

\subsection{Canonical Radon--Nikodym lifting through random forcing}

Let $V \models \mathsf{ZFC}$, let $\tau$ be an infinite cardinal of $V$, and let $W = V[G]$ be a generic extension by the measure algebra $\mathbb B_\tau$ of the product probability space $2^{\tau\times\omega}$ (which is ccc, with each algebra element supported on countably many coordinates in $\tau$). Put $X^V = \ell^\infty(\N)^V$, $X^W = \ell^\infty(\N)^W$, and $K_m = [-m,m]^\N$ ($m \in \N_{>0}$), reinterpreting Borel codes from $V$ canonically in $W$.

Say that $x \in K_m^W$ is \emph{$\mu$-random over $V$}, for a ground-model Borel probability $\mu \in V$ on $K_m$, if $x$ avoids every $\mu$-null Borel subset of $K_m$ coded in $V$. Every $x \in X^W$ (and similarly any finite tuple of scalars and vectors in $W$) is random for some such ground-model Borel probability: one can read a real code for $x$ by a ground-model Borel map on countably many coordinates and truncate the output coordinatewise to $[-m,m]$ for an integer $m \geq \norm{x}_\infty$, whose pushforward measure on $K_m$ has the required randomness property. Compare Borodulin-Nadzieja--Sobota~\cite[\S4.3]{BNSRandom} for Solovay lifts of ultrafilter measures.

In the following three lemmas the functionals, measures, Borel sets, and versions of Radon--Nikodym derivatives are taken in $V$. A superscript $W$ on a Borel function denotes the interpretation of its code in the extension.

\begin{lemma}\label{mdl:rn-density}
Let $\varphi \in (X^*)^V$, $M = \norm{\varphi}$, and let $\mu \in V$ be a Borel probability on $K_m$. Setting $v_A = \bigl(\int_A x_n\,d\mu(x)\bigr)_{n\in\N} \in X^V$ for Borel $A \subseteq K_m$, the set function $\nu_{\varphi,\mu}(A) = \varphi(v_A)$ is a countably additive signed Borel measure in $V$ satisfying $\abs{\nu_{\varphi,\mu}}(A) \leq m M \mu(A)$. Its ground-model Borel Radon--Nikodym derivative $h_{\varphi,\mu} = d\nu_{\varphi,\mu}/d\mu$ (chosen everywhere finite) satisfies, for every bounded Borel $w : K_m \to \R$ in $V$,
\begin{equation}\label{mdl:weighted}
  \varphi\biggl(\Bigl(\int_{K_m} w(x) x_n\,d\mu(x)\Bigr)_{n\in\N}\biggr)
  = \int_{K_m} w(x) h_{\varphi,\mu}(x)\,d\mu(x).
\end{equation}
\end{lemma}
\begin{proof}
Since $\norm{v_A}_\infty \leq m\mu(A)$, for disjoint Borel sets $(A_j)_{j\in\N}$ one has
\[
  \norm[\bigg]{v_{\bigcup_j A_j} - \sum_{j<k} v_{A_j}}_\infty \leq m\mu\biggl(\bigcup_{j\geq k} A_j\biggr) \longrightarrow 0,
\]
so continuity of $\varphi$ yields countable additivity, and finite partitions give $\abs{\nu_{\varphi,\mu}}(A) \leq m M \mu(A)$. The Radon--Nikodym theorem in $V$ supplies $h_{\varphi,\mu}$, and uniform approximation of $w$ by Borel simple functions establishes~\eqref{mdl:weighted}.
\end{proof}

\begin{lemma}\label{mdl:rn-naturality}
If $(Z,\rho)$ is a standard Borel probability space in $V$ and $g : Z \to K_m$ is a ground-model Borel map with pushforward $\mu = g_*\rho$, then $h_{\varphi,\mu} \circ g$ is a Radon--Nikodym density relative to $\rho$ of $A \mapsto \varphi\bigl(\bigl(\int_A g_n\,d\rho\bigr)_{n\in\N}\bigr)$.
\end{lemma}
\begin{proof}
For Borel $A \subseteq Z$, let $w_A = d(g_*(\rho|_A))/d\mu$ ($0 \leq w_A \leq 1$). Applying~\eqref{mdl:weighted} to $w_A$ gives
\[
  \varphi\biggl(\Bigl(\int_A g_n\,d\rho\Bigr)_{n\in\N}\biggr) = \int_{K_m} w_A h_{\varphi,\mu}\,d\mu = \int_A (h_{\varphi,\mu} \circ g)\,d\rho. \qedhere
\]
\end{proof}

\begin{lemma}\label{mdl:rn-consistency}
If $x \in X^W$ is random over $V$ for two ground-model Borel probabilities $\mu$ on $K_m$ and $\eta$ on $K_{m'}$, then $h_{\varphi,\mu}^W(x) = h_{\varphi,\eta}^W(x)$, independently of the chosen Borel density versions.
\end{lemma}
\begin{proof}
Regard both $\mu$ and $\eta$ on $K_q$ ($q = \max(m,m')$), put $\lambda = (\mu + \eta)/2$, and let $w = d\mu/d\lambda$ ($0 \leq w \leq 2$). For every Borel $A \subseteq K_q$,~\eqref{mdl:weighted} yields
\[
  \nu_{\varphi,\mu}(A) = \varphi\biggl(\Bigl(\int_A w x_n\,d\lambda\Bigr)_{n\in\N}\biggr) = \int_A w h_{\varphi,\lambda}\,d\lambda = \int_A h_{\varphi,\lambda}\,d\mu,
\]
so $h_{\varphi,\mu} = h_{\varphi,\lambda}$ $\mu$-almost everywhere. Because the exceptional set is a $\mu$-null Borel set coded in $V$, $x$ avoids it, and similarly for $\eta$ and alternative Borel versions.
\end{proof}

For $x\in X^W$, take any ground-model law $\mu$ for which $x$ is random. By Lemma~\ref{mdl:rn-consistency}, the formula
\begin{equation}\label{mdl:lift-definition}
  \widehat\varphi(x) = h_{\varphi,\mu}^W(x)
\end{equation}
defines $\widehat\varphi:X^W\to\R^W$. Indeed, in $V$ collect the codes of the ground-model null sets and choose a Borel density code for each ground-model cube distribution $\mu$. These are set parameters in $W$. Every $x$ avoids the null sets for at least one such $\mu$, and the lemma makes the resulting value independent of both choices.

\begin{theorem}[Canonical Radon--Nikodym functional lift]\label{mdl:rn-lift}
For every $\varphi \in (X^*)^V$, the map $\widehat\varphi : X^W \to \R^W$ is bounded and $\R^W$-linear, satisfying $\widehat\varphi|_{X^V} = \varphi$ and $\norm{\widehat\varphi} = \norm{\varphi}$. Moreover, $\varphi \mapsto \widehat\varphi$ is an $\R^V$-linear isometry preserving positivity, normalization ($\widehat\varphi(\ind) = \varphi(\ind)$), shift invariance, and vanishing on $c_0(\N)$.
\end{theorem}
\begin{proof}
Fix $a\in\R^W$ and $x,y\in X^W$. Choose a bounded ground-model joint Borel probability $\rho$ for which $(a,x,y)$ is random over $V$. In $V$, write $(t,u,v)$ for the coordinate maps and put $w=tu+v$. Let $\mu_u,\mu_v,\mu_w$ be the laws of $u,v,w$, respectively, and write $H_g=h_{\varphi,\mu_g}\circ g$ for $g=u,v,w$. For each ground-model Borel set $A$, Lemma~\ref{mdl:rn-naturality} gives
\[
  \int_A H_w\,d\rho
   = \varphi\!\left(\left(\int_A (tu_n+v_n)\,d\rho\right)_{n\in\N}\right)
   = \int_A (t H_u + H_v)\,d\rho .
\]
The last equality follows first for simple multipliers and then for the bounded function $t$ by uniform approximation. Hence $H_w=tH_u+H_v$ outside a ground-model Borel null set. Evaluating the codes at $(a,x,y)$ yields $\widehat\varphi(ax+y)=a\widehat\varphi(x)+\widehat\varphi(y)$.

For $x\in X^V$ the law $\delta_x$ gives $\widehat\varphi(x)=\varphi(x)$. For $x$ in the unit ball of $X^W$, choose a law $\mu$ on $K_1$ for which $x$ is random. The density $h_{\varphi,\mu}$ is bounded by $\norm{\varphi}$ off a ground-model null set, which $x$ avoids. This proves equality of norms. Likewise, for $x\geq 0$ one may use a law on $[0,m]^\N$ and obtain $\widehat\varphi(x)\geq 0$ whenever $\varphi$ is positive. If $\varphi$ vanishes on $c_0(\N)^V$, then $\widehat\varphi(e_n)=0$ for every $n$, so continuity gives vanishing on $c_0(\N)^W$. If $\varphi\circ S=\varphi$, Lemma~\ref{mdl:rn-naturality} gives $h_{\varphi,S_*\mu}\circ S=h_{\varphi,\mu}$ $\mu$-almost everywhere, yielding $\widehat\varphi\circ S=\widehat\varphi$. Finally, for $a,b\in\R^V$ and two ground-model functionals $\varphi,\psi$, linearity of the measures in Lemma~\ref{mdl:rn-density} gives $h_{a\varphi+b\psi,\mu}=a h_{\varphi,\mu}+b h_{\psi,\mu}$ off a ground-model $\mu$-null set. Evaluation at a $\mu$-random point proves linearity of the lift in its functional argument.
\end{proof}

\begin{proposition}\label{mdl:rn-definability}
Suppose $V = L[A] \models \mathsf{ZFC}$ where $A$ is a set of ordinals (in particular, $V = L$ when $A = \varnothing$), and let $N = \HOD_{\R,A}^W$. Then for every $\varphi \in (X^*)^V$, the graph of $\widehat\varphi$ is $\OD_A^W$ and belongs to $N$.
\end{proposition}
\begin{proof}
Every element of $V = L[A]$, including $\varphi$, is definable in $V$ from $A$ and ordinal parameters, and the canonical $\OD_A^V$-well-ordering of $L[A]$ selects Borel density codes uniformly. Since randomness over $L[A]$ is definable in $W$ from $A$,~\eqref{mdl:lift-definition} defines $\widehat\varphi$ from $A$ and ordinals. Its elements are real-coded pairs, so $\widehat\varphi \in \HOD_{\R,A}^W = N$.
\end{proof}

\begin{proposition}[Non-uniqueness of positive extensions]\label{mdl:nonunique}
In any random extension $W = V[G]$ of $V = L[A]$ ($G \subseteq \mathbb B_\tau$), there exist two free states $f_+, f_- \in \HOD_{\R,A}^W$ on $X^W$ that agree on $X^V$ and satisfy $\norm{f_+ - f_-} = 2$.
\end{proposition}
\begin{proof}
Fix a free ultrafilter state $\varphi$ in $V$, put $f = \widehat\varphi \in \HOD_{\R,A}^W$, and let $\varepsilon_n = 2r(n) - 1 \in \{-1,1\}$ be the Rademacher sequence of one random real $r$. On the fair-coin space with Rademacher coordinates $(e_n)$, Riemann--Lebesgue ($L^1$-approximation by cylinder functions) gives $\lim_{n\to\infty} \int_B e_n\,dm = 0$ for every Borel $B$, so freeness of $\varphi$ gives $\varphi\bigl(\bigl(x_n \int_B e_n\,dm\bigr)_n\bigr) = 0$ for every $x \in X^V$. Lemma~\ref{mdl:rn-naturality} yields
\begin{equation}\label{mdl:old-rademacher}
  f\bigl((x_n \varepsilon_n)_{n\in\N}\bigr) = 0 \qquad (x \in X^V).
\end{equation}
Setting $f_\pm(x) = f((\ind \pm \varepsilon)x)$ produces two free states in $\HOD_{\R,A}^W$ satisfying $f_\pm|_{X^V} = \varphi$ by~\eqref{mdl:old-rademacher} and $(f_+ - f_-)(\varepsilon) = 2f(\varepsilon^2) = 2$.
\end{proof}

\subsection{Strong Freiling, Banach limits, and absence of ultrafilters in \texorpdfstring{$\HOD_{\R,A}^{V[G]}$}{HOD\_\{R,A\}\^{}V[G]}}
\label{mdl:freiling-section}

\begin{definition}[Countable null-section principle $\Fr$]\label{mdl:freiling-definition}
For $s \in [0,1]^\N$ and $i \in \N$, let $d_i(s) \in [0,1]^\N$ denote the sequence obtained by deleting $s_i$ and reindexing in order. The principle $\Fr$ asserts that for every set function $f$ with domain $[0,1]^\N$ assigning to each $t \in [0,1]^\N$ a subset $f(t) \subseteq [0,1]$ covered by some real-coded Borel null set, there exists $s \in [0,1]^\N$ such that $s_i \notin f(d_i(s))$ for every $i \in \N$.
\end{definition}

This is the countable version of Freiling's symmetry principle~\cite{Freiling}, in the formulation of Mumford and Friedman~\cite[\S2]{MF}. The Borel covers in the definition are given by individual real codes. Throughout the rest of Section~\ref{mdl:random-extension-section}, fix a set of ordinals $A$, put $V = L[A] \models \mathsf{ZFC}$ (taking $A = \varnothing$ recovers $V = L$), let $W = V[G]$ for $G \subseteq \mathbb B_\tau$ generic, and set $N = \HOD_{\R,A}^W$.

\begin{lemma}\label{mdl:random-dc}
For every infinite cardinal $\tau$ of $V = L[A]$, $N = \HOD_{\R,A}^W$ contains $\R^W$, is closed under $W$-countable sequences, and satisfies $\mathsf{ZF} + \DC$. Moreover, $\abs{(\ell^\infty(\N))^{*N}}^W \geq (2^{\mathfrak c^V})^V$.
\end{lemma}
\begin{proof}
The class $\HOD_{\R,A}^W$ is transitive and contains all ordinals and reals. The hereditary definability construction gives $N\models\mathsf{ZF}$. For example, the internal power set of $x\in N$ is the definable subset $\mathcal P^W(x)\cap N$ of $N$, so it belongs to $N$. For Collection, bound the least ordinal definition code of a witness for each input and collect all real witnesses at those codes, as in Lemma~\ref{mdl:cut}. If $\tau = \omega$, $G$ is coded by a single random real $g$ and $W = L[A,g] = N \models \mathsf{ZFC}$. For general $\tau$, every $W$-countable sequence of ordinals admits by ccc a name supported on a ground-model countable subset of $\tau$. In $V=L[A]$ the name and an enumeration of its support are definable from $A$ and ordinals. One real codes the generic on that enumeration, so its interpretation is definable from $A$, this real and ordinals in $W$. Given any $W$-countable sequence $(a_n)_{n\in\N}$ in $N$, choosing $\OD_{\R,A}^W$-definition codes in $W$, merging the countably many real parameters into one real, and encoding the sequence of ordinal parameters as above shows $(a_n)_{n\in\N} \in N$, from which external $\DC$ implies $N \models \DC$. In $V$, assign arbitrary signs to the independent family of Corollary~\ref{fnd:real-independent-family}. Each assignment defines a norm-one functional on its $\ell^1(\R)$ span and extends to $X$ by Hahn--Banach in $V$. This gives $2^{\mathfrak c^V}$ distinct functionals in $V$, and coding their graphs gives the matching upper bound. The ccc preserves this cardinal. Theorem~\ref{mdl:rn-lift} and Proposition~\ref{mdl:rn-definability} inject the ground-model dual into $(X^*)^N$.
\end{proof}

\begin{proposition}\label{mdl:freiling}
Whenever $\tau$ is an uncountable cardinal of $V = L[A]$, the inner model $N = \HOD_{\R,A}^W$ satisfies $\Fr + \BL$.
\end{proposition}
\begin{proof}
Lifting any ground-model Banach limit from $V$ via Theorem~\ref{mdl:rn-lift} and Proposition~\ref{mdl:rn-definability} witnesses $N \models \BL$. For $\Fr$, let $f \in N$ satisfy its hypothesis (which is absolute between $N$ and $W$), defined uniquely from $A$, a real $r$, and ordinals, and choose $p \in G$ forcing this unique definition and the null-section hypothesis. Fix a ground-model countable support $S_0 \subseteq \tau$ for $p$ and a name $\dot r$, pick countably many distinct fresh coordinates $I = \{i_n : n \in \N\} \subseteq \tau \setminus S_0$, and let $\dot s = (\dot u_{i_n})_{n\in\N}$ be the sequence of uniform $[0,1]$ random reals read from $I$.

For each fixed $n\in\N$, the forcing maximum principle in $V$ supplies a real name $\dot C_n$ with ground-model countable support $T_n \subseteq \tau$ such that $p \Vdash \dot f(d_n(\dot s)) \subseteq B_{\dot C_n} \wedge m(B_{\dot C_n}) = 0$. Pick $j \in \tau \setminus (S_0 \cup I \cup T_n)$ and let $\pi$ transpose $i_n$ and $j$. Because $\pi$ fixes $p$, $\check A$, $\dot r$, $d_n(\dot s)$, and all ordinal parameters, unique definability gives $p \Vdash \pi\dot f = \dot f$ and hence $p \Vdash \dot f(d_n(\dot s)) \subseteq B_{\pi\dot C_n} \wedge m(B_{\pi\dot C_n}) = 0$. The condition $p$ and the name $\pi\dot C_n$ depend only on coordinates other than $i_n$. Over those coordinates, on $p$ the interpreted code is null, while $\dot s_n$ is an independent uniform coordinate. Fubini's theorem gives $p\Vdash\dot s_n\notin B_{\pi\dot C_n}$. This holds for every $n$, and $s=\dot s^G$ is coded by one real, so $s\in N$ witnesses $\Fr$.
\end{proof}

\begin{proposition}\label{mdl:no-ultrafilters}
Whenever $\tau$ is an uncountable cardinal of $V = L[A]$, neither $N = \HOD_{\R,A}^W$ nor any cut $H_\lambda^W \cap N$ ($\lambda > \mathfrak c^W$) contains a free ultrafilter on $\N$.
\end{proposition}
\begin{proof}
Suppose $U \in N$ were a free ultrafilter on $\N$, uniquely defined below $p \in G$ from $A$, a real name $\dot r$, and ordinals. Let $S\subseteq\tau$ be a countable ground-model support for both $p$ and $\dot r$. Choose $i \in \tau \setminus S$ and $q \leq p$ deciding membership in $\dot U$ of the $i$th random subset $A_i \subseteq \N$, say $q \Vdash \dot B \in \dot U$ where $\dot B \in \{\dot A_i, \N \setminus \dot A_i\}$. Letting $\tau_n$ flip all bits of coordinate $i$ at indices $\geq n$, $\tau_n$ is a measure-preserving automorphism fixing $p, \check A, \dot r$, and ordinals, while $\tau_n \dot B$ equals $\N \setminus \dot B$ modulo a finite set. Hence $\tau_n q \Vdash \N \setminus \dot B \in \dot U$. Approximating $q$ in measure by finite cylinder unions gives $m(q \triangle \tau_n q) \to 0$, so $q \wedge \tau_n q \neq 0$ for large $n$, a contradiction. The cut and $N$ have the same subsets of $\N$, so an ultrafilter in the cut would be an ultrafilter in $N$. For the corresponding splitting argument for ordinal-definable families, see Schilhan~\cite{SchilhanUF}.
\end{proof}

\subsection{Exact dual and power-set cardinalities in random inner models}
\label{mdl:random-cardinality-section}

In light of Proposition~\ref{mdl:nonunique}, bounding $\abs{(X^W)^* \cap N}^W$ from above requires counting ground-model Boolean truth-value maps rather than ground-model restrictions.

\begin{lemma}\label{mdl:fixed-support}
If $\tau$ is uncountable in $V$, $C \subseteq \tau$ is ground-model countable, and $b \in \mathbb B_\tau$ is invariant under every ground-model coordinate permutation of $\tau$ fixing $C$ pointwise, then $b \in \mathbb B_C$.
\end{lemma}
\begin{proof}
Choose a ground-model countable support $T \supseteq C$ of $b$ and a permutation $\pi$ of $\tau$ fixing $C$ pointwise with $(T \setminus C) \cap \pi[T \setminus C] = \varnothing$. Conditional independence over $\mathcal B_C$ and $\pi b = b$ imply $u = \mathbb E(\ind_b \mid \mathcal B_C) = \mathbb E(\ind_{b \cap \pi b} \mid \mathcal B_C) = u^2$ a.e., so $u$ is $\{0,1\}$-valued and $b = \{u = 1\} \in \mathbb B_C$.
\end{proof}

\begin{lemma}\label{mdl:truth-code}
Assume $\tau$ is uncountable in $V=L[A]$. Code reals by subsets of $\omega$, so a canonical name is the sequence of Boolean values of its bits. Fix a canonical real name $\dot r$ with countable support $S \subseteq \tau$, choose a countably infinite $I \subseteq \tau \setminus S$ in $V$, put $C = S \cup I$, and let $\mathcal T_C \in V$ be the set of canonical real names supported on $C$. For every formula $\psi$ and ordinal tuple $\vec\alpha$, the map
\[
  F_{\psi,\vec\alpha,\dot r} : \mathcal T_C \longrightarrow \mathbb B_C, \qquad
  F_{\psi,\vec\alpha,\dot r}(\sigma) = \bigl\|\psi(\sigma,\dot r,\check A,\check{\vec\alpha})\bigr\|_{\mathbb B_\tau},
\]
belongs to $V$ and, together with $G$ and $\dot r$, uniquely determines $\{x \in \R^W : W \models \psi(x,\dot r^G,A,\vec\alpha)\}$.
\end{lemma}
\begin{proof}
Every coordinate permutation fixing $C$ fixes $\sigma \in \mathcal T_C$, $\dot r$, $\check A$, and $\check{\vec\alpha}$, so Lemma~\ref{mdl:fixed-support} places $F_{\psi,\vec\alpha,\dot r}(\sigma) \in \mathbb B_C$, and Replacement in $V$ forms $F_{\psi,\vec\alpha,\dot r}$. For an arbitrary canonical real name $\sigma'$ with countable support $T \supseteq S$, choosing in $V$ a permutation $\pi$ fixing $S$ and mapping $T \setminus S$ into $I$ gives $\pi\sigma' \in \mathcal T_C$ and $\bigl\|\psi(\sigma',\dot r,\check A,\check{\vec\alpha})\bigr\| = \pi^{-1} F_{\psi,\vec\alpha,\dot r}(\pi\sigma')$, whose membership in $G$ decides whether $(\sigma')^G$ lies in the defined set.
\end{proof}

\begin{theorem}[Exact dual and power-set cardinalities in parameterized random models]\label{gap:parameter-random-exact}
Let $V = L[A] \models \mathsf{ZFC}$ where $A$ is a set of ordinals, let $\tau$ be any infinite cardinal of $V$, let $W = V[G]$ ($G \subseteq \mathbb B_\tau$ generic), and put $N = \HOD_{\R,A}^W$, $\delta = \mathfrak c^W$, and $\eta = (2^{\mathfrak c^V})^V$. Then, in $W$:
\[
  \delta = (\tau^{\aleph_0})^V, \qquad
  \abs{\mathcal P^N(\R)}^W = \abs{(\ell^\infty(\N))^{*N}}^W = \max(\delta, \eta).
\]
In the parameter-free case $V = L$ ($A = \varnothing$), $\eta = \omega_2^L$, giving $\abs{\mathcal P^N(\R)}^W = \abs{(\ell^\infty(\N))^{*N}}^W = \max(\delta,\omega_2^L)$.
\end{theorem}
\begin{proof}
Since $\tau \geq \omega$, $(\tau^{\aleph_0})^V \geq (2^{\aleph_0})^V = \mathfrak c^V$, so $\abs{\mathbb B_\tau}^V \leq (\tau^{\aleph_0})^V \cdot \mathfrak c^V = (\tau^{\aleph_0})^V$. The countable chain condition bounds the number of canonical real names by $(\tau^{\aleph_0})^V$, while distinct coordinates $i<\tau$ give distinct reals $r_i$ in $W$. Coding the sequence $(r_{s(n)})_{n\in\omega}$ by a real therefore gives an injection of $(\tau^\omega)^V$ into $\R^W$. Since ccc forcing preserves cardinals, $\delta=(\tau^{\aleph_0})^V$.

Assume first that $\tau$ is uncountable in $V$. For each fixed canonical real name $\dot r$ (at most $\delta$ choices), the sets $\mathcal T_C$ and $\mathbb B_C$ of Lemma~\ref{mdl:truth-code} each have $V$-cardinality $\mathfrak c^V$, so there are at most $((\mathfrak c^V)^{\mathfrak c^V})^V = (2^{\mathfrak c^V})^V = \eta$ ground-model maps $\mathcal T_C \to \mathbb B_C$. For each $\dot r$, fix its support and the auxiliary set $I$ using the ground-model well-order. Lemma~\ref{mdl:truth-code} reconstructs each definable set from $G$, $\dot r$ and one such map, independently of the formula and ordinal parameters used to obtain it. Thus $\abs{\mathcal P^N(\R)}^W \leq \delta \cdot \eta = \max(\delta,\eta)$. If instead $\tau = \omega$, $N = W = L[A,g]$ with $\abs{\mathbb B_\omega}^V = \mathfrak c^V$, so ccc nice-name counting gives $\delta = \mathfrak c^W = \mathfrak c^V$ and $(2^{\mathfrak c^W})^W = \eta$.

Finally, coding functional graphs on $X = \ell^\infty(\N)$ as subsets of $\R$ gives $\abs{X^{*N}}^W \leq \abs{\mathcal P^N(\R)}^W$, scalar multiples $x \mapsto t x_0$ ($t \in \R^W$) give $\abs{X^{*N}}^W \geq \delta$, and Lemma~\ref{mdl:random-dc} gives $\abs{X^{*N}}^W \geq \eta$, establishing $\abs{\mathcal P^N(\R)}^W = \abs{X^{*N}}^W = \max(\delta,\eta)$.
\end{proof}

\begin{corollary}\label{mdl2:parameter-cuts}
In the setting of Theorem~\ref{gap:parameter-random-exact}, let $\lambda > \delta$ be a regular cardinal of $W$ and $M_\lambda = H_\lambda^W \cap N$. Then $M_\lambda \models \B$ (and when $\tau > \omega$, $M_\lambda \models \Fr + \BL$ with no free ultrafilter on $\N$), and
\[
  M_\lambda \models \Dual(\ell^\infty(\N)) \longleftrightarrow M_\lambda \models \Pow(\R) \longleftrightarrow \lambda > \max(\delta,\eta).
\]
In particular, in the cut $H_{\kappa^+}^W \cap N$ with $\kappa \geq \delta$, $\Dual(\ell^\infty(\N))$ and $\Pow(\R)$ both hold if $\eta \leq \kappa$ and both fail if $\eta > \kappa$.
\end{corollary}
\begin{proof}
Lemma~\ref{mdl:cut} gives $\B$. All individual subsets of $\R$ and all functional graphs on $X$ that belong to $N$ have hereditary $W$-size at most $\delta$. Their two collections in $N$ thus have hereditary size $\max(\delta,\eta)$ by Theorem~\ref{gap:parameter-random-exact}. Each belongs to $M_\lambda$ exactly when that cardinal is less than $\lambda$. For $\tau>\omega$, Proposition~\ref{mdl:no-ultrafilters} applies. The Banach limit of Proposition~\ref{mdl:freiling} has hereditary size at most $\delta$. For a function $f$ in the cut, the null-section hypothesis and its conclusion are absolute between the two models, since all sequences of reals and all Borel codes are shared. Thus $\Fr$ descends as well.
\end{proof}

\begin{remark}\label{rem:parameter-random-threshold}
The thresholds agree even when $\eta>\delta$. In that case the cut $H_{\delta^+}^W\cap N$ contains the graph of each individual functional from $N$, while the collection of these graphs has size $\eta$ in $W$.
\end{remark}

\begin{theorem}\label{mdl:freiling-consistency}
Relative to $\Con(\mathsf{ZFC})$, both $\mathsf{ZF} + \DC + \Fr + \BL$ and
\[
  \B + \Fr + \BL + \neg\Pow(\R) + \neg\Dual(\ell^\infty(\N)) + \textnormal{``there is no free ultrafilter on }\N\textnormal{''}
\]
are consistent. In the latter model, $\Iter_2(c_0(\N))$ holds while $\Iter_3(c_0(\N))$ fails.
\end{theorem}
\begin{proof}
Take $V = L$ ($A = \varnothing$) and $\tau = \omega_1^L$ in Corollary~\ref{mdl2:parameter-cuts}: then $\delta = \omega_1^W$ and $\eta = \omega_2^L = \omega_2^W$, so $N = \HOD_\R^W \models \mathsf{ZF} + \DC + \Fr + \BL$ and $M_{\omega_2^W} = H_{\omega_2^W}^W \cap N$ satisfies all stated properties.
\end{proof}

\subsection{Realization of the three global completion--duality profiles}
\label{mdl2:global-section}

\begin{theorem}[Complete global separation of $\BC$ and $\BD$]\label{mdl2:three-profiles}
Relative to $\Con(\mathsf{ZFC})$, each of the truth-value pairs
\[
   (\BC,\BD)=(1,0),\quad (0,1),\quad (0,0)
\]
is realized in a model of $\B+\Fr+\BL+\neg\AxPow$ with no free ultrafilter on $\N$. The $(1,0)$ and $(0,0)$ models satisfy $\neg\Pow(\R)$. The $(0,1)$ model satisfies $\BD\wedge\BCE$ (hence $\BO$, $\BK$, $\BN$, and $\BPow$) and admits every finite power-set and continuous-dual iterate of every Banach space. By Corollary~\ref{fnd:universal-duals} and Proposition~\ref{bop:cut-exponentiation}(i), these exhaust all non-$\AxPow$ truth-value profiles for $(\BC,\BD)$, as well as for $(\BC,\BO)$, $(\BC,\BK)$, $(\BC,\BN)$, and $(\BC,\BPow)$.
\end{theorem}
\begin{proof}
For $(1,0)$, take the model $M_{\omega_2^W} = H_{\omega_2^W}^W \cap \HOD_\R^W$ over $V = L$ with $\tau = \omega_1^L$ from Theorem~\ref{mdl:freiling-consistency}: here $\kappa = \omega_1^W$ satisfies $(\kappa^{\aleph_0})^W = \kappa$, so Proposition~\ref{bop:cut-exponentiation}(ii) gives $\BC$, while $\neg\Dual(\ell^\infty(\N))$ gives $\neg\BD$.

For $(0,1)$, keep the same $W = L[G]$ ($\tau = \omega_1^L$) and $N = \HOD_\R^W$, choose $\lambda = \beth_\omega^W$ ($\cf^W(\lambda) = \omega$), and put $M = H_{\lambda^+}^W \cap N$. Theorem~\ref{glob:strong-limit-cut} yields $\BD$, $\BO$, all finite power-set and dual iterates of Banach carriers, $\neg\BC$, and $\neg\AxPow$, while Corollary~\ref{mdl2:parameter-cuts} supplies $\Fr + \BL$ and the absence of free ultrafilters.

For $(0,0)$, start in $L$, set $\lambda = \aleph_\omega^L$ and $\theta = \lambda^+ = \aleph_{\omega+1}^L$, and force over $L$ with $\Add(\omega_1,\theta)$ (countable partial functions $\theta \times \omega_1 \to 2$). Because $L \models \mathsf{GCH}$, $\Add(\omega_1,\theta)$ is countably closed and $\omega_2$-cc, preserving all cardinals and cofinalities, adding no reals, and yielding $V = L[A]$ ($A \subseteq \Ord$ coding the generic) with $\mathfrak c^V = \omega_1$ and $\eta = (2^{\omega_1})^V = (\theta^{\omega_1})^L = \theta = \lambda^+$. Force next over $V$ with $\mathbb B_{\omega_1^V}$ to obtain $W = V[G]$ and $N = \HOD_{\R,A}^W$. By Theorem~\ref{gap:parameter-random-exact}, $\delta = \mathfrak c^W = \omega_1 < \lambda < \lambda^+ = \eta$ and $\cf^W(\lambda) = \omega$. In the cut $M = H_{\lambda^+}^W \cap N$, Corollary~\ref{mdl2:parameter-cuts} gives $\B + \Fr + \BL$, no free ultrafilter on $\N$, and---since $\eta = \lambda^+ > \lambda$---$\neg\Dual(\ell^\infty(\N)) + \neg\Pow(\R)$, hence $\neg\BD$. Further, $(\lambda^{\aleph_0})^W > \lambda$ by K\"onig's theorem, so Proposition~\ref{bop:cut-exponentiation}(ii) gives $\neg\BC$.

All three models satisfy $\BCE$ by Proposition~\ref{bop:cut-exponentiation}(i). Thus each realizes the same pair of truth values when $\BD$ is replaced by $\BO$, $\BK$, $\BN$ or $\BPow$ (Theorem~\ref{bop:global-equivalence}). Conversely, any of those four principles implies $\BD$, and $\BC\wedge\BD$ implies $\AxPow$ by Corollary~\ref{fnd:universal-duals}. This excludes the fourth pair in every model of $\B+\neg\AxPow$.
\end{proof}

\section[The Solovay selective-ultrafilter extension and open problems]{The Solovay selective-ultrafilter extension\\and open problems}
\label{uf:section}

We next adjoin a selective ultrafilter to the Solovay model. In the cut considered here, $\Pow(\R)$ fails. The existence of $\ell^\infty(\N)^*$ is equivalent to a cardinal bound on the residual Banach limits.

\subsection{Identification and regularity of \texorpdfstring{$N_U = L(\R)[U]$}{N\_U = L(R)[U]}}

Work over $L$ assuming a strongly inaccessible cardinal $\kappa$ in $L$. Let $V_0 = L[G]$ for $G \subseteq \Coll(\omega,{<}\kappa)$ generic, force over $V_0$ with $\mathbb Q = ([\omega]^\omega, \subseteq^*)$ to adjoin a generic selective ultrafilter $U$ on $\omega$, and put
\[
  \Omega = V_0[U], \qquad
  N_U = \HOD_{\R,U}^\Omega, \qquad
  M_U = H_{\kappa^+}^\Omega \cap N_U,
\]
allowing $U$ as a single fixed parameter in $N_U$. Unless marked otherwise, external cardinalities are computed in $\Omega$.

\begin{proposition}\label{uf:baseline}
In $\Omega$, $\mathfrak c = \kappa$ and $2^\kappa = \kappa^+$. The inner model $N_U$ is closed under $\Omega$-countable sequences and satisfies $\mathsf{ZF} + \DC + \BL$, while $M_U \models \B + \BL + \neg\Pow(\R)$. Writing $\mathcal D_U = (\ell^\infty(\N))^{*N_U}$, one has $\kappa \leq \abs{\mathcal D_U}^\Omega \leq \kappa^+$ and
\[
  M_U \models \Dual(\ell^\infty(\N)) \quad\Longleftrightarrow\quad \abs{\mathcal D_U}^\Omega = \kappa.
\]
\end{proposition}
\begin{proof}
In $V_0$, $\omega_1^{V_0} = \mathfrak c^{V_0} = \kappa$ and $(2^\kappa)^{V_0} = \kappa^+$. Countable closure of $\mathbb Q$ adds no countable ordinal sequences, so $\kappa=\omega_1$ is preserved. Since $\abs{\mathbb Q}=\kappa$, the forcing is $\kappa^+$-cc. Its nice names for subsets of $\kappa$ are coded by subsets of $\kappa\times\mathbb Q$ in $V_0$, of which there are $\kappa^+$. This preserves both $\kappa^+$ and $2^\kappa=\kappa^+$. For a countable ordinal sequence $s$ in $\Omega$, we thus have $s\in V_0$. The $\kappa$-cc of the collapse and regularity of $\kappa$ in $L$ bound the possible values at all its coordinates by a set $D\in L$ of $L$-size $<\kappa$. The increasing enumeration $e:\xi\to D$ is constructible and $\xi<\kappa$ is countable in $V_0$. A real codes a well-order of type $\xi$ together with the entries of $e^{-1}\circ s$ in that presentation. Its order collapse and the constructible parameter $e$ recover $s$ in $\Omega$. Merging definition codes as in Lemma~\ref{mdl:random-dc} proves countable-sequence closure of $N_U$ and hence $N_U \models \DC$. The Ces\`aro composition $\nu_U \circ C$ belongs to $M_U$ and witnesses $\BL$, Lemma~\ref{mdl:cut} gives $M_U \models \B$, well-order codes $A_S$ ($S \in \mathcal P(\kappa)^L$) give $\abs{\mathcal P^{N_U}(\R)}^\Omega = \kappa^+$ and $M_U \models \neg\Pow(\R)$ as in Proposition~\ref{mdl:solovay-cut}, and Proposition~\ref{bop:relative-cut-criterion}(ii) yields $M_U \models \Dual(\ell^\infty(\N)) \Leftrightarrow \abs{\mathcal D_U}^\Omega \leq \kappa$.
\end{proof}

Write $W=\HOD_\R^{V_0}=L(\R)^{V_0}=L(\R)^\Omega$. The first equality uses the definable closure of the Solovay model over its ground model and reals~\cite[Lemma~2.20]{BannisterBasak2026}, since every ground-model parameter here is constructible. The second holds because $V_0$ and $\Omega$ have the same reals and ordinals.

\begin{theorem}[Identification of $N_U$]\label{uf:identification}
The ultrafilter $U$ is $\mathbb Q$-generic over $W = L(\R)^\Omega$, and $N_U = W[U] = L(\R)[U]$.
\end{theorem}
\begin{proof}
Sharing all reals gives $\mathbb Q^W = \mathbb Q^{V_0}$, so $U$ is $\mathbb Q$-generic over $W$, and recursive evaluation of $W$-names inside $N_U$ (which contains $W$ and $U$) yields $W[U] \subseteq N_U$. For the reverse inclusion, induct externally in $\Omega$ on $\operatorname{rank}(a)$ for $a \in N_U$. By inductive hypothesis and Collection in $\Omega$, choose $\beta \in \Ord$ such that every $b \in a$ admits a $\mathbb Q$-name in $W \cap V_\beta^{V_0}$. Pick a formula $\varphi$, $r \in \R$, and $\vec\alpha \in \Ord^{<\omega}$ uniquely defining $a$ in $\Omega$ from $U$, and form in $V_0$ the $\mathbb Q$-name
\[
  \begin{aligned}
  \sigma=\{(\tau,p) :{}& \tau\in W\cap V_\beta^{V_0}\text{ is a }\mathbb Q\text{-name},\ p\in\mathbb Q,\\
   &p\Vdash_{\mathbb Q}^{V_0}\exists z\,
       (\varphi(z,\check r,\dot U,\check{\vec\alpha})\land\tau\in z)\}.
  \end{aligned}
\]
For the fixed formula, the forcing relation in this definition is definable over $V_0$. The name $\sigma$ is therefore ordinal-definable there from $r$, and each of its pairs belongs to the transitive model $W$, since both the name and the condition do. Hence $\sigma\in\HOD_\R^{V_0}=W$. If $(\tau,p)\in\sigma$ and $p\in U$, uniqueness of $a$ in $\Omega$ gives $\tau^U\in a$. Conversely, a $W$-name $\tau\in V_\beta^{V_0}$ for any $b\in a$ is included with some $p\in U$ by the truth lemma in $V_0[U]$. Thus $\sigma^U=a$.
\end{proof}

\begin{corollary}\label{uf:regularity}
Both $N_U$ and $M_U$ satisfy the Perfect Set Property, the Open Coloring Axiom for subsets of real-coded Polish spaces, and $\neg\WO(\R)$.
\end{corollary}
\begin{proof}
Di~Prisco and Todorcevic~\cite[Theorem~5.1 and Corollary~5.3]{DiPriscoTodorcevic1998} prove OCA and the Perfect Set Property in $L(\R)[U]$. For a subset $Y$ of a real-coded Polish space and an open coloring $K$ of pairs, their OCA gives either a nonempty perfect $P\subseteq Y$ with $[P]^2\subseteq K$, or a countable cover $(Y_n)$ of $Y$ with $[Y_n]^2\cap K=\varnothing$ for all $n$. A code for $P$ is a real, and the graph of such a sequence $(Y_n)$ has hereditary size at most $\kappa$ in $\Omega$. Both kinds of witnesses belong to $M_U$ when they belong to $N_U$. Sharing all reals also makes the perfect-set and countability witnesses absolute. In $N_U$, a well-order of the reals would yield a Bernstein set by recursion through the perfect-set codes, contradicting the Perfect Set Property. The cut has the same individual subsets of $\R$ as $N_U$, so any well-order of $\R$ in the cut would remain a well-order in $N_U$.
\end{proof}

\subsection{Residual-band cardinality, internal \texorpdfstring{$\kappa^+$}{kappa+}-sequences, and P-point null sets}

\begin{proposition}\label{uf:residual-cardinality}
The operation-tree band $\Gamma_U = \Gamma_{\nu_U}$ has external size $\kappa$ and belongs to $M_U$. Writing $\mathcal R_U^{N_U}$ for the set of residual Banach limits in $N_U$,
\[
  \abs{\mathcal D_U}^\Omega = \max\bigl(\kappa, \abs{\mathcal R_U^{N_U}}^\Omega\bigr), \qquad
  M_U \models \Dual(\ell^\infty(\N)) \Longleftrightarrow \abs{\mathcal R_U^{N_U}}^\Omega \leq \kappa.
\]
\end{proposition}
\begin{proof}
Sharing $\R$ and $U$ makes $\Gamma_U$ absolute between $N_U$ and $\Omega$, with $\abs{\Gamma_U}^\Omega = \mathfrak c^\Omega = \kappa$ and $\Gamma_U \in M_U$. Applying the five-parameter representation~\eqref{band:five-param} of Theorem~\ref{band:collection} inside $N_U$ gives $\abs{\mathcal D_U}^\Omega = \max\bigl(\kappa, \abs{\mathcal R_U^{N_U}}^\Omega\bigr)$, and Proposition~\ref{uf:baseline} gives the equivalence.
\end{proof}

\begin{lemma}\label{uf:small-band}
For any set $H \in N_U$ of positive functionals on $X$ with $\abs{H}^\Omega \leq \kappa$, the projection band $B(H)$ generated by $H$ inside $N_U$ satisfies $\abs{B(H)}^\Omega \leq \kappa$.
\end{lemma}
\begin{proof}
By Lemma~\ref{band:dominated}, every $\varphi \in N_U$ with $\abs{\varphi} \leq \mu$ ($\mu \geq 0$) is a norm limit of differences of $\mu \circ M_{h_n}$ for sequences $(h_n) \in (X^\N)^{N_U}$, of which there are $\kappa^{\aleph_0} = \kappa$. Hence $\abs{[-\mu,\mu]^{N_U}}^\Omega \leq \kappa$. There are at most $\kappa$ finite positive linear combinations of members of $H$. The union of the intervals $[-\nu,\nu]$ over these combinations $\nu$ is the generated ideal $I$ in $N_U$, so $\abs I^\Omega\leq\kappa$. Its norm closure is again an ideal: if $0\leq y\leq x$ and $x_n\in I$ tends to $x$, then $y\wedge\abs{x_n}\in I$ and $\norm{y-y\wedge\abs{x_n}}\leq\norm{x-x_n}$. The maximal-mass construction of Theorem~\ref{band:projection} applies in $N_U$ to this norm-closed ideal and makes it a projection band. Every band containing $H$ contains $I$ and is norm closed, so this closure is $B(H)$. By $\DC$ in $N_U$ every member of the closure is the limit of a sequence in $I$. Externally there are at most $\kappa^{\aleph_0}=\kappa$ such sequences.
\end{proof}

\begin{theorem}[{Internal disjoint-sequence criterion in $L(\R)[U]$}]\label{uf:long-sequence}
Let $\theta = (\kappa^+)^\Omega$. Then $\abs{\mathcal D_U}^\Omega = \kappa^+$ (i.e., $M_U \models \neg\Dual(\ell^\infty(\N))$) if and only if there exists inside $N_U = L(\R)[U]$ a $\theta$-sequence $(L_\alpha)_{\alpha<\theta}$ of pairwise lattice-disjoint residual Banach limits in $\mathcal R_U$ (satisfying $\norm{L_\alpha - L_\beta} = 2$ for $\alpha \neq \beta$).
\end{theorem}
\begin{proof}
Sufficiency is immediate from $\abs{\mathcal D_U}^\Omega \leq \kappa^+$. Conversely, assume $\abs{\mathcal D_U}^\Omega = \kappa^+$. Inside $N_U$, the model $L(\R)$ has the same constructible hierarchy over the reals as $W$. Every name in it is definable there from ordinals and finitely many reals, by the construction of $L(\R)$. By Theorem~\ref{uf:identification}, every element of $N_U$ is the evaluation of such a name at $U$. Thus $N_U = \HOD_{\R,U}^{N_U}$. Work in $\Omega$ to count the normalized positive functionals. If there were at most $\kappa$ of them, their nonnegative scalar multiples and the differences of such multiples would number at most $\kappa$, contradicting Jordan decomposition and $\abs{\mathcal D_U}^\Omega=\kappa^+$. By the preceding identification each such functional is ordinal-definable in $N_U$ from $U$ and a single real. The union of $\kappa$ sets of external size at most $\kappa$ still has size at most $\kappa$ in $\Omega$. Thus there is a real $r$ for which $P_r = \{\mu \in \mathcal D_U : \mu \geq 0,\ \mu(\ind) = 1,\ \mu \in \OD_{U,r}^{N_U}\}$ has $\abs{P_r}^\Omega = \kappa^+$. Canonical $\OD_{U,r}^{N_U}$ rank-satisfaction codes equip $P_r$ with an internal well-ordering inside $N_U$.

Work by transfinite recursion of length $\theta$ in $N_U$. At stage $\alpha < \theta$, set $H_\alpha = \Gamma_U^+ \cup \{\eta_\beta : \beta < \alpha\}$. If $P_r \setminus B(H_\alpha) \neq \varnothing$, let $\mu_\alpha$ be its internally least member, project $\mu_\alpha$ off $B(H_\alpha)$, and normalize the nonzero remainder to define $\eta_\alpha$ (setting $\eta_\alpha = 0$ if empty). Externally, for every $\alpha < \theta$, $\abs{H_\alpha}^\Omega \leq \kappa$ implies $\abs{B(H_\alpha)}^\Omega \leq \kappa < \kappa^+ = \abs{P_r}^\Omega$ by Lemma~\ref{uf:small-band}, so the empty case never occurs and $(\eta_\alpha)_{\alpha<\theta}$ are pairwise disjoint free states in $\Gamma_U^d$. Set $L_\alpha=\eta_\alpha\circ T$. Theorem~\ref{band:collection} gives $L_\alpha\in\mathcal R_U$ and $L_\alpha\circ J=\eta_\alpha$. If $0\leq\rho\leq L_\alpha,L_\beta$ for $\alpha\neq\beta$, then $\rho\circ J\leq\eta_\alpha,\eta_\beta$, so $\rho\circ J=0$. Since $J\ind=\ind$, also $\rho(\ind)=0$, hence $\rho=0$. The $L_\alpha$ are therefore pairwise disjoint and their mutual distances are $2$.
\end{proof}

\begin{proposition}\label{uf:null-sets}
In $\B$, if $U$ is a free P-point ultrafilter on $\N$, $(h_n : \N \to \N)_{n\in\N}$ is any sequence of maps, and $\eta$ is a free state satisfying $\eta \perp \nu_{h_{n*} U}$ for all $n \in \N$ (in particular, any residual free state $\eta \in \Gamma_U^d$), then there exists a single $B \in U$ such that $\eta(h_n[B]) = 0$ for every $n \in \N$.
\end{proposition}
\begin{proof}
Since $(\eta \wedge \nu)(\N) = \inf_{A\subseteq\N} (\eta(A) + \nu(\N \setminus A)) = 0$ for $\nu = \nu_{h_{n*} U}$, for each $n,k\in\N$ there exists $A_{n,k}\in h_{n*}U$ with $\eta(A_{n,k})<2^{-k}$. Use countable choice on $\mathcal P(\N)$ to choose the array. Because $U$ is a P-point and $h_n^{-1}[A_{n,k}] \in U$, some $B \in U$ satisfies $B \subseteq^* h_n^{-1}[A_{n,k}]$ for all $n,k$. Finiteness of $h_n[B] \setminus A_{n,k}$ and freeness of $\eta$ give $\eta(h_n[B]) \leq \eta(A_{n,k}) < 2^{-k}$ for all $k$, hence $\eta(h_n[B]) = 0$. Finally, $\nu_{h_* U}(x) = \nu_U((x_{h(j)})_j) \in \Gamma_U$, so $\eta \in \Gamma_U^d$ implies $\eta \perp \nu_{h_{n*} U}$.
\end{proof}

\begin{remark}
For a free state $\eta$, every infinite subset of $\N$ contains an infinite $\eta$-null subset~\cite[Lemma~3.1]{BNSRandom}. Its null ideal therefore has orthogonal ideal $\mathrm{Fin}$. It need not be a P-ideal. For example, identify $\N^2$ with $\N$ and take the iterated ultrafilter state associated with $U\otimes U$, obtained by taking $U$-limits of rows and then a $U$-limit of their values. This state lies in $\Gamma_U$. Each vertical fiber is null, but any set containing each fiber modulo finitely many points has mass one. The P-ideal theorem of Di~Prisco and Todorcevic~\cite[Theorem~5.5]{DiPriscoTodorcevic1998} therefore has an additional hypothesis. Related questions in the same model concern the generation of its ultrafilters~\cite[Conjecture~3.22]{FNSUltrafilters} and the cardinalities of ultraproducts of finite sets~\cite{KowalczykUltraproducts}.
\end{remark}

\subsection{The third-dual problem and scope of the classifications}
\label{open:section}

Theorem~\ref{an:fourth} establishes $\Iter_4(c_0(\N)) \leftrightarrow \neg\BL$ over $\B + \neg\Pow(\R)$, while $\Iter_2(c_0(\N))$ holds unconditionally in $\B$. Whether the third dual $X^* = \ell^\infty(\N)^*$ already forces $\Pow(\R)$ in the presence of a Banach limit is the following open question.

\begin{question}[The third-dual problem]\label{open:third}
Does $\B + \BL + \Dual(\ell^\infty(\N))$ imply $\Pow(\R)$ (equivalently, does $\Iter_3(c_0(\N)) \leftrightarrow \neg\BL$ hold over $\B + \neg\Pow(\R)$)? Does the implication hold over $\B + \Fr + \BL$?
\end{question}

Two restrictions on a counterexample follow from the preceding results.
\begin{enumerate}
\item Under $\HB$ or $\WO(\R)$, the answer is affirmative (Theorem~\ref{fnd:finite-hierarchy} and Proposition~\ref{an:wellordered-reals}). Any countermodel must violate $\HB_X$, contain a nonextendible functional on an uncomplemented $\ell^1(\R) \subseteq \ell^\infty(\N)$ together with a free filter $\mathcal G$ on $\N$ for which the quotient $E_{\mathcal G}$ of $\ell^\infty(\N)/c_0(\N)$ is nonzero and has trivial dual (Theorem~\ref{an:missing-pattern}), and collect $\mathcal R_\lambda$ as a set (Theorem~\ref{band:collection}).
\item In the parameterized random models over $L[A]$, both collections enter the cut $H_\lambda^W\cap\HOD_{\R,A}^W$ at $\lambda>\max(\delta,\eta)$ for regular $\lambda>\delta$ (Corollary~\ref{mdl2:parameter-cuts}). In the Solovay cut $M_U$, $\BL$ holds and $\Pow(\R)$ fails. There $\Dual(X)$ holds exactly when $L(\R)[U]$ contains no $\kappa^+$-sequence of pairwise disjoint residual Banach limits (Proposition~\ref{uf:residual-cardinality} and Theorem~\ref{uf:long-sequence}). In the ambient model $\Omega$, Proposition~\ref{band:external-large} supplies such a sequence.
\end{enumerate}

Question~\ref{bop:remaining-question} asks whether $\BD$ implies $\BCE$ over $\B$. Theorem~\ref{bop:SVC-real-closure} gives $\BCE$ under $\SVC(\R)$, and Corollary~\ref{cor:hod-cuts-bce} verifies this hypothesis in the specified cuts of $\HOD_{\R,A}^W$. Theorem~\ref{thm:analytic-strong-limit-bce} gives a second sufficient condition, a strong-limit cutoff at which the reals of the inner model are externally uncountable. The unrestricted implication remains open.

\appendix

\section{Finite projection constants for independent sign systems}
\label{an:projection-appendix}

The independent sign family $(u_r)_{r\in\R} \subseteq \{-1,1\}^\N$ of Corollary~\ref{fnd:real-independent-family} embeds $\ell^1(\R)$ isometrically into $\ell^\infty(\N)$. Finite group averaging gives the least projection norm for each finite subsystem. As the number of signs grows, this norm tends to infinity, ruling out a bounded projection onto the full copy of $\ell^1(\R)$.

\begin{proposition}\label{an:projection-constant}
In $\B$, let $u_1,\dots,u_m \in \{-1,1\}^\N$ ($m \geq 1$) realize every sign pattern in $G_m = \{-1,1\}^m$. Among all bounded linear operators $R : \ell^\infty(\N) \to \ell^1_m$ satisfying $R(u_j) = e_j$ for $1 \leq j \leq m$, the minimum operator norm is
\[
  \lambda_m = 2^{-m} \sum_{k=0}^m \binom{m}{k} \abs{m - 2k} \geq \sqrt{\frac{m}{3}}.
\]
\end{proposition}
\begin{proof}
Let $s_j(\sigma) = \sigma_j$ on $G_m$. The map $I : \ell^\infty(G_m) \to \ell^\infty(\N)$, $(If)(n) = f(u_1(n),\dots,u_m(n))$, is a linear isometry satisfying $I s_j = u_j$, so $R_0 = R \circ I$ satisfies $R_0 s_j = e_j$ and $\norm{R_0} \leq \norm{R}$. Defining isometries $(A_\tau f)(\sigma) = f(\tau\sigma)$ on $\ell^\infty(G_m)$ and $D_\tau a = (\tau_j a_j)_{j=1}^m$ on $\ell^1_m$ for $\tau \in G_m$, finite group averaging produces
\[
  Q = 2^{-m} \sum_{\tau \in G_m} D_\tau R_0 A_\tau, \qquad
  Q s_j = e_j,\quad \norm{Q} \leq \norm{R_0},\quad Q A_\tau = D_\tau Q.
\]
Writing $(Qf)_j = \sum_{\sigma\in G_m} c_j(\sigma) f(\sigma)$, equivariance $c_j(\tau\sigma) = \tau_j c_j(\sigma)$ and $Q s_j = e_j$ force $c_j(\sigma) = 2^{-m}\sigma_j$. Hence
\[
  \norm{Q} = \max_{\eta \in G_m} 2^{-m} \sum_{\sigma \in G_m} \abs[\bigg]{\sum_{j=1}^m \eta_j \sigma_j}
  = 2^{-m} \sum_{\sigma \in G_m} \abs[\bigg]{\sum_{j=1}^m \sigma_j} = \lambda_m
\]
(attained at $f(\sigma) = \sgn\bigl(\sum_{j=1}^m \sigma_j\bigr)$, assigning $1$ at $0$), proving $\norm{R} \geq \lambda_m$. On the uniform probability space $G_m$, $S_m(\sigma) = \sum_{j=1}^m \sigma_j$ has moments $\mathbb E[S_m^2] = m$ and $\mathbb E[S_m^4] = 3m^2 - 2m$, so H\"older's inequality yields
\[
  \lambda_m = \mathbb E\bigl[\abs{S_m}\bigr] \geq \frac{(\mathbb E[S_m^2])^{3/2}}{(\mathbb E[S_m^4])^{1/2}} = \frac{m^{3/2}}{(3m^2 - 2m)^{1/2}} \geq \sqrt{\frac{m}{3}}.
\]
For the upper bound, define $Q$ by the coefficient formula $c_j(\sigma)=2^{-m}\sigma_j$ above. Selecting for each $\sigma \in G_m$ the least $n_\sigma \in \N$ with $(u_1(n_\sigma),\dots,u_m(n_\sigma)) = \sigma$ defines $\widetilde R(x) = Q((x_{n_\sigma})_{\sigma\in G_m})$ satisfying $\widetilde R(u_j) = e_j$ and $\norm{\widetilde R} = \lambda_m$.
\end{proof}

\begin{corollary}\label{an:independent-uncomplemented}
In $\B$, let $(u_r)_{r\in\R} \subseteq \{-1,1\}^\N$ be the independent sign family of Corollary~\ref{fnd:real-independent-family}. Then $Y = \overline{\spanr}\{u_r : r \in \R\} \subseteq \ell^\infty(\N)$ is isometric to $\ell^1(\R)$ and admits no bounded linear projection from $\ell^\infty(\N)$ onto $Y$.
\end{corollary}
\begin{proof}
Let $\iota : \ell^1(\R) \to Y$ be the canonical isometry $\iota(b) = \sum_{r\in\R} b_r u_r$. Composing $\iota^{-1} \circ P$ for any hypothetical bounded projection $P : \ell^\infty(\N) \to Y$ with coordinate restriction onto $m$ distinct indices $r_1,\dots,r_m \in \R$ would yield $\norm{P} \geq \lambda_m \geq \sqrt{m/3}$ for every $m \geq 1$ by Proposition~\ref{an:projection-constant}.
\end{proof}

\begin{corollary}\label{an:no-linear-selector}
In $\B$, define $f_a(\iota b) = \sum_{r\in\R} a_r b_r$ on $Y$ for $a \in c_{00}(\R)$ and $b \in \ell^1(\R)$. There exists no linear set map $a \mapsto \Phi_a$ assigning to each $a \in c_{00}(\R)$ a bounded linear extension $\Phi_a$ of $f_a$ to $\ell^\infty(\N)$ satisfying $\norm{\Phi_a} \leq C\norm{a}_\infty$ for a uniform constant $C < \infty$.
\end{corollary}
\begin{proof}
For any distinct $r_1,\dots,r_m \in \R$, $R_m x = (\Phi_{e_{r_j}}(x))_{j=1}^m$ would satisfy $R_m(u_{r_j}) = e_j$ and $\norm{R_m} = \max_{\eta\in G_m} \norm{\Phi_{\sum_{j=1}^m \eta_j e_{r_j}}} \leq C$, whereas Proposition~\ref{an:projection-constant} gives $\norm{R_m}\geq\lambda_m\geq\sqrt{m/3}$ for every $m$. This contradicts $C<\infty$.
\end{proof}

\clearpage
\section{Set-existence and compactness criteria}
\label{over:section}

In Table~\ref{tab:classifications}, $1\le p<\infty$ for coordinate spaces, $X=\ell^\infty(\N)$, and $H=\ell^2(\R)$ unless specified. The classes $\mathcal F$ and $\mathcal L$ consist of free states and Banach limits on $X$, respectively. For a given free state $\lambda$, $F_\lambda$ and $L_\lambda$ are the free states and Banach limits in $\Gamma_\lambda$. Weak and weak$^*$ compactness use the base~\eqref{fnd:evaluation-base}.

\begingroup
\footnotesize
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.09}
\begin{center}
\captionof{table}{Set existence and compactness over $\B$.}\label{tab:classifications}
\smallskip
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.51\linewidth}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{\dimexpr.18\linewidth-4\tabcolsep\relax}@{}}
\toprule
Assertion & Criterion & Result \\ \midrule
\multicolumn{3}{@{}l}{\emph{Completions, coordinate spaces, and global principles}} \\*
$c_0(I)$ or $\ell^p(I)$ exists; $c_{00}(I)$ embeds isometrically and linearly into a Banach space in the corresponding norm & $I^\omega$ exists & \ref{coord:formation} \\
$\ell^\infty(I)$ exists; full dual of $(c_{00}(I),\|\cdot\|_1)$; $\Dual(\ell^1(I))$ when $I^\omega$ exists & $\Pow(I \times \omega)$ & \ref{fnd:c00-power}, \ref{coord:dualities} \\
Universal Banach completion ($\BC$) & $\CE$ ($\forall I,\ I^\omega$ exists) & \ref{fnd:completion} \\
Universal normed-space duals ($\ND$), or $\BC \wedge \BD$ & $\AxPow$ (general Power Set) & \ref{fnd:universal-duals} \\
Completion of $c_{00}(\N,E)$ in an $\ell^p$ or supremum norm, or existence of $\Comp(E)$ ($E$ Banach) & $E^\omega$ exists & \ref{bop:selfsum-hyperspace} \\
Universal Banach operator ideals ($\BO$, $\BK$, or $\BN$) & $\BD \wedge \BCE$, equivalently $\BPow$ & \ref{bop:global-equivalence} \\
Countable powers of all Banach carriers ($\BCE$) & $\SVC(\R)$ suffices & \ref{bop:SVC-real-closure} \\
\midrule
\multicolumn{3}{@{}l}{\emph{Function spaces, sequence spaces, and projection bands}} \\*
$\Iter_2(C([0,1]))$; $\Dual(\ell^1(\R))$ or $\Iter_2(c_0(\R))$ & $\Pow(\R)$ & \ref{fnd:l1-real-power}, \ref{cont:bidual} \\
Finite dual towers $\Iter_n(c_0(\R))$ ($n\geq 1$) and $\Iter_n(c_0(\N))$ ($n\geq 2$) under $\HB$ & $\Pow^{n-1}(\R)$ and $\Pow^{n-2}(\R)$ & \ref{fnd:finite-hierarchy} \\
Reflexivity of $\ell^1(\N)$ or $X$; weak compactness, weak countable compactness, or weak sequential compactness of $B_X$ & $\neg\BL$ & \ref{refl:sequence-spaces} \\
Fourth dual $\Iter_4(c_0(\N))$ or $\Iter_2(X/c_0(\N))$ under $\neg\Pow(\R)$ & $\neg\BL$ & \ref{an:fourth} \\
Separable-subspace Hahn--Banach on $X$; countable linear compactness & $\BL$ & \ref{an:local-HB}, \ref{an:linear-compactness} \\
$B_{X^*}$ is a weak$^*$ compact set; $\mathcal F$ or $\mathcal L$ is a nonempty weak$^*$ compact set & $\Pow(\R) \wedge \BPI$ & \ref{an:compactness} \\
Weak$^*$ countable compactness of $B_{X^*}$ (given $\Dual(X)$) & Free ultrafilter on $\N$ & \ref{an:countable-compactness} \\
$\Dual(X)$, given a free state $\lambda$ & Residual Banach limits $\mathcal R_\lambda$ form a set & \ref{band:collection} \\
Weak$^*$ countable compactness of $B_{\Gamma_\lambda}$, $F_\lambda$, or $L_\lambda$ & $\Gamma_\lambda$ contains a free-ultrafilter state & \ref{cls:generated-compactness} \\
\midrule
\multicolumn{3}{@{}l}{\emph{Hilbert spaces, operator ideals, and Schatten--von Neumann classes}} \\*
Full dual $H^* \cong H$ and weak compactness of $B_H$ (any Hilbert $H$) & Provable in $\B$ & \ref{bro:hilbert-core}, \ref{uc:hilbert} \\
$\mathcal L(E,F)$, $\mathcal K(E,F)$, or $\mathcal N(E,F)$ ($F$ Banach, countably separated, $\dim F=\infty$) & $\DSeq(E)$ ($E^*$ and $(E^*)^\omega$ exist) & \ref{bro:operator-sequences} \\
$\mathcal L(E,F)$, $\mathcal K(E,F)$, or $\mathcal N(E,F)$ ($E$ separable, $\dim E = \infty$, $F$ Banach) & $F^\omega$ exists & \ref{bro:separable-source} \\
Carriers $\mathcal K(H)$ and $\mathcal S_p(H)$ ($p > 0$); $\mathcal K(H)^* \cong \mathcal S_1(H)$ & Provable in $\B$ & \ref{bro:schatten}, \ref{bro:trace-duality} \\
Reflexivity and $\mathcal S_p(H)^* \cong \mathcal S_q(H)$ ($1 < p < \infty$, $\frac{1}{p}+\frac{1}{q}=1$) & Provable in $\B$ & \ref{bro:schatten-duality} \\
$\mathcal L(H)$, all orthogonal projections, or all closed subspaces form a set; $\Dual(\mathcal S_1(H))$ or $\Iter_2(\mathcal K(H))$ & $\Pow(\R)$ & \ref{bro:hilbert-operator-dichotomy}, \ref{bro:trace-duality} \\
Weak$^*$ compact full unit dual balls of $c_0(\R)$ and $\mathcal K(H)$ & Provable in $\B$ & \ref{spc:dual-balls} \\
Existence and weak$^*$ compactness of $B_{\mathcal S_1(H)^*}$ & $\Pow(\R) \wedge \BPI$ & \ref{spc:trace-endpoint} \\
\bottomrule
\end{tabular}
\end{center}
\endgroup

\clearpage
\printbibliography[heading=bibintoc]
\end{document}